\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hmargin=0.80in,vmargin=0.75in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,esint,enumitem,needspace}
\usepackage{comment,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,array,tabularx,multirow,microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family=lmr,shape={n,it,sl}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,backref=page,linktoc=all,bookmarksdepth=3,pdfborder={0 0 0}]{hyperref}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\hypersetup{pdftitle={Sharp strong-type and BMO estimates for multilinear rough singular integral operators},pdfauthor={Xi Cen}}
\DeclareRobustCommand{\Thmref}[1]{\mbox{\hyperref[#1]{Theorem~\ref*{#1}}}}
\DeclareRobustCommand{\Lemref}[1]{\mbox{\hyperref[#1]{Lemma~\ref*{#1}}}}
\DeclareRobustCommand{\Lemrange}[2]{\hyperref[#1]{Lemmas~\ref*{#1}}--\hyperref[#2]{\ref*{#2}}}
\DeclareRobustCommand{\Lempair}[2]{\hyperref[#1]{Lemmas~\ref*{#1}} and \hyperref[#2]{\ref*{#2}}}
\DeclareRobustCommand{\LemPart}[2]{\mbox{\hyperref[#1]{Lemma~\ref*{#1}\textup{(#2)}}}}
\DeclareRobustCommand{\Propref}[1]{\mbox{\hyperref[#1]{Proposition~\ref*{#1}}}}
\DeclareRobustCommand{\Corref}[1]{\mbox{\hyperref[#1]{Corollary~\ref*{#1}}}}
\DeclareRobustCommand{\PropPart}[2]{\mbox{\hyperref[#1]{Proposition~\ref*{#1}\textup{(#2)}}}}
\DeclareRobustCommand{\ThmPart}[2]{\mbox{\hyperref[#1]{Theorem~\ref*{#1}\textup{(#2)}}}}
\DeclareRobustCommand{\Probref}[1]{\mbox{\hyperref[#1]{Open Problem~\ref*{#1}}}}
\DeclareRobustCommand{\Remref}[1]{\mbox{\hyperref[#1]{Remark~\ref*{#1}}}}
\DeclareRobustCommand{\Secref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\DeclareRobustCommand{\Subsecref}[1]{\mbox{\hyperref[#1]{Subsection~\ref*{#1}}}}
\DeclareRobustCommand{\Subsubsecref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\renewcommand{\eqref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}
\renewcommand*{\backref}[1]{}

\renewcommand*{\backrefalt}[4]{\ifnum#1>0\nobreak\hspace{0.4em}{\footnotesize\color{blue}#2}\fi}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\DeclareRobustCommand{\Fullcite}[2][]{%
  \hyper@linkstart{cite}{cite.#2}%
  \begingroup
    \def\hyper@@link[##1]##2##3##4{##4}%
    \if\relax\detokenize{#1}\relax\cite{#2}\else\cite[#1]{#2}\fi
  \endgroup
  \hyper@linkend}

\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\av}{\fint}

\newcommand{\BMO}{\mathrm{BMO}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\sgn}{\operatorname{sgn}}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{3.5pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{2.5pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.5pt}%
}
\makeatother
\allowdisplaybreaks[3]
\title[Strong-type and BMO estimates for multilinear rough singular integrals]{Sharp strong-type and BMO estimates for multilinear rough singular integral operators}
\author[X. Cen]{Xi Cen}
\address{Xi Cen, School of Science, China University of Mining and Technology-Beijing, Beijing 100083, \mbox{People's Republic of China}}
\email{xicenmath@gmail.com}
\date{}
\makeatletter
\renewcommand\l@section{\@tocline{1}{.14em}{0pt}{}{\bfseries}}
\renewcommand\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\renewcommand\l@subsubsection{\@tocline{3}{0pt}{3pc}{5.5pc}{}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {.85\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.22\baselineskip}%
  {\normalfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {.6\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.14\baselineskip}%
  {\normalfont\bfseries}}
\makeatother

\theoremstyle{plain}
\newcommand{\PaperContents}{%
\begingroup
\renewcommand{\Propref}[1]{Proposition~\ref*{##1}}
\renewcommand{\Thmref}[1]{Theorem~\ref*{##1}}
 \renewcommand{\Corref}[1]{Corollary~\ref*{##1}}
\renewcommand{\Lemref}[1]{Lemma~\ref*{##1}}
\renewcommand{\Lemrange}[2]{Lemmas~\ref*{##1}--\ref*{##2}}
\renewcommand{\Lempair}[2]{Lemmas~\ref*{##1} and \ref*{##2}}
\renewcommand{\Remref}[1]{Remark~\ref*{##1}}
\renewcommand{\eqref}[1]{\textup{(\ref*{##1})}}
\tableofcontents
\endgroup}
\newcommand{\N}{\mathbb N}
\newcommand{\Kern}{\Sph^{md-1}}
\begin{document}
\begin{abstract}
We characterize strong type for a multilinear rough singular integral and its maximal truncations
\[
 T_\Omega,\ T_\Omega^*,\ T_\Omega^{**}\colon
 L^{p_1}(\R^d)\times\cdots\times L^{p_m}(\R^d)\longrightarrow L^p(\R^d)
\]
uniformly over integrable mean-zero kernels in the unit ball of $L^q(\log L)^A(\Kern)$, $1\le q\le\infty$, $A\in\R$. Let $m\ge2$, $d\ge1$, $1\le p_1\le\cdots\le p_m\le\infty$ and $1/p=\sum_i1/p_i>0$. Each estimate fails if $p_1=1$. Suppose $p_1>1$. For $p\ge1$ the criterion is $q>1$ or $q=1$ and $A\ge1$~\Fullcite{CenA}.

For $p<1$ let $r$ be the maximum of $(j-1)/(j-\sum_{i=1}^j1/p_i)$ over $2\le j\le m$ and $N$ the largest maximizing index. For finite $p_i$, Dosidis and Slav\'ikov\'a~\Fullcite[Math. Ann., 2024, Theorem~2 and Proposition~3]{DS} identified $q>r$ as the exact range for $T_\Omega$ at $A=0$. At $q=r$, $L^r$ gives weak type for $d\ge2$~\Fullcite{CenB}. We prove strong type exactly for $q>r$ or $q=r$ and $A>N(r-1)$, even if some $p_i=\infty$.

At $p=\infty$ square Dini continuity is insufficient~\Fullcite{CenA}. For mean-zero kernels of modulus at most $\omega$, the principal value modulo constants and the finite truncations each admit uniform $(L^\infty)^m\to\BMO$ bounds precisely when $S_\infty=\sum_{j\ge0}\omega(2^{-j})/\sqrt{j+1}<\infty$. Both maxima have this criterion on bounded functions of compact support. All four best constants have order $S_\infty$.
\end{abstract}

\maketitle
\vspace{-1.56\baselineskip}
\PaperContents
\par\removelastskip\medskip

\section{Introduction}\label{sec:intro}
\subsection{Background and motivations}\label{sec:bg}
How much additional integrability restores strong type at the boundary of the $L^q$ kernel range? For integrable mean-zero kernels on $\Sph^{2d-1}$ the estimate
\[
 \norm{T_\Omega}_{L^{4/3}(\R^d)\times L^{4/3}(\R^d)\to L^{2/3}(\R^d)}
 \lesssim_{d,A}\norm\Omega_{L^2(\log L)^A}
\]
holds uniformly exactly for $A>2$. At $A=0$ strong type fails~\Fullcite[Proposition~3]{DS}, although weak type holds for $d\ge2$~\Fullcite[Corollary~1.4(ii)]{CenB}. Both maximal truncations have the same threshold $A>2$. For general $m$, the threshold depends on how many factors can occur together in a critical set.

When all factors lie in $L^\infty$, even square Dini continuity of the kernel can fail to give a $\BMO$ bound~\Fullcite[Theorem~1.6]{CenA}. How much continuity suffices? For the prescribed modulus $\omega(t)=(\log(C/t))^{-\beta}$ with $\beta>0$ and $C$ sufficiently large, the principal value modulo constants is uniformly bounded into $\BMO$ exactly for $\beta>1/2$. The original maximal truncations can diverge at infinity even for a smooth kernel.

Let $m,d\in\mathbb N\coloneqq\{1,2,\ldots\}$ with $m\ge2$. For $\vec y\coloneqq(y_1,\ldots,y_m)\in(\R^d)^m$, let $|\vec y|\coloneqq(\sum_{i=1}^m|y_i|^2)^{1/2}$. Given a possibly complex-valued $\Omega\in L^1(\Sph^{md-1})$, define the homogeneous kernel of degree $-md$ by
\begin{equation}\label{eq:homogeneous}
 K_\Omega(\vec y)\coloneqq\frac{\Omega(\vec y/|\vec y|)}{|\vec y|^{md}},\qquad \vec y\in\R^{md}\setminus\{0\}.
\end{equation}
Let $\mathrm d\sigma$ denote standard surface measure on $\Sph^{md-1}$ and let $\mathrm d\nu\coloneqq\mathrm d\sigma/|\Sph^{md-1}|$ be the normalized surface measure. Write $\norm{\Omega}_q\coloneqq\norm{\Omega}_{L^q(\Sph^{md-1},\dd\nu)}$. Unless otherwise stated, we assume
\begin{equation}\label{eq:kernel}
 \int_{\Sph^{md-1}}\Omega(\theta)\dd\nu(\theta)=0.
\end{equation}
For $\vec f=(f_1,\ldots,f_m)\in C_c^\infty(\R^d)^m$ and $0<\epsilon<R<\infty$, write
\begin{equation}\label{eq:ann}
 T_{\Omega,\epsilon,R}(\vec f)(x)\coloneqq
 \int_{\{\vec y\in\R^{md}:\,\epsilon<|\vec y|\le R\}}
 K_\Omega(\vec y)\prod_{i=1}^m f_i(x-y_i)\dd\vec y .
\end{equation}
On these tests the outer limit $T_{\Omega,\epsilon}\coloneqq\lim_{R\uparrow\infty}T_{\Omega,\epsilon,R}$ exists, and cancellation gives the principal value. We consider
\begin{align}
 T_\Omega(\vec f)(x)&\coloneqq\lim_{\epsilon\downarrow0}T_{\Omega,\epsilon}(\vec f)(x)
 =\lim_{\substack{\epsilon\downarrow0\\R\uparrow\infty}}T_{\Omega,\epsilon,R}(\vec f)(x),\label{eq:pv}\\
 T_\Omega^*(\vec f)(x)&\coloneqq\sup_{\epsilon>0}|T_{\Omega,\epsilon}(\vec f)(x)|,\qquad
 T_\Omega^{**}(\vec f)(x)\coloneqq\sup_{0<\epsilon<R<\infty}|T_{\Omega,\epsilon,R}(\vec f)(x)|.\label{eq:max}
\end{align}
Whenever these limits exist, the identity $T_{\Omega,\epsilon,R}=T_{\Omega,\epsilon}-T_{\Omega,R}$ yields
\begin{equation}\label{eq:order}
 |T_\Omega(\vec f)|\le T_\Omega^*(\vec f)\le T_\Omega^{**}(\vec f)\le2T_\Omega^*(\vec f).
\end{equation}
For finite $p$, \eqref{eq:order} reduces the norm estimates to an upper bound for $T_\Omega^{**}$ and a lower bound for $T_\Omega$. Pointwise domination does not order $\BMO$ seminorms. At this endpoint we estimate the oscillation of each operator directly. For $p<\infty$ write
\begin{equation}\label{eq:exponents}
 1\le p_i\le\infty,\qquad a_i\coloneqq 1/p_i,\qquad
 s\coloneqq\sum_{i=1}^m a_i=1/p>0 .
\end{equation}
Here $1/\infty=0$. At least one $p_i$ is finite. The others may equal $\infty$.

In 1956 Calder\'on and Zygmund~\Fullcite{CZ} proved the linear $L^p$ estimate for $L\log L$ kernels when $1<p<\infty$. For the bilinear map $L^2\times L^2\to L^1$, Grafakos, He, and Honz\'ik~\Fullcite[Theorem~14]{GHH} (2018) proved sufficiency of $L^2$ on the sphere. Grafakos, He, and Slav\'ikov\'a~\Fullcite[Theorem~6.1]{GHSl} (2020) reached $L^q$ for $q>4/3$. He and Park~\Fullcite[Theorem~1.1]{HP} (2023) obtained the estimate for $1<p_1,p_2\le\infty$, $p<\infty$ and $q>\max\{4/3,p/(2p-1)\}$. Concentration near the diagonal forces $q\ge p/(2p-1)$.

For $1<p_i<\infty$ and $1<q<\infty$, the corresponding multilinear inequalities are
\begin{equation}\label{eq:open}
 \sum_{i\in I}a_i+\frac{|I|-1}{q}<|I|
 \qquad(\varnothing\ne I\subseteq[m]\coloneqq\{1,\ldots,m\}).
\end{equation}
Grafakos, He, Honz\'ik, and Park~\Fullcite[Theorem~1.1]{GHHP} (2024) proved sufficiency in \eqref{eq:open} for $q\ge2$. In \href{https://arxiv.org/pdf/2207.00764\#page=3}{Remark~2 of their preprint} they asked whether their bilinear estimate (1.2) holds at $q=p/(2p-1)$ and noted the corresponding equalities for general $m$. Dosidis and Slav\'ikov\'a~\Fullcite[Theorem~2 and Proposition~3]{DS} (2024) proved sufficiency in the full open range and constructed an odd $L^q$ kernel giving failure whenever a strict inequality fails. This settled the pure-power strong-type question at equality. Park~\Fullcite[Theorems~1 and~2]{P} (2025) proved the maximal estimate on Schwartz functions in \eqref{eq:open} and almost everywhere convergence along $R=1/\epsilon$.

For $p\ge1$ and all $p_i>1$, \eqref{eq:open} holds for every $q>1$. At $q=1$ Haar~\Fullcite[Theorem~2]{Haar} (2025) proved sufficiency for finite $p_i$ with logarithmic power one plus the sum of the largest $m-1$ numbers among $1/p_1,\ldots,1/p_m,1/p'$. In the bilinear case Dosidis, Park, and Slav\'ikov\'a~\Fullcite[Theorem~3]{DPS} (2026) proved sufficiency on Schwartz functions for
\[
 A\ge1+\max\{1/p_1,1/p_2,1/p'\},\qquad 1<p_1,p_2\le\infty,\quad 1\le p<\infty ,
\]
and asked whether this power is sharp~\Fullcite[question following (1.16)]{DPS}. Dan and Xue~\Fullcite[Theorems~1.3 and~1.4]{DX} (2026) obtained the optimal power one for the bilinear principal value on the line when $1<p_1,p_2,p<\infty$. The author~\Fullcite[Theorem~1.1 and Corollary~1.2]{CenA} answered the question for all $m\ge2$, including mixed infinite exponents. The sharp power is one. For $A\ge0$ the corollary treats $T_\Omega,T_\Omega^*$. For $T_\Omega^{**}$ sufficiency follows from~\Fullcite[Theorem~1.1]{CenA} and necessity from \eqref{eq:order}. Failure at $A=0$ extends to $A<0$ by inclusion. 

For $m=2$, $1<p_1,p_2<\infty$ and $p\ge1$, Zeng~\Fullcite[Theorem~1.1]{Zeng} (2026) bounded the $\varrho$-variation of $T_{\Omega,\epsilon}$ for $2<\varrho<\infty$ and mean-zero $L\log L$ kernels. Corollaries~1.2 and~1.3 there give the bounds for $T_\Omega,T_\Omega^*$. Taking one increment shows that the variation dominates $T_\Omega^{**}$.

For bounded kernels Honz\'ik~\Fullcite[Theorem~1.1 and Section~5]{Honzik} (2026) disproved uniform weak type with two $L^1$ factors and asked about one. The author proved the single-$L^1$ weak estimate for $d=1$~\Fullcite[Theorem~1.8]{CenA} and $d\ge2$~\Fullcite[Corollary~1.4(i)]{CenB}. Strong type fails even for a smooth kernel~\Fullcite[Corollary~1.10]{CenA}. For $m=2$, Wu~\Fullcite[Theorem~1.1 and Corollary~1.3]{Wu} (2026) obtained weak type $L^1\times L^{p_2}\to L^{p,\infty}$, $1<p_2\le\infty$, for $T_\Omega$ and uniformly for individual annuli on bounded compactly supported tests. In~\Fullcite[(1.2)]{Wu} the supremum over radii is outside the pairing.

For $p<1$ and $p_i>1$, let $r$ be the threshold in \eqref{eq:open} and $N$ the largest size of a set giving equality at $q=r$. Dosidis and Slav\'ikov\'a~\Fullcite[Remark after Theorem~1]{DS} asked about bilinear \emph{weak} type on $1/p+1/q=2$, $1<q<\infty$. The author answered this for $d\ge2$~\Fullcite[Corollary~1.4(ii) and Remark~1.5]{CenB}. The last two rows of \hyperref[tab:finite]{Table~\ref*{tab:finite}} compare weak and strong type at $q=r$.

\begin{table}[!ht]
\centering
\caption{Finite $p$ with $p_i>1$. The three operators are $T_\Omega,T_\Omega^*,T_\Omega^{**}$.}\label{tab:finite}
\small
\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.246\linewidth}>{\raggedright\arraybackslash}p{.131\linewidth}>{\raggedright\arraybackslash}p{.175\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Year & Reference & Operator & Kernel & Exponents and conclusion\\
\midrule
2023 & He--Park~\Fullcite{HP} & $T_\Omega$ & $L^q$ & $m=2$. Strong type for $q>\max\{4/3,p/(2p-1)\}$.\\[3pt]
2024 & Grafakos et al.~\Fullcite{GHHP} & $T_\Omega$ & $L^q$, $2\le q<\infty$ & Finite $p_i$. Strong type in \eqref{eq:open}.\\[3pt]
2024 & Dosidis--Slav\'ikov\'a~\Fullcite{DS} & $T_\Omega$ & $L^q$, $1<q<\infty$ & Finite $p_i$. Strong type iff \eqref{eq:open} holds.\\[3pt]
2025 & Park~\Fullcite{P} & $T_\Omega^*$ & $L^q$, $1<q<\infty$ & Finite $p_i$. Maximal bound in \eqref{eq:open} on Schwartz tests.\\[3pt]
2026 & Dosidis--Park--Slav\'ikov\'a~\Fullcite{DPS} & $T_\Omega$ & $L(\log L)^A$ & $m=2$, $p\ge1$. On Schwartz tests, $A\ge1+\max\{1/p_1,1/p_2,1/p'\}$ suffices.\\[3pt]
2026 & Dan--Xue~\Fullcite{DX} & $T_\Omega$ & $L(\log L)^A$ & $m=2$, $d=1$, finite $p_i$, $p>1$. Sharp power $A=1$.\\[3pt]
2026 & Cen~\Fullcite{CenA} & All three & $L(\log L)^A$, $A\ge0$ & $p\ge1$. Strong type iff $A\ge1$, also for mixed exponents.\\[3pt]
2026 & Zeng~\Fullcite{Zeng} & Variation, $2<\varrho<\infty$ & $L\log L$ & $m=2$, finite $p_i$, $p\ge1$. Implies all three bounds.\\
\midrule
2026 & Cen~\Fullcite{CenB} & All three & $L^r(\log L)^A$ & $p<1$, $d\ge2$. Weak type iff $A\ge0$.\\[3pt]
\multicolumn{2}{@{}l}{\Thmref{th:strong}} & All three & $L^r(\log L)^A$ & $p<1$, $d\ge1$. Strong type iff $A>N(r-1)$. Equality fails.\\
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

For the $\BMO$ endpoint, Grafakos and Torres~\Fullcite[Theorem~3(v) and Section~4, Proposition~1]{GT} (2002) extended multilinear Calder\'on--Zygmund operators to all bounded tuples. Lu and Zhang~\Fullcite[Theorem~6.1]{LZ} (2014) proved a sharp maximal function estimate for Dini kernels at finite factor exponents.

The author~\Fullcite[Remark~1.7]{CenA} (2026) noted that ordinary Dini continuity suffices for the principal value modulo constants. The continuous odd kernel constructed in~\Fullcite[Theorem~1.6]{CenA} violates all four bounds in \hyperref[tab:bmo]{Table~\ref*{tab:bmo}} on smooth compactly supported functions. By~\Fullcite[(1.11)]{CenA} its modulus at $2^{-j}$ is $O(j^{-1/2}/(\log j\log\log j))$ as $j\to\infty$, a square summable sequence.

\begin{table}[!ht]
\centering
\caption{$\BMO$ estimates. Here $[T_\Omega]$ denotes the principal value modulo constants. For the family we take the supremum of the individual $\BMO$ seminorms.}\label{tab:bmo}
\small
\setlength{\tabcolsep}{3.5pt}\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.207\linewidth}>{\raggedright\arraybackslash}p{.192\linewidth}>{\raggedright\arraybackslash}p{.185\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Year & Reference & Operator & Kernel & Conclusion\\
\midrule
2002 & Grafakos--Torres~\Fullcite{GT} & Calder\'on--Zygmund $T$ & Regular kernel & Under~\Fullcite[Theorem~3(i) or (ii)]{GT}, $T$ extends to all bounded tuples.\\[3pt]
2026 & Cen~\Fullcite[Remark~1.7]{CenA} & $[T_\Omega]$ & Ordinary Dini & Sufficient on $(L^\infty)^m$.\\[3pt]
2026 & Cen~\Fullcite[Theorem~1.6]{CenA} & $T_\Omega,T_\Omega^*,T_\Omega^{**}$ and the family & Square Dini & One odd kernel violates all four bounds on $C_c^\infty$ tests.\\
\midrule
\multicolumn{2}{@{}l}{\Thmref{th:bmo}} & $[T_\Omega]$ and the family & Modulus $\le\omega$ & On $(L^\infty)^m$ each bound holds iff $S_\infty<\infty$, with order $S_\infty$.\\[3pt]
\multicolumn{2}{@{}l}{\Thmref{th:bmo}} & $T_\Omega^*,T_\Omega^{**}$ & Modulus $\le\omega$ & On $(L^\infty_c)^m$ the same criterion and sharp order hold.\\[3pt]
\multicolumn{2}{@{}l}{\Thmref{th:bmo}} & Four bounds in \eqref{eq:bmofinite} & Modulus $\le\omega$ & On $(L^\infty)^m$ the order is $S_L$ for ratios up to $2^L$, $L\ge1$.\\ 
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier

\subsection{Two questions and main results}\label{sub:main}
\subsubsection{Sharp kernel conditions for strong type at finite target exponents}\label{sub:finite}
For $p<1$ and finite $p_i>1$, equality in \eqref{eq:open} precludes strong type for $L^q$ kernels~\Fullcite[Proposition~3]{DS}. \emph{Which logarithmic powers restore strong type? How do the sets giving equality affect the threshold?}

For $1\le q<\infty$ and $A\in\R$ we use the homogeneous gauge
\begin{equation}\label{eq:zyg}
 \norm{\Omega}_{L^q(\log L)^A}\coloneqq
 \inf\left\{\lambda>0:
 \int_{\Kern}\left(\frac{|\Omega(\theta)|}{\lambda}\right)^q
 \log^A\!\left(e+\frac{|\Omega(\theta)|}{\lambda}\right)\dd\nu(\theta)\le1\right\}.
\end{equation}
For $q=\infty$ we set $\norm\Omega_{L^\infty(\log L)^A}\coloneqq\norm\Omega_\infty$ for every $A$. We require integrability separately, since it need not follow from \eqref{eq:zyg} when $q=1$ and $A<0$.

Suppose all $p_i>1$ and $p<1$. Solving \eqref{eq:open} for $q$ gives $q>r$, where
\begin{equation}\label{eq:critical}
 r\coloneqq\max_{\substack{I\subseteq[m]\\ |I|\ge2}}
 \frac{|I|-1}{|I|-\sum_{i\in I}a_i}.
\end{equation}
Taking $I=[m]$ gives $r>1$. A maximizing set is \emph{critical}. Let $N$ be its largest possible size. If $p_1\le\cdots\le p_m$, the first $j$ indices maximize $\sum_{i\in I}a_i$ for $|I|=j$, so initial segments determine $r,N$.

We write $\norm L_{\prod_i X_i\to Y}$ for the supremum of $\norm{L(\vec f)}_Y$ over the product of the unit balls, using the indicated quasi-norm or seminorm. Finiteness requires the operator to be defined almost everywhere for each tuple by the stated integrals and limits. In \eqref{eq:strongmain} each $L^\infty$ factor ranges over its full unit ball.

\Needspace{16\baselineskip}
\begin{theorem}\label{th:strong}
Let $m\ge2$, $d\ge1$, and $(q,A)\in[1,\infty]\times\R$. Suppose that
\[
 1\le p_i\le\infty\quad(1\le i\le m)
 \qquad\text{and}\qquad
 \frac1p=\sum_{i=1}^m\frac1{p_i}>0 .
\]
Fix $L_\Omega\in\{T_\Omega,T_\Omega^*,T_\Omega^{**}\}$ and consider the strong-type estimate
\begin{equation}\label{eq:strongmain}
 \norm{L_\Omega}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^p(\R^d)}
 \lesssim_{m,d,\vec p,q,A}\norm{\Omega}_{L^q(\log L)^A}
\end{equation}
uniformly over all $\Omega\in L^1(\Kern,\dd\nu)\cap L^q(\log L)^A(\Kern,\dd\nu)$ satisfying \eqref{eq:kernel}.

If some $p_i=1$, then \eqref{eq:strongmain} fails for every $(q,A)$. Suppose henceforth that all $p_i>1$. When $p<1$, define $r$ by \eqref{eq:critical} and let $N$ be the largest size of a maximizing set. Then \eqref{eq:strongmain} holds if and only if
\begin{equation}\label{eq:power}
 \begin{cases}
 q>1\quad\text{or}\quad (q=1,\ A\ge1),&1\le p<\infty,\\[2pt]
 q>r\quad\text{or}\quad (q=r,\ A>N(r-1)),&0<p<1 .
 \end{cases}
\end{equation}
In either row $A$ is arbitrary above the critical $q$. Whenever \eqref{eq:strongmain} holds, for every such $\Omega$ and all $f_i\in L^{p_i}(\R^d)$ the two radii may vary independently in the limit
\begin{equation}\label{eq:jointlimitmain}
 T_{\Omega,\epsilon,R}(\vec f)\longrightarrow T_\Omega(\vec f)
 \quad\text{a.e.\ and in }L^p(\R^d)\quad(\epsilon\downarrow0,\ R\uparrow\infty).
\end{equation}
\end{theorem}

\Needspace{5.6\baselineskip}
\begin{remark}[The two critical powers]\label{rem:weakcomparison}
Suppose all $p_i>1$. At $p\ge1$ the power $A=1$ is attained for $q=1$~\Fullcite[Theorem~1.1 and Corollary~1.2]{CenA}. At $p<1$ the power $N(r-1)$ is excluded for $q=r$. In particular, on the bilinear line $1/p+1/q=2$ with $1<q<\infty$ we have $r=q$ and $N=2$, and strong type holds exactly for $A>2(q-1)$ in every dimension. For $d\ge2$ the whole interval $0\le A\le N(r-1)$ at $q=r$ gives weak type~\Fullcite[Theorem~1.1]{CenB} but fails to give strong type. The one-dimensional weak estimate at $A=0$ on the bilinear line does not follow from \Thmref{th:strong}.
\end{remark}

\Needspace{10\baselineskip}
\begin{remark}[The size of a critical set]\label{rem:example}
The following three tuples have $p=1/2$ and $r=2$.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$(p_1,p_2,p_3,p_4)$ & Critical sets & $N$ & Strong type for $L^2(\log L)^A$\\
\midrule
$(4/3,4/3,4,4)$ & $\{1,2\}$ & $2$ & $A>2$\\
$(4/3,4/3,2,\infty)$ & $\{1,2\},\,\{1,2,3\}$ & $3$ & $A>3$\\
$(3/2,3/2,3/2,\infty)$ & $\{1,2,3\}$ & $3$ & $A>3$\\
\bottomrule
\end{tabular}
\end{center}
At $A=3$ the first tuple admits a strong estimate. In the second row the third index joins the critical pair, so $A=3$ is now excluded. The last two rows have different numbers of critical sets but the same largest size and hence the same threshold.
\end{remark}

\begin{remark}[Infinite exponents]\label{rem:infinite}
For $q=\infty$ and finite $p$, \eqref{eq:strongmain} holds precisely when every $p_i>1$. If some $p_i=\infty$, the positive assertions of \Thmref{th:strong} hold for arbitrary $L^\infty$ functions in those positions. For $p<1$ the proof of \eqref{eq:jointlimitmain} approximates these functions locally in a finite exponent while preserving $r$ and $N$.
\end{remark}

\Needspace{10\baselineskip}
For fixed spatial exponents the same kernel can witness failure for every excluded pair $(q,A)$, both on compact tests and on a single tuple as the annulus expands.
\Needspace{9\baselineskip}
\begin{corollary}\label{cor:everykernel}
Fix the exponents in \eqref{eq:exponents} and a pair $(q,A)$ for which \eqref{eq:strongmain} fails. There is a real, even, integrable mean-zero $\Omega\in L^q(\log L)^A(\Kern,\dd\nu)$, invariant under permutations of the $m$ blocks, and there are real $f_{i,j}\in C_c^\infty(\R^d)$ such that
\[
 \norm{f_{i,j}}_{p_i}=1\quad(1\le i\le m),\qquad
 \norm{T_\Omega(f_{1,j},\ldots,f_{m,j})}_p\ge j\quad(j\ge1).
\]
For the same $\Omega$ there are smooth $f_i\in L^{p_i}(\R^d)\cap L^\infty(\R^d)$ for which every finite annular truncation belongs to $L^p$, the principal value exists everywhere, and
\[
 \lim_{\epsilon\downarrow0,\,R\uparrow\infty}\norm{T_{\Omega,\epsilon,R}(\vec f)}_p
 =\norm{T_\Omega(\vec f)}_p=\infty .
\]
For fixed $\vec p$ one can take the same $\Omega$ for all excluded pairs $(q,A)$.
\end{corollary}
Thus, boundedness for every member of the class, with a constant allowed to depend on the kernel, is equivalent to \eqref{eq:strongmain}. An individual kernel can still give a bounded operator outside this range.

For $p<1$ and $q=r$ the largest critical set enters both directions. Grouping kernel pieces of measure $2^{-n}$ into blocks $K\le n<2K$ gives a gain $K^{-A/r}$ against a loss $K^{N/r'}$ from the $N$ factors. For the converse we concentrate the kernel near the diagonal of those variables. At equality the kernel integral converges while the $p$th powers of the contributions on disjoint balls have divergent sum.

\Needspace{6\baselineskip}
\subsubsection{The sharp modulus criterion for \texorpdfstring{$(L^\infty)^m\to\BMO$}{the L-infinity to BMO endpoint}}\label{sub:bmo}
The continuous counterexample in~\Fullcite[Theorem~1.6]{CenA} belongs to every class in \eqref{eq:zyg}. \emph{Between ordinary and square Dini continuity, which prescribed moduli yield uniform $\BMO$ estimates? What are the best constants?}

We identify functions differing by a constant. For $F\in L^1_{\rm loc}(\R^d)$ and axis-parallel cubes $Q$ write
\[
 F_Q\coloneqq\fint_Q F(x)\dd x,\qquad
 \norm{[F]}_{\BMO}=\norm F_{\BMO}\coloneqq\sup_Q\fint_Q|F(x)-F_Q|\dd x .
\]
Let $\omega\colon[0,2]\to[0,\infty)$ be nondecreasing, subadditive for sums in $[0,2]$ and continuous at zero, with $\omega(0)=0$. We write $\mathcal C_\omega$ for the class of continuous kernels satisfying \eqref{eq:kernel} and
\[
 |\Omega(\theta)-\Omega(\varphi)|\le\omega(|\theta-\varphi|)
 \qquad(\theta,\varphi\in\Kern).
\]
Write $\omega_j\coloneqq\omega(2^{-j})$. If $\omega_0=0$, the only kernel in $\mathcal C_\omega$ is zero. For $L\in\{0,1,\ldots,\infty\}$ set
\begin{equation}\label{eq:modsum}
 S_L(\omega)\coloneqq\sum_{j=0}^L\frac{\omega_j}{\sqrt{j+1}},
 \qquad S_\infty(\omega)\eqsim\int_0^1\frac{\omega(t)}{t\sqrt{\log(e/t)}}\dd t .
\end{equation}
The comparison follows by dyadic integration and $\omega_j\le2\omega_{j+1}$. Write
\[
 \mathcal W_L\coloneqq\{(a,b):0<a<b<\infty,\ b/a\le2^L\}\quad (0<L<\infty),
 \qquad \mathcal W_\infty\coloneqq\{(a,b):0<a<b<\infty\}.
\]
For $f_i\in L^\infty$ write $T_{a,b}\coloneqq T_{\Omega,a,b}(\vec f)$. We define $[T_\Omega](\vec f)$ by the limit in \eqref{eq:bmowhole}, subtracting the mean of each truncation on a fixed cube before passing to the limit. For each bounded tuple we require convergence almost everywhere and in $L^2_{\rm loc}$, assigning norm $+\infty$ if either fails. On compactly supported tuples the ordinary principal value represents this class. The original maxima in \eqref{eq:max} involve no subtraction and can be infinite on bounded functions. For these maxima we use $L^\infty_c$ with the ordinary $L^\infty$ norm and no restriction on the size of the compact support.

\begin{theorem}\label{th:bmo}
Let $m\ge2$, $d\ge1$ and let $\omega$ be as above. For each of the four quantities below, finiteness is equivalent to $S_\infty(\omega)<\infty$.
\begin{gather}
 \sup_{\Omega\in\mathcal C_\omega}\norm{[T_\Omega]}_{(L^\infty)^m\to\BMO},\qquad
 \sup_{\Omega\in\mathcal C_\omega}\ \sup_{(a,b)\in\mathcal W_\infty}
 \norm{T_{\Omega,a,b}}_{(L^\infty)^m\to\BMO},\notag\\*
 \sup_{\Omega\in\mathcal C_\omega}\norm{T_\Omega^*}_{(L^\infty_c)^m\to\BMO},\qquad
 \sup_{\Omega\in\mathcal C_\omega}\norm{T_\Omega^{**}}_{(L^\infty_c)^m\to\BMO}.
 \label{eq:bmomain}
\end{gather}
When $S_\infty(\omega)<\infty$, each best constant in \eqref{eq:bmomain} is comparable to $S_\infty(\omega)$. The limit in \eqref{eq:bmowhole} then exists almost everywhere and in $L^2_{\rm loc}$ for every bounded tuple. If the series diverges, one real odd $\Omega\in\mathcal C_\omega$ and one sequence of real smooth compactly supported tuples with $\norm{f_i}_\infty\le1$ make all four seminorms tend to infinity. For the family we take the supremum of the individual seminorms.

For $1\le L<\infty$ write $S_L=S_{\lfloor L\rfloor}$. For each of the following four quantities the sharp uniform $\BMO$ bound on the full space $(L^\infty)^m$ is comparable to $S_L(\omega)$
\begin{equation}\label{eq:bmofinite}
 T_{\Omega,1,2^L},\qquad
 \sup_{1\le a<2^L}|T_{\Omega,a,2^L}|,\qquad
 \sup_{(a,b)\in\mathcal W_L}|T_{\Omega,a,b}|,\qquad
 \{T_{\Omega,a,b}:(a,b)\in\mathcal W_L\}.
\end{equation}
Under the additional restriction $\operatorname{Lip}(\Omega)\le2^M\omega_0$ for an integer $M\ge0$, the sharp order is $S_M(\omega)$ in \eqref{eq:bmomain} on the respective domains and $S_{\min(L,M)}(\omega)$ in \eqref{eq:bmofinite} for $L\ge1$. For $0<L<1$ all four constants in \eqref{eq:bmofinite} have order $L\omega_0$ with or without this restriction. All comparisons depend only on $m,d$ and persist for real odd kernels and smooth compactly supported tests.
\end{theorem}

\begin{remark}[The prescribed modulus]\label{rem:dini}
By the fixed counterexample in \Thmref{th:bmo}, the criterion is unchanged if we ask for boundedness for every $\Omega\in\mathcal C_\omega$ with a constant depending on $\Omega$. An individual kernel may satisfy all four estimates even when $S_\infty(\omega)=\infty$.

Ordinary Dini continuity is strictly stronger than $S_\infty<\infty$ and square Dini continuity is strictly weaker. Their respective conditions are $\int_0^1\omega(t)^s\dd t/t<\infty$ for $s=1,2$. Indeed, $\sqrt{j+1}\,\omega_j\le S_\infty$ gives
\[
 \left(\sum_{j\ge0}\omega_j^2\right)^{1/2}\le S_\infty(\omega)\le\sum_{j\ge0}\omega_j .
\]
For $u=\log(C/t)$ and $\omega(t)=u^{-\beta}$, $\beta>0$, the exact condition is $\beta>1/2$. At $\beta=1/2$, $S_L\eqsim_C\log(2+L)$, whereas $\beta=1$ gives a non-Dini example with finite $S_\infty$. For $\omega(t)=u^{-1/2}/\log u$, the squares are summable but $S_\infty$ diverges by comparison with $\sum_{j\ge2}1/(j\log j)$. In both examples $C$ is sufficiently large and $\omega(0)=0$. Then $\omega(t)$ is increasing and $\omega(t)/t$ is decreasing, which gives subadditivity.
\end{remark}

\begin{remark}[Centering and the two maximal truncations]\label{rem:whole}
Assume $S_\infty(\omega)<\infty$, $\Omega\in\mathcal C_\omega$ and $f_i\in L^\infty$. For any fixed cube $Q_*$ the representative
\begin{equation}\label{eq:bmowhole}
 T_\Omega^{Q_*}(\vec f)\coloneqq\lim_{a\downarrow0,\ b\uparrow\infty}
 \big[T_{a,b}-(T_{a,b})_{Q_*}\big]
\end{equation}
has mean zero on $Q_*$. The radii vary independently. Changing $Q_*$ adds a constant. The class $[T_\Omega](\vec f)$ depends multilinearly on the functions. Subtracting these means \emph{before} taking a pointwise supremum would change the maximal operators.

The original $T_\Omega^{**}(\vec f)$ is either infinite almost everywhere or finite almost everywhere and in $\BMO$. If $\lim_{b\to\infty}T_{a,b}$ exists finitely for one $a>0$ on a set of positive measure, it exists for every $a>0$ on a common set of full measure and $T_\Omega^*(\vec f)\in\BMO$. In each finite case the seminorm is at most $C_{m,d}S_\infty(\omega)\prod_i\norm{f_i}_\infty$. For $\omega_0>0$, $\Omega(\theta)=\omega_0(\theta_1)_1/2$, $f_1(x)=-\sgn(x_1)$ and $f_i=1$ for $i>1$, the outer integral diverges logarithmically for every $a>0$ and $T_\Omega^{**}(\vec f)=\infty$ everywhere. See \Subsecref{sub:whole}.
\end{remark}

\Needspace{7\baselineskip}
\subsection{Organization}\label{sub:outline}
\Secref{sec:proofs} deduces \Thmref{th:strong}, \Corref{cor:everykernel} and \Thmref{th:bmo} from six propositions and the convergence in \Remref{rem:whole}. \Secref{sec:banach} treats $1\le p<\infty$. The weak and annular estimates in \Secref{sec:shell} yield the strong bound for $p<1$ in \Secref{sec:upper}. \Secref{sec:lower} gives the matching example near a partial diagonal. \Secref{sec:center} proves the centered estimate and \Remref{rem:whole}. \Secref{sec:gap} constructs the odd kernel for the lower bounds in \Thmref{th:bmo}.

\Needspace{13\baselineskip}
\subsection{Notation}\label{sub:notation}
\begin{itemize}[leftmargin=1.25em,itemsep=2pt,topsep=2pt]
\item \emph{Exponents.} We write $q'=q/(q-1)$ for $1<q<\infty$, $1'=\infty$, and $\infty'=1$. We use natural logarithms except in \Secref{sec:upper} and write $t_+\coloneqq\max\{t,0\}$.
\item \emph{Norms.} On $\R^d$ we use Lebesgue measure and on $\Kern$ we use $\nu$. We write $\norm f_p=(\int_{\R^d}|f|^p\dd x)^{1/p}$ for $0<p<\infty$ and $\norm f_{p,\infty}=\sup_{\alpha>0}\alpha|\{x\in\R^d:|f(x)|>\alpha\}|^{1/p}$.
\item \emph{Maximal functions.} We write $M$ for the Hardy--Littlewood maximal operator on $\R^d$, $M_v f=(M(|f|^v))^{1/v}$, and $\ell(Q)$ for the side length of a cube $Q$. Dilations of cubes are concentric.
\item \emph{Averages.} We write $\norm F_{2,Q}\coloneqq(\fint_Q |F(x)|^2\dd x)^{1/2}$. In the $\BMO$ estimates $S_L$ denotes \eqref{eq:modsum} and $M$ in the Lipschitz condition is an integer.
\item \emph{Constants.} Unless otherwise indicated, $X\lesssim Y$ means $X\le CY$ with $C$ depending only on $m,d,\vec p$ and fixed auxiliary cutoffs. For the $\BMO$ estimates only $m,d$ and fixed cutoffs are understood. We write $X\eqsim Y$ when both $X\lesssim Y$ and $Y\lesssim X$ hold.
\end{itemize}

\section[Proofs of Theorem \getrefnumber{th:strong}, Corollary \getrefnumber{cor:everykernel} and Theorem \getrefnumber{th:bmo}]{\texorpdfstring{Proofs of \Thmref{th:strong}, \Corref{cor:everykernel} and \Thmref{th:bmo}}{Proofs of Theorem \getrefnumber{th:strong}, Corollary \getrefnumber{cor:everykernel} and Theorem \getrefnumber{th:bmo}}}\label{sec:proofs}
For \Thmref{th:strong} we bound $T_\Omega^{**}$ on the full product of spaces and test $T_\Omega$ on compactly supported functions. Keeping the kernel fixed gives \Corref{cor:everykernel}. For \Thmref{th:bmo} we first center each annular integral on a cube and then determine when the means can be restored in the maximal estimates.

\subsection{Auxiliary propositions}\label{sub:keys}
\Propref{prop:banach} gives both directions of \Thmref{th:strong} for $p\ge1$ when every $p_i>1$. For $p<1$ the single-$L^1$ estimate in \Propref{prop:weak} enters the proof of \Propref{prop:upper}, and \Propref{prop:lower} treats the converse. We handle $p_i=1$ directly in the proof of \Thmref{th:strong}.

\begin{proposition}\label{prop:banach}
Suppose $1<p_i\le\infty$ for all $i$ and $1\le p<\infty$. For every mean-zero $\Omega\in L\log L(\Kern,\dd\nu)$,
\[
 \norm{T_\Omega^{**}}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^p(\R^d)}
 \lesssim \norm{\Omega}_{L\log L}
\]
and \eqref{eq:jointlimitmain} holds for all $f_i\in L^{p_i}(\R^d)$. There is a real, even, mean-zero $\Omega\in\bigcap_{A<1}L(\log L)^A(\Kern,\dd\nu)$ invariant under block permutations for which the unit tests and the fixed tuple of \Corref{cor:everykernel} exist.
\end{proposition}

\begin{proposition}\label{prop:weak}
Let $1<q<\infty$ and $q'\le r_i\le\infty$ for $2\le i\le m$.
Set $1/p_0\coloneqq 1+\sum_{i=2}^m1/r_i$. For every mean-zero $F\in L^q(\Kern,\dd\nu)$,
\begin{equation}\label{eq:weak}
 \norm{T_F^{**}}_{L^1(\R^d)\times\prod_{i=2}^m L^{r_i}(\R^d)\to L^{p_0,\infty}(\R^d)}
 \lesssim_{m,d,q}\norm F_q .
\end{equation}
Estimate \eqref{eq:weak} is invariant under simultaneous permutations of the factors and the corresponding coordinates of the kernel.
\end{proposition}

We now assume $s=\sum_i a_i>1$ and $\max_i a_i<1$, with $a_i=1/p_i$. With $r$ as in \eqref{eq:critical}, set $z\coloneqq1/r$ and $b\coloneqq1-z$. The geometry needed for both bounds follows from
\[
 \sum_{i\in I}(a_i-b)\le z\qquad(I\subseteq[m]).
\]
Indeed, for $|I|\ge2$ this is \eqref{eq:critical}, with equality exactly on critical sets. For a singleton the inequality is strict since $a_i<1$. The maximum over all subsets is attained by taking just the positive summands. Thus, with
\begin{equation}\label{eq:sets}
 P\coloneqq\{i:a_i>b\},\qquad B\coloneqq\{i:a_i=b\},\qquad\text{and}\qquad I_*\coloneqq P\cup B,
\end{equation}
we have $\sum_{i\in P}(a_i-b)=z$ and $|P|\ge2$. A set is critical precisely when it contains $P$ and is contained in $I_*$. In particular $I_*$ is the unique largest critical set. We write $k\coloneqq|P|$, $h\coloneqq|B|$, $N=k+h$, $\kappa\coloneqq N-1$ and
\begin{equation}\label{eq:u}
 1/u\coloneqq\sum_{i\in I_*}a_i=z+Nb=1+\kappa b,\qquad
 \sigma\coloneqq\sum_{i\notin I_*}a_i=s-1/u .
\end{equation}

To decompose the kernel by size, let $G(t)\coloneqq\inf\{\alpha\ge0:\nu\{|\Omega|>\alpha\}\le t\}$ for $0<t<1$.
Fix a sufficiently large power of two $n_0$ depending only on $m,d$. Set
\begin{equation}\label{eq:rank}
 c_n\coloneqq 2^{-nz}G(2^{-n}-)\quad(n\ge n_0),\qquad c_n\coloneqq0\quad(n<n_0).
\end{equation}
The next proposition estimates the maximal operator by grouping these coefficients into dyadic blocks.
\begin{proposition}\label{prop:upper}
Suppose $s>1$ and $\max_i a_i<1$. Let $\Omega\in L^1(\Kern,\dd\nu)$ have mean zero. For the sequence in \eqref{eq:rank} set
\begin{equation}\label{eq:blockS}
 D_K\coloneqq\left(\sum_{K\le n<2K}c_n^r\right)^{1/r},
 \qquad
 \mathfrak S(c)\coloneqq
 \left(\sum_{\substack{K\ge n_0\\ K\ \mathrm{dyadic}}}
                   (K^{Nb}D_K)^u\right)^{1/u}.
\end{equation}
If $\mathfrak S(c)<\infty$, then
\[
 \norm{T_\Omega^{**}}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^p(\R^d)}
 \lesssim \mathfrak S(c).
\]
For all $f_i\in L^{p_i}(\R^d)$, the integrals over $|\vec y|>\epsilon$ converge absolutely for all $\epsilon>0$ on a common set of full measure, and \eqref{eq:jointlimitmain} holds.
\end{proposition}

The identity $r/u=1+N(r-1)$ also determines the borderline example.
\begin{proposition}\label{prop:lower}
Let $1<p_i\le\infty$ for all $i$ and $0<p<1$. There exists a real, even, mean-zero kernel
\[
 \Omega\in L^r(\log L)^{N(r-1)}(\Kern,\dd\nu)
\]
invariant under permutations of the $m$ blocks, for which
\begin{equation}\label{eq:lower-tests}
 \sup_{\substack{0\le g_i\in C_c^\infty(\R^d)\\ \norm{g_i}_{p_i}=1}}
 \norm{T_\Omega(g_1,\ldots,g_m)}_p=\infty .
\end{equation}
For this $\Omega$ there are also nonnegative $f_i\in C^\infty(\R^d)\cap L^\infty(\R^d)\cap L^{p_i}(\R^d)$ such that the principal value exists everywhere, each finite annular truncation belongs to $L^p$, and
\begin{equation}\label{eq:lower-fixed}
 \lim_{\epsilon\downarrow0,\, R\uparrow\infty}\norm{T_{\Omega,\epsilon,R}(\vec f)}_p
 =\norm{T_\Omega(\vec f)}_p=\infty .
\end{equation}
\end{proposition}

For bounded $f_i$ write $T_{a,b}=T_{\Omega,a,b}(\vec f)$ and recall $\mathcal W_L$ and $S_L$ from \Subsubsecref{sub:bmo}. In \Propref{prop:center} we subtract the average on $Q$ separately for each annulus. In \Propref{prop:gap} we use the ordinary principal value on smooth compactly supported tests.

\begin{proposition}\label{prop:center}
Let $\Omega\in\mathcal C_\omega$, $f_i\in L^\infty(\R^d)$ with $\norm{f_i}_\infty\le1$, and $L\in\N\cup\{\infty\}$. If $S_L(\omega)<\infty$, then for every cube $Q$,
\[
 \left\|\sup_{(a,b)\in\mathcal W_L}|T_{a,b}-(T_{a,b})_Q|\right\|_{2,Q}
 \lesssim_{m,d} S_L(\omega).
\]
\end{proposition}

\begin{proposition}\label{prop:gap}
For each $L\in\N\cup\{\infty\}$ there exist a real odd $\Omega\in\mathcal C_\omega$, a cube $Q$ and subsets $E,G\subseteq Q$ of relative measures bounded below by a positive dimensional constant with the following properties. For finite $L$ there are real $f_i\in C_c^\infty(\R^d)$, $\norm{f_i}_\infty\le1$, and $a>0$ such that the annulus $a<|\vec y|\le 2^La$ contains all nonzero contributions to $T_\Omega(\vec f)(x)$ for every $x\in Q$. Moreover,
\[
 T_{a,2^La}=T_\Omega(\vec f)\ \text{on }Q,\qquad
 \inf_E T_\Omega(\vec f)-\sup_G T_\Omega^{**}(\vec f)
 \ge cS_L(\omega)-C\omega_0 .
\]
For $L=\infty$, one kernel and one pair of sets admit a sequence of such tuples and finite annuli covering all contributions on $Q$. The limit inferior of the displayed difference is at least $cS_\infty(\omega)-C\omega_0$, including $+\infty$ when the sum diverges. The constants $c,C>0$ depend only on $m,d$.
\end{proposition}

\Needspace{4\baselineskip}
\subsection[Proof of Theorem \getrefnumber{th:strong}]{\texorpdfstring{Proof of \Thmref{th:strong}}{Proof of Theorem \getrefnumber{th:strong}}}\label{sub:theorem}
For sufficiency we use \Propref{prop:banach} when $p\ge1$ and \Propref{prop:upper} when $p<1$. The strict inequality at $q=r$ yields summability in \eqref{eq:blockS}. For necessity we use \Propref{prop:banach} and \Propref{prop:lower}, then treat the case $p_i=1$ separately.

\begin{proof}
Suppose first that $1<p_i\le\infty$ and $0<p<\infty$. On $(\Kern,\nu)$, for $1\le v<q<\infty$ and $A,B\in\R$,
\begin{equation}\label{eq:inclusions}
 \norm{\Omega}_{L^v(\log L)^B}\lesssim_{v,q,A,B}\norm{\Omega}_{L^q(\log L)^A},
 \qquad
 \norm{\Omega}_{L^v(\log L)^B}\lesssim_{v,B}\norm{\Omega}_\infty .
\end{equation}
Indeed, $t^v\log^B(e+t)\lesssim 1+t^q\log^A(e+t)$ for $t\ge0$. If $\lambda$ is admissible in \eqref{eq:zyg}, integration with $t=|\Omega|/\lambda$ bounds the first modular by a constant. For $C\ge1$,
\[
 (t/C)^v\log^B(e+t/C)
 \le C^{-v}(1+\log C)^{|B|}t^v\log^B(e+t).
\]
Taking $C$ sufficiently large and then the infimum over $\lambda$ proves the first comparison, even for negative powers. The second follows by using $t=|\Omega|/\norm\Omega_\infty\le1$ for a nonzero bounded kernel. For $v=q<\infty$ and $A\ge B$, the first inequality follows from $\log(e+t)\ge1$.

For $p\ge1$, \eqref{eq:inclusions} and \Propref{prop:banach} give \eqref{eq:strongmain} for $T_\Omega^{**}$ and \eqref{eq:jointlimitmain} throughout the first row of \eqref{eq:power}. Suppose $p<1$. It suffices to take $q=r$ and $A>N(r-1)$ by \eqref{eq:inclusions}. By homogeneity we first assume
\[
 \int_{\Kern}|\Omega|^r\log^A(e+|\Omega|)\dd\nu\le1.
\]
Recall $z=1/r$, $b=1-z$ and $c_n=2^{-nz}G(2^{-n}-)$ for $n\ge n_0$ from \eqref{eq:rank}. For $G_n\coloneqq G(2^{-n}-)$ and $2^{-n-1}<t<2^{-n}$ we have $G(t)\ge G_n$. The distribution identity $|\{t:G(t)>\alpha\}|=\nu\{|\Omega|>\alpha\}$ then gives
\begin{align*}
 \sum_{n\ge n_0}n^A c_n^r
 &\le\sum_{\substack{n\ge n_0\\G_n\le 2^{n/(2r)}}} n^A2^{-n/2}
   +C_{r,A}\sum_{\substack{n\ge n_0\\G_n>2^{n/(2r)}}} 2^{-n}G_n^r\log^A(e+G_n)\\
 &\lesssim_{r,A} 1+\int_0^1 G(t)^r\log^A(e+G(t))\dd t
 \lesssim_{r,A}1 .
\end{align*}
Here $\log(e+G_n)\gtrsim_r n$ in the second sum. For dyadic $K\ge n_0$, \eqref{eq:blockS} now gives
\[
 (K^{Nb}D_K)^r=K^{N(r-1)}\sum_{K\le n<2K}c_n^r
 \le K^{N(r-1)-A}\sum_{K\le n<2K}n^A c_n^r .
\]
The decay $K^{N(r-1)-A}$ is precisely where strict inequality is needed. Taking the $u/r$ power and summing over $K=2^jn_0$ gives
\begin{equation}\label{eq:sumS}
 \mathfrak S(c)^u\lesssim_{r,A}\sum_{j\ge0}(2^j n_0)^{-u[A-N(r-1)]/r}<\infty .
\end{equation}
For a general kernel the same argument applies to $\Omega/\lambda$ for every admissible $\lambda$. Taking the infimum gives $\mathfrak S(c)\lesssim_{r,A}\norm{\Omega}_{L^r(\log L)^A}$. Thus \Propref{prop:upper} gives \eqref{eq:jointlimitmain} and
\[
 \norm{T_\Omega^{**}}_{\prod_{i=1}^m L^{p_i}(\R^d)\to L^p(\R^d)}
 \lesssim_{m,d,\vec p,A}\norm\Omega_{L^r(\log L)^A}.
\]
The independent limits and \eqref{eq:order} give the other two bounds, proving sufficiency.

\emph{Necessity when all $p_i>1$.}
For $p\ge1$, \Propref{prop:banach} excludes $q=1$, $A<1$. For $p<1$, \Propref{prop:lower} excludes equality $A=N(r-1)$ at $q=r$ by \eqref{eq:lower-tests}. By \eqref{eq:inclusions} and the comparison at fixed $q$, the same kernel belongs to every class with $q<r$ or with $q=r$ and $A<N(r-1)$.

\emph{A factor in $L^1$.}
By symmetry assume $a_1=1$. A smooth odd kernel suffices when $p_i>1$ for $i\ge2$~\Fullcite[Corollary~1.10]{CenA}. For an even example allowing further $L^1$ factors, fix a unit vector $v$ and set
\[
 P_2(\theta)\coloneqq\sum_{i<j}\theta_i\cdot\theta_j,\qquad
 R_j\coloneqq4^{j+3},\qquad X_j\coloneqq B(R_jv,R_j/32).
\]
Reflection of one block shows that each summand of $P_2$ has integral zero.
Take $0\le\varphi\le1$ in $C_c^\infty(B(0,1))$ equal to one on $B(0,1/2)$. For $M\ge1$ and $w_j>0$ define
\begin{equation}\label{eq:p2test}
 f_1\coloneqq\varphi,\qquad
 f_{i,M}(y)\coloneqq\sum_{j=1}^M w_j^{a_i} R_j^{-da_i}
 \varphi\big(8(y+R_jv)/R_j\big)\qquad(i\ge2).
\end{equation}
Disjointness of the supports for distinct $j$ gives $\norm{f_{i,M}}_{p_i}\lesssim(\sum_{j=1}^M w_j)^{a_i}$, including $a_i=0$. For $x\in X_j$ each contributing $y_i$ in \eqref{eq:ann} lies in a cone about $v$ of aperture less than $\pi/6$. All scalar products are positive. On $x-y_1\in B(0,1/2)$ and $x-y_i\in B(-R_jv,R_j/16)$ for $i\ge2$, we have $|\vec y|\eqsim R_j$ and $P_2(\vec y/|\vec y|)\gtrsim1$. Hence for $j\le M$,
\begin{align}
 T_{P_2}(f_1,f_{2,M},\ldots,f_{m,M})(x)
 &\gtrsim R_j^{-md}\prod_{i=2}^m w_j^{a_i}R_j^{d(1-a_i)}
 =R_j^{-ds}w_j^{s-1}.\label{eq:p2ball}
\end{align}
For $w_j=1/M$ the factor norms are bounded. By \eqref{eq:order} it suffices to prove divergence for $T_{P_2}$. Disjointness of $X_j$, \eqref{eq:p2ball} and $sp=1$ give
\[
 \norm{T_{P_2}(f_1,f_{2,M},\ldots,f_{m,M})}_p^p
 \gtrsim\sum_{j=1}^M R_j^{d-dsp}w_j^{p(s-1)}=M^p\longrightarrow\infty .\qedhere
\]
\end{proof}

\Needspace{4\baselineskip}
\subsection[Proof of Corollary \getrefnumber{cor:everykernel}]{\texorpdfstring{Proof of \Corref{cor:everykernel}}{Proof of Corollary \getrefnumber{cor:everykernel}}}
\begin{proof}
We fix the spatial exponents throughout and seek a kernel independent of $(q,A)$. For $p_i>1$ at every position, \Propref{prop:banach} and \Propref{prop:lower} provide the fixed kernels and the two families of tests in the respective ranges. By \eqref{eq:inclusions} and the equal-power comparison the kernel belongs to every excluded class. Choosing a normalized test with norm of the image at least $j$ for each $j\in\N$ gives the required sequence.

If some $p_i=1$, we take $p_1=1$ by symmetry. The quadratic kernel $P_2$ above \eqref{eq:p2test} is real, even, bounded and permutation invariant. For the fixed tuple we retain $f_1=\varphi$ and take $M=\infty$ and $w_j=j^{-1-p}$ in \eqref{eq:p2test}. The sums are locally finite, the functions are bounded and smooth, and $\sum_{j\ge1} w_j<\infty$ gives the required $L^{p_i}$ norms. The compact first factor bounds $|y_1|$ by $1+|x|$ on the support of the integrand. For the tail $|\vec y|>1$ we have
\[
 \int_{|\vec y|>1}\frac{|P_2(\vec y/|\vec y|)|}{|\vec y|^{md}}
      \prod_i |f_i(x-y_i)|\dd\vec y
 \lesssim_{\vec f}\int_{\Kern}\log\frac{1+|x|}{|\theta_1|}\dd\nu(\theta)<\infty
\]
since $\nu\{|\theta_1|<t\}\lesssim t^d$. At zero, subtracting $\prod_i f_i(x)$ leaves $O_x(|\vec y|)$ by smoothness. Thus the principal value exists everywhere. Each finite truncation is bounded and supported in $B(0,1+R)$. Positivity on $X_j$ in \eqref{eq:p2ball} gives
\[
 \norm{T_{P_2}(\vec f)}_p^p\gtrsim\sum_{j\ge1}w_j^{1-p}
 =\sum_{j\ge1}j^{-(1-p^2)}=\infty .
\]
Fatou's lemma now gives the divergence in \Corref{cor:everykernel} along every sequence $\epsilon\to0$, $R\to\infty$.
\end{proof}

\Needspace{4\baselineskip}
\subsection[Proof of Theorem \getrefnumber{th:bmo}]{\texorpdfstring{Proof of \Thmref{th:bmo}}{Proof of Theorem \getrefnumber{th:bmo}}}\label{sub:bmomain}
\begin{proof}
\Propref{prop:center} controls the family, and the limit proved in \Subsecref{sub:whole} gives the principal value. For the maxima we must also control the means on each cube. \Propref{prop:gap} gives all four lower bounds on the same tests.

Fix $L\in\N\cup\{\infty\}$, $\Omega\in\mathcal C_\omega$ and $\norm{f_i}_\infty\le1$. Write $T_{a,b}=T_{\Omega,a,b}(\vec f)$. For $\omega_0>0$ we have
\begin{equation}\label{eq:modsize}
 \norm\Omega_\infty\le\omega(2)\le2\omega_0,\qquad
 t\omega_0\le2\omega(t)\quad(0\le t\le2).
\end{equation}
For the first inequality we integrate $\Omega(\theta)-\Omega(\varphi)$ against $\dd\nu(\varphi)$. The second follows from $\omega_0\le\lceil1/t\rceil\omega(t)$ for $0<t\le1$ and monotonicity for $1<t\le2$.

\emph{The family and the principal value.}
Suppose $S_L(\omega)<\infty$. For every cube $Q$, \Propref{prop:center} gives
\begin{align*}
 \sup_{(a,b)\in\mathcal W_L}\fint_Q|T_{a,b}-(T_{a,b})_Q|\dd x
 &\le\left\|\sup_{(a,b)\in\mathcal W_L}|T_{a,b}-(T_{a,b})_Q|\right\|_{2,Q}
 \lesssim S_L(\omega).
\end{align*}
Taking the supremum in $Q$ gives the family bound and covers the fixed window in \eqref{eq:bmofinite} for finite $L$. For $L=\infty$, \Subsecref{sub:whole} gives the limit $F=T_\Omega^{Q_*}(\vec f)$ in \eqref{eq:bmowhole}. Since averages on $Q$ are continuous in $L^2(Q)$,
\[
 T_{a,b}-(T_{a,b})_Q\longrightarrow F-F_Q\quad\text{in }L^2(Q),\qquad
 \norm{[F]}_{\BMO}\lesssim S_\infty(\omega).
\]

\emph{The maximal truncations.}
Fix a cube $Q$ and a nonempty $\mathcal V\subseteq\mathcal W_L$. If $c_Q=\sup_{\mathcal V}|(T_{a,b})_Q|<\infty$, then
\begin{equation}\label{eq:maxmeans}
 \left|\sup_{\mathcal V}|T_{a,b}(x)|-\sup_{\mathcal V}|(T_{a,b})_Q|\right|
 \le\sup_{\mathcal W_L}|T_{a,b}(x)-(T_{a,b})_Q|.
\end{equation}
Continuity in the radii and separability give measurability. For finite $L$, radial integration bounds $|T_{a,b}|$ by $C L\omega_0$ on $\mathcal W_L$, hence $c_Q<\infty$ for either maximum in \eqref{eq:bmofinite}. For $L=\infty$ we restrict the maxima to compactly supported tuples. Then $c_Q\le\fint_Q T_\Omega^{**}(\vec f)\dd x<\infty$ by \eqref{eq:localpark}. On $Q$ a single radius $B_Q$ exceeds all contributing radii, whence $T_\Omega^*(\vec f)=\sup_{0<a<B_Q}|T_{a,B_Q}|$. Taking the corresponding $\mathcal V$ in each case and writing $U=\sup_{\mathcal V}|T_{a,b}|$, we obtain from \eqref{eq:maxmeans} and \Propref{prop:center}
\begin{align*}
 \fint_Q|U-U_Q|\dd x
 &\le2\norm{U-c_Q}_{2,Q}
 \le2\left\|\sup_{(a,b)\in\mathcal W_L}|T_{a,b}-(T_{a,b})_Q|\right\|_{2,Q}
 \lesssim S_L(\omega).
\end{align*}

\emph{Lower estimates.}
For finite $L$, dilation of the tests in \Propref{prop:gap} gives
\[
 \widetilde f_i(x)\coloneqq f_i(ax),\qquad
 T_{\Omega,1,2^L}(\widetilde{\vec f})(x)=T_{a,2^La}(ax).
\]
The dilation preserves relative measures and both maxima in \eqref{eq:bmofinite} include the indicated window. For $L=\infty$ the ordinary principal value exists on these smooth tests even when $S_\infty=\infty$. Both maxima dominate its modulus, and adding a constant leaves mean oscillation unchanged. In the original variables each function $U$, using this representative and one annulus for the family, satisfies
\begin{gather*}
 \inf_E U\ge\inf_E T_\Omega(\vec f),\qquad
 \sup_G U\le\sup_G T_\Omega^{**}(\vec f),\\*
 2\fint_Q|U(x)-U_Q|\dd x\ge\fint_Q\fint_Q |U(x)-U(y)|\dd x\dd y
 \ge\frac{|E||G|}{|Q|^2}\big(\inf_E U-\sup_G U\big).
\end{gather*}
Thus \Propref{prop:gap} gives the lower bound $c'S_L-C'\omega_0$. For $S_\infty=\infty$ the same kernel and tests force all four seminorms to diverge, ruling out even a bounded extension modulo constants.

For a lower bound independent of $L\ge1$, $\Omega(\theta)=\omega_0(\theta_1)_1/2$ belongs to $\mathcal C_\omega$ by \eqref{eq:modsize}. Fix $Y^0=(y_i^0)_{i=1}^m$ of length $3/2$ with $(y_1^0)_1=1$. Take smooth nonnegative bumps bounded by one, equal to one on small balls around $-y_i^0$ and supported on twice those balls. For $x$ near zero all contributions lie in $1<|Y|<2$ and $(y_1)_1>1/2$. The integral over the smaller balls is $\gtrsim\omega_0$. For large $|x|$ every annular integral has absolute value $O(\omega_0|x|^{-md})$ by the fixed support sizes. The preceding comparison on two fixed subcubes proves the lower bound $c\omega_0$. If $C_L$ is any one of the four best constants, then
\[
 c'S_L(\omega)\le C_L+C'\omega_0\le (1+C'/c)C_L .
\]
This proves the lower bounds without a Lipschitz restriction.

\emph{The Lipschitz restriction.}
Let $g$ be the least concave majorant of $\omega$ on $[0,2]$. Explicitly,
\begin{equation}\label{eq:envelope}
 g(t)=\sup\left\{\sum_i\lambda_i\omega(t_i):
 \lambda_i\ge0,\ \sum_i\lambda_i=1,\ 0\le t_i\le2,\ \sum_i\lambda_i t_i=t\right\},
 \qquad \omega\le g\le2\omega .
\end{equation}
The supremum is over finite lists. Mixing lists proves concavity, and Jensen's inequality gives minimality. Replacing $t_i$ by $t_i+\tau(2-t_i)$ for $0\le\tau\le1$ proves monotonicity. The upper comparison follows by averaging $\omega(s)\le(1+s/t)\omega(t)$ for $t>0$. In particular $g(0+)=g(0)=0$.

Let $g_M(t)\coloneqq\min\{g(t),2^M\omega_0t\}$. This nondecreasing concave function vanishes at zero and is therefore subadditive. We have
\[
 \mathcal C_{g_M/2}\subseteq
 \{\Omega\in\mathcal C_\omega:\operatorname{Lip}(\Omega)\le2^M\omega_0\}
 \subseteq\mathcal C_{g_M}.
\]
For $j\le M$ we have $\omega_j\le g_M(2^{-j})\le2\omega_j$, and for $j>M$ we have $g_M(2^{-j})\le2^{M-j}\omega_0$. Thus $S_L(g_M)\eqsim S_{\min(L,M)}(\omega)$ also for $M=0$ and $L=\infty$. The two inclusions therefore give both estimates with the additional restriction.

\emph{Real widths.}
For nonintegral $L>1$, the upper bound follows by allowing all radii of ratio at most $2^{\lceil L\rceil}$ in \Propref{prop:center}. For the lower bound, \Propref{prop:gap} places all contributions on $Q$ in the annulus for $\lfloor L\rfloor$. Increasing its outer radius to $2^La$ leaves the signed integral unchanged on $Q$, and dilation gives the required window. The consecutive sums are comparable, also with the Lipschitz restriction.

For $0<L<1$, integration in $\dd r/r$ gives the upper bound $O(L\omega_0)$. The linear kernel in the preceding test satisfies even the restriction with $M=0$. We center the bumps at $-y_i^0$ with $|Y^0|=1$ and $(y_1^0)_1=2/3$. Uniformly for $x$ near zero the product equals one on a fixed patch of directions for $1<r<\min\{1+c,2^L\}$, and all contributions are nonnegative. Thus $T_{1,2^L}\gtrsim L\omega_0$ there. For large $|x|$, all contributing $Y$ lie in a fixed-radius ball about $(x,\ldots,x)$. Their directions occupy measure $O(|x|^{1-md})$. Each allowed window then costs $O(L\omega_0|x|^{1-md})$. Comparison on two fixed subcubes proves the remaining bounds in \Thmref{th:bmo}.
\end{proof}

\section[Proof of Proposition \getrefnumber{prop:banach}]{\texorpdfstring{Proof of \Propref{prop:banach}}{Proof of Proposition \getrefnumber{prop:banach}}}\label{sec:banach}
The upper bound for $1\le p<\infty$ follows from~\Fullcite[Theorem~1.1]{CenA}. For the converse, \Lemref{lem:mod} gives compact tests for one kernel with all logarithmic moments of order less than one. Separating their translates gives the fixed tuple in \Propref{prop:banach}.

\Needspace{5.9\baselineskip}
\begin{lemma}\label{lem:mod}
There is a real, even, mean-zero kernel $\Omega\in\bigcap_{A<1}L(\log L)^A(\Kern,\dd\nu)$ invariant under block permutations with the following property. For every $1\le p<\infty$ there exist $\xi_j\ge j$ and real $F_{i,j}\in C_c^\infty(B(0,3))$ such that $|F_{i,j}|\le1$ and
\[
 \norm{T_\Omega(F_{1,j},\ldots,F_{m,j})}_{L^p(B(0,1))}\ge2^{(m+3)j}
 \quad\text{and}\quad
 \norm{\partial^\alpha F_{i,j}}_\infty\lesssim_\alpha(1+\xi_j)^{|\alpha|}
\]
for every multi-index $\alpha$.
\end{lemma}

\begin{proof}[Proof of \Propref{prop:banach}]
For $1<p_i\le\infty$ and $1\le p<\infty$, \Fullcite[Theorem~1.1, (1.8)]{CenA} and the limits following (1.8) give the $T_\Omega^{**}$ bound and \eqref{eq:jointlimitmain} with our annuli and measure $\nu$. Recall $a_i=1/p_i$ and $s=\sum_i a_i$.

The tests in \Lemref{lem:mod} satisfy $0<\norm{F_{i,j}}_{p_i}\le |B(0,3)|^{a_i}$ by the support and the lower bound. Dividing by these norms and passing to a subsequence proves the assertion on unit tests. We next combine the tests while controlling their interactions. Write
\[
 P_{\vec f}(x,\vec y)\coloneqq\prod_{i=1}^m f_i(x-y_i),\qquad
 A_R(x)\coloneqq\int_{|\vec y|>R}|K_\Omega(\vec y)P_{\vec f}(x,\vec y)|\dd\vec y .
\]
With $L_j\coloneqq 1+\xi_j$ we choose $x_j$ successively on the positive first coordinate axis such that
\[
 d_{jk}\coloneqq|x_j-x_k|\ge100\,2^{j+k}(L_j+L_k)^{ds+1}\qquad(j\ne k).
\]
For $1\le i\le m$ set
\[
 f_{i,j}(x)\coloneqq2^{-j}L_j^{-da_i}F_{i,j}((x-x_j)/L_j)
 \qquad\text{and}\qquad f_i\coloneqq\sum_{j\ge1} f_{i,j}.
\]
The derivative bound in \Lemref{lem:mod} and scaling in $L^{p_i}$ give
\[
 \norm{\partial^\alpha f_{i,j}}_{p_i}+\norm{\partial^\alpha f_{i,j}}_\infty
 \lesssim_\alpha 2^{-j}((1+\xi_j)/L_j)^{|\alpha|}=2^{-j}.
\]
Hence $f_i\in C^\infty(\R^d)\cap L^\infty(\R^d)\cap L^{p_i}(\R^d)$ and $\sum_{k\ge1}|f_{i,k}|\le1$.

\emph{Existence of the principal value.} For fixed $x$ write $D_k\coloneqq|x-x_k|$, and for finite $J\subseteq\N$ set $f_{i,J}\coloneqq\sum_{k\in J}f_{i,k}$.
Write $\vec f_J=(f_{i,J})_{i=1}^m$ and suppose $D_k>6L_k$ for $k\notin J$. In polar coordinates $\vec y=t\theta$ the $k$th term at position $i$ requires
$\big|t|\theta_i|-D_k\big|\le3L_k$. The radial set is empty for $\theta_i=0$ and otherwise has logarithmic length at most
$\log((D_k+3L_k)/(D_k-3L_k))\lesssim L_k/D_k$.
Telescoping the product and integrating the nonnegative majorants gives
\begin{align*}
 &\int_{\R^{md}}|K_\Omega(\vec y)|\,|P_{\vec f}(x,\vec y)-P_{\vec f_J}(x,\vec y)|\dd\vec y\\
 &\qquad\le\sum_{i=1}^m\sum_{k\notin J}
 \int_{\R^{md}}|K_\Omega(\vec y)f_{i,k}(x-y_i)|\dd\vec y
 \lesssim\norm\Omega_1\sum_{k\notin J}L_k/D_k .
\end{align*}
For each $x$ we choose $J=\{1,\ldots,K\}$ with $K$ large enough that $D_k\ge d_{1k}/2>6L_k$ for $k>K$. The separation of the centers makes the error sum $\sum_{k>K}L_k/D_k$ finite.
The retained product vanishes for $t>\sqrt m\max_{1\le k\le K}(D_k+3L_k)$. Hence $A_1(x)<\infty$ and $A_R(x)\to0$ as $R\to\infty$. At zero \eqref{eq:kernel} allows us to subtract $P_{\vec f}(x,0)$. The bounded first derivatives give
\[
 \int_{|\vec y|\le\epsilon}|K_\Omega(\vec y)|\,|P_{\vec f}(x,\vec y)-P_{\vec f}(x,0)|\dd\vec y
 \lesssim_{\vec f}\epsilon\norm\Omega_1.
\]
Thus $T_\Omega(\vec f)$ exists everywhere with independent radii.

For $x\in B_j\coloneqq B(x_j,L_j)$ we use the same product-difference bound with $J=\{j\}$, since $D_k\ge d_{jk}/2>6L_k$ for $k\ne j$.
With $\vec F_j=(F_{i,j})_{i=1}^m$, $\vec f^{[j]}=(f_{i,j})_{i=1}^m$, and $E_j\coloneqq T_\Omega(\vec f)-T_\Omega(\vec f^{[j]})$, we obtain
\begin{align*}
 |E_j(x)|&\lesssim\norm\Omega_1\sum_{k\ne j}L_k/d_{jk}
 \lesssim\norm\Omega_1 2^{-j}L_j^{-ds},\\
 \norm{E_j}_{L^p(B_j)}&\lesssim\norm\Omega_1 2^{-j}L_j^{d/p-ds}=\norm\Omega_1 2^{-j}.
\end{align*}
For the term with all indices equal to $j$, homogeneity and $sp=1$ give
\begin{align*}
 T_{\Omega,\epsilon,R}(\vec f^{[j]})(x_j+L_j w)
 &=2^{-jm}L_j^{-ds}T_{\Omega,\epsilon/L_j,R/L_j}(\vec F_j)(w),\\
 \norm{T_\Omega(\vec f^{[j]})}_{L^p(B_j)}
 &=2^{-jm}\norm{T_\Omega(\vec F_j)}_{L^p(B(0,1))}\ge2^{3j}.
\end{align*}
Since $p\ge1$, the reverse triangle inequality on $B_j$ gives
\[
 \norm{T_\Omega(\vec f)}_{L^p(B_j)}
 \ge 2^{3j}-\norm{E_j}_{L^p(B_j)}\longrightarrow\infty.
\]

\emph{Finite truncations.} For fixed $0<\epsilon<R$ a term of index $j$ requires $x\in B(x_j,R+3L_j)$.
The union $\mathcal U_R$ of these balls for $L_j\le R$ is bounded since $L_j\ge j$. The truncation is bounded there.
For $L_j>R$ the enlarged balls $B(x_j,4L_j)$ are pairwise disjoint. Thus outside $\mathcal U_R$ all contributing factors have the same index. Absolute integration and $sp=1$ give
\[
 \int_{\R^d\setminus \mathcal U_R}|T_{\Omega,\epsilon,R}(\vec f)(x)|^p\dd x
 \lesssim(\norm\Omega_1\log(R/\epsilon))^p
 \sum_{L_j>R}2^{-jmp}L_j^{d-dsp}<\infty .
\]
To finish \Propref{prop:banach}, Fatou's lemma along any sequence $0<\epsilon_n<R_n$ with $\epsilon_n\to0$, $R_n\to\infty$ gives
\[
 \infty=\norm{T_\Omega(\vec f)}_p^p
 \le\liminf_{n\to\infty}\norm{T_{\Omega,\epsilon_n,R_n}(\vec f)}_p^p .\qedhere
\]
\end{proof}

\Needspace{4\baselineskip}
\subsection[Proof of Lemma \getrefnumber{lem:mod}]{\texorpdfstring{Proof of \Lemref{lem:mod}}{Proof of Lemma \getrefnumber{lem:mod}}}
\begin{proof}
We adapt the equatorial concentration in the proof of~\Fullcite[Corollary~1.4]{CenA}. A single singularity along a hyperplane gives the required moments for every $A<1$. Modulation on a ball gives the real compactly supported tests and their derivative bounds.

Fix a unit vector $e_1\in\R^d$ and set
\[
 Z(\theta)\coloneqq m^{-1/2}\sum_{i=1}^m\theta_i\cdot e_1,\qquad
 V(\theta)\coloneqq
 \frac{1}{|Z(\theta)|\log^2(1/|Z(\theta)|)}
 \qquad(0<|Z(\theta)|<e^{-2}),
\]
with $V=0$ elsewhere. The coordinate $Z$ has density $C_{md}(1-t^2)^{(md-3)/2}$ on $(-1,1)$, comparable to one near zero. With $v=\log(1/|Z|)$, for $A<1$,
\[
 \int_{\Kern}V\log^A(e+V)\dd\nu\eqsim_{m,d,A}\int_2^\infty v^{A-2}\dd v<\infty,\qquad
 \int_{\Kern}V\log(1/|Z|)\dd\nu=\infty .
\]
The kernel $\Omega\coloneqq V-\int_{\Kern}V\dd\nu$ is real, even, invariant under block permutations and has mean zero. Subtracting a constant preserves each of these finite moments, by comparison for large $V$ and boundedness on the remaining set.

Take $0\le\varphi\le1$ in $C_c^\infty(B(0,3))$ equal to one on $B(0,2)$, and let
$f_{i,\xi}(w)\coloneqq\exp(\mathrm i\xi w\cdot e_1/\sqrt m)\varphi(w)$ for $\xi\ge1$. Define
\[
 J(t)\coloneqq\int_0^t\frac{1-\cos v}{v}\dd v
 =\log\max\{1,t\}+O(1)\qquad(t\ge0),
\]
where the bounded error follows by integration by parts on $[1,t]$ for $t>1$. For $|x|\le1$ the cutoffs equal one when $|\vec y|\le1$ and their product vanishes when $|\vec y|>4\sqrt m$. On the unit ball \eqref{eq:kernel} allows subtraction of $\cos(\xi t)$ at each radius $t$. Since
\[
 \int_0^1 [\cos(\xi t Z)-\cos(\xi t)]\,\frac{\dd t}t=J(\xi)-J(\xi|Z|),
\]
polar coordinates give, uniformly for $|x|\le1$,
\begin{align*}
 \Re\left(e^{-\mathrm i\sqrt m\,\xi x\cdot e_1}T_\Omega(\vec f_\xi)(x)\right)
 &=|\Kern|\int_{\Kern}\Omega(\theta)
       \big[J(\xi)-J(\xi|Z(\theta)|)\big]\dd\nu(\theta)+O_{m,d}(\norm\Omega_1)\\
 &=|\Kern|\int_{\Kern} V(\theta)\min\{\log\xi,\log(1/|Z(\theta)|)\}\dd\nu(\theta)+O_{m,d}(1).
\end{align*}
The constant subtracted from $V$ costs $O_{m,d}(1)$ since $\log(1/|Z|)$ is integrable. Monotone convergence shows that the last display tends to infinity uniformly on $B(0,1)$. Writing each exponential as a sum of its cosine and $\mathrm i$ times its sine gives $2^m$ real tuples. The triangle inequality in $L^p(B(0,1))$ shows that one such tuple attains at least $2^{-m}$ times the complex norm. Choosing $\xi_j$ sufficiently large and differentiating the factors proves \Lemref{lem:mod}.
\end{proof}

\section[Proofs of Proposition \getrefnumber{prop:weak} and Lemmas \getrefnumber{prop:dil}--\getrefnumber{prop:long}]{\texorpdfstring{Proofs of \Propref{prop:weak} and \Lemrange{prop:dil}{prop:long}}{Proofs of Proposition \getrefnumber{prop:weak} and Lemmas \getrefnumber{prop:dil}--\getrefnumber{prop:long}}}\label{sec:shell}
For \Propref{prop:upper} we need \Propref{prop:weak} for separated levels, \Lemref{cor:absdil} for one critical factor and \Lemref{prop:long} for distant shells. We use the higher-dimensional estimates of~\Fullcite{CenB}. On the line we transfer the weak bound with common radii and the dilation estimate with a common density.

\Needspace{6\baselineskip}
\subsection[Proof of Proposition \getrefnumber{prop:weak}]{\texorpdfstring{Proof of \Propref{prop:weak}}{Proof of Proposition \getrefnumber{prop:weak}}}
\begin{proof}
For $d\ge2$ we check the hypotheses of~\Fullcite[Proposition~2.3, (2.8)]{CenB}. On the line a lift to the plane gives an average of annular integrals. Two positive annular bounds remove the averaging at the endpoints.

Write $r_1=1$, $r_*=\min_{2\le i\le m}r_i$, and $1/p_0=\sum_{i=1}^m1/r_i$. Simultaneous permutation of the functions and kernel coordinates allows us to assume $r_2\le\cdots\le r_m$.
For $r_*<\infty$ the largest critical ratio is $r_*'$ since
\[
 |I|-\sum_{i\in I}1/r_i\ge (|I|-1)/r_*'
 \qquad (I\subseteq[m],\ |I|\ge2)
\]
with equality for $I=\{1,i\}$ when $r_i=r_*$. Since $r_*\ge q'$, the choice $b=q\ge r_*'$ in~\Fullcite[(2.8)]{CenB} gives \eqref{eq:weak} for $d\ge2$ with constant $C_{m,d}\max(q,q')$, including $r_*=q'$. If $r_*=\infty$, then $p_0=1$ and the first case of the same formula applies by $L^q\hookrightarrow L\log L$. Both bounds are uniform in $r_2,\ldots,r_m$.

\emph{The lift to the plane.} Let $d=1$. Fix $0\le\phi\in C_c^\infty(B_{\R^m}(0,1))$ of integral one.
Write a point of $(\R^2)^m$ as $(u,v)$ with $u,v\in\R^m$ grouping the first and second coordinates. For $H\in L^q(\Sph^{m-1})$, define
\[
 K_{H^\sharp}(u,v)\coloneqq |u|^{-2m}H(u/|u|)\phi(v/|u|)
 \quad(u\ne0),\qquad H^\sharp\coloneqq K_{H^\sharp}|_{\Sph^{2m-1}} .
\]
We set $K_{H^\sharp}=0$ for $u=0$. The kernel is homogeneous of degree $-2m$. On $1<|(u,v)|<2$ the substitution $u=t\theta$, $v=tw$ gives $\dd u\dd v=t^{2m-1}\dd t\dd\sigma(\theta)\dd w$ and $1<t h(w)<2$ for $h(w)\coloneqq(1+|w|^2)^{1/2}$. Hence
\begin{align*}
 \int_{\Sph^{2m-1}} H^\sharp\dd\sigma
 &=\frac1{\log2}\int_{\Sph^{m-1}}H(\theta)\dd\sigma(\theta)
 \int_{\R^m}\phi(w)\int_{1/h(w)}^{2/h(w)}\frac{\dd t}{t}\dd w
 =\int_{\Sph^{m-1}}H\dd\sigma,\\
 \int_{\Sph^{2m-1}} |H^\sharp|^q\dd\sigma
 &=\int_{\Sph^{m-1}}|H|^q\dd\sigma
 \int_{\R^m}|\phi(w)|^q h(w)^{2m(q-1)}\dd w,
\end{align*}
where the second identity follows by integrating $|K_{H^\sharp}|^q|(u,v)|^{2m(q-1)}$ on the same annulus. Passing from $\sigma$ to the respective probability measures gives $\int_{\Sph^{2m-1}} F^\sharp\dd\nu=0$ and $\norm{F^\sharp}_q\lesssim_{m,q}\norm F_q$.

For $0<a<b$ let
\begin{align*}
 D_{a,b}(t)&\coloneqq\int_{\R^m}\phi(w)\one_{\{a<t h(w)\le b\}}\dd w,\\
 S^H_{a,b}(\vec f)(x)&\coloneqq\int_{\R^m}K_H(u)D_{a,b}(|u|)\prod_{i=1}^m f_i(x-u_i)\dd u,
 \qquad S^H_*(\vec f)\coloneqq\sup_{0<a<b}|S^H_{a,b}(\vec f)|.
\end{align*}
For fixed $H$ and $\vec f$, both $S^H_{a,b}$ and $T_{H,a,b}$ converge absolutely on a common set of full measure. In fact, with $z=x-u_1$ and $\mathcal R_t\coloneqq\{u:t<|u|\le2t\}$, H\"older's inequality gives
\begin{align*}
 &\int_\R\int_{\mathcal R_t}|K_H(u)|\prod_{i=1}^m|f_i(x-u_i)|\dd u\dd x\\
 &\qquad\le \norm{f_1}_1\norm{K_H}_{L^q(\mathcal R_t)}
 (4t)^{1/q'}\prod_{i=2}^m(4t)^{1/q'-1/r_i}\norm{f_i}_{r_i}
 \lesssim_{m,q}t^{-\sum_{i=2}^m1/r_i}\norm H_q\prod_{i=1}^m\norm{f_i}_{r_i}.
\end{align*}
Indeed, at fixed $z,u_1$ and for $i>1$,
\[
 \norm{f_i(z+u_1-\cdot)}_{L^{q'}([-2t,2t])}
 \le (4t)^{1/q'-1/r_i}\norm{f_i}_{r_i}.
\]
We integrate $u_1$ over $[-2t,2t]$ and use $\norm{K_H}_{L^q(\mathcal R_t)}\lesssim_{m,q} t^{-m/q'}\norm H_q$. Intersecting the full-measure sets for dyadic $t$ gives absolute convergence on every compact radial interval in $(0,\infty)$. Dominated convergence gives continuity in both radii, allowing rational endpoints in each supremum.

\emph{A common pair of radii.} For $L>0$ let $f_{i,L}(x,s')\coloneqq f_i(x)\one_{[-2L,2L]}(s')$. On the strip $|s|\le L$, every $0<a<b<L$ gives $|s-v_i|\le2L$ throughout the lifted annulus. Absolute convergence and $v=|u|w$ give
\begin{align*}
 T_{F^\sharp,a,b}(\vec f_L)(x,s)
 &=\int_{\R^m}K_F(u)\prod_{i=1}^m f_i(x-u_i)
    \int_{\R^m}\phi(w)\one_{\{a<|u|h(w)\le b\}}\dd w\dd u\\
 &=S^F_{a,b}(\vec f)(x).
\end{align*}
The strip is independent of $a,b$ as long as $0<a<b<L$. Taking the supremum there and using the planar bound gives, for $\alpha>0$,
\begin{align*}
 (2L)^{1/p_0}\alpha\big|\{x:\sup_{0<a<b<L}|S^F_{a,b}(\vec f)(x)|>\alpha\}\big|^{1/p_0}
 &\lesssim_{m,q}\norm{F^\sharp}_q\prod_{i=1}^m\norm{f_{i,L}}_{r_i}\\
 &\lesssim_{m,q}(4L)^{1/p_0}\norm F_q\prod_{i=1}^m\norm{f_i}_{r_i}.
\end{align*}
Here $\norm{f_{i,L}}_{r_i}=(4L)^{1/r_i}\norm{f_i}_{r_i}$ also for $r_i=\infty$. After division by $(2L)^{1/p_0}$ the residual factor is at most $2^m$. The level sets increase as $L\uparrow\infty$, giving
\begin{equation}\label{eq:lifted-weak}
 \norm{S^F_*(\vec f)}_{p_0,\infty}\lesssim_{m,q}\norm F_q\prod_{i=1}^m\norm{f_i}_{r_i}.
\end{equation}

\emph{The two boundary errors.} Since $1\le h(w)\le\sqrt2$ on the support of $\phi$, the error from the two hard cuts satisfies, for $t>0$,
\[
 \big|\one_{\{a<t\le b\}}-D_{a,b}(t)\big|
 \le\sum_{\rho\in\{a,b\}}\one_{\{\rho/\sqrt2<t\le\rho\}}
 \le\sum_{\rho\in\{a,b\}}D_{\rho/2,2\rho}(t).
\]
Indeed, $D_{\rho/2,2\rho}=1$ on $(\rho/\sqrt2,\rho]$ and vanishes outside $(\rho/(2\sqrt2),2\rho]$. With $F_0\coloneqq|F|-\norm F_1$ for the probability measure $\nu$,
\begin{align*}
 |T_{F,a,b}(\vec f)-S^F_{a,b}(\vec f)|
 &\le\sum_{\rho\in\{a,b\}} S^{|F|}_{\rho/2,2\rho}(|\vec f|),\\
 S^1_{\rho/2,2\rho}(|\vec f|)(x)&\lesssim_m
 \rho^{-m}\prod_{i=1}^m\int_{-2\rho}^{2\rho}|f_i(x-v)|\dd v
 \lesssim_m\prod_{i=1}^m M f_i(x),\\
 T_F^{**}(\vec f)(x)&\le S^F_*(\vec f)(x)+2S^{F_0}_*(|\vec f|)(x)
 +C_m\norm F_1\prod_{i=1}^m M f_i(x).
\end{align*}
For $\norm{f_i}_{r_i}=1$ we have $M f_i\le1$ when $r_i=\infty$. Since $\sum_{i=1}^m p_0/r_i=1$, Jensen's inequality and the weak $(1,1)$ maximal theorem give
\[
 \left|\left\{x:\prod_{i=1}^m M f_i(x)>\alpha\right\}\right|
 \le\sum_{i:r_i<\infty}\left|\left\{x:M(|f_i|^{r_i})(x)>\alpha^{p_0}\right\}\right|
 \lesssim_m\alpha^{-p_0}.
\]
Restoring the norms and using \eqref{eq:lifted-weak} for $F$ and $F_0$ proves \eqref{eq:weak} on the line, since $\norm{F_0}_q\le2\norm F_q$ and $1/p_0\le m$. This completes \Propref{prop:weak}.
\end{proof}

\subsection[Proofs of Lemmas \getrefnumber{prop:dil} and \getrefnumber{cor:absdil}]{\texorpdfstring{Proofs of \Lempair{prop:dil}{cor:absdil}}{Proofs of Lemmas \getrefnumber{prop:dil} and \getrefnumber{cor:absdil}}}
\Lemref{prop:dil} gives cancellation when the ratio of the dilation radius to the side length of the cube is fixed. Its dependence on the averaging density in \eqref{eq:dilcost} will allow us to approximate hard truncations in \Lemref{prop:long}. For the short shells in \Secref{sec:upper}, \Lemref{cor:absdil} controls one factor by subtracting the average of $|b_Q|$ on $Q$.

Throughout this section $m\ge2$ and $d\ge1$. Let $\mathcal Q$ be a
family of pairwise disjoint dyadic cubes in $\R^d$ with side lengths
$\ell(Q)$, centers $c_Q$, and $\Lambda\coloneqq\sum_{Q\in\mathcal Q}|Q|<\infty$.
For each integer $\ell\ge0$ set
\[
 k(Q)\coloneqq\ell+\log_2\ell(Q)\qquad\text{and}\qquad
 R_Q\coloneqq 2^{k(Q)}=2^\ell\ell(Q).
\]
Suppose the functions $b_Q$ and a number $\vartheta>0$ satisfy
\begin{equation}\label{eq:dilcubes}
 \supp b_Q\subseteq\overline Q,\quad \int_Q b_Q(z)\dd z=0,\quad\text{and}\quad
 \lambda_Q\coloneqq\norm{b_Q}_1\le\vartheta |Q|
 \quad(Q\in\mathcal Q).
\end{equation}
Constants in this section may depend on $m,d$ and the fixed cutoffs and support radii.

Let $I_0\coloneqq[1/2,2]$ and fix nonnegative
$\Gamma\in C_c^\infty((1/2,2))$ and $\gamma\in C_c^\infty((-1,1))$, each of integral one.
For $1\le n\le m$ let $B\in L^2(\R^{nd})$ be supported in $|\vec v|\le C_0$, where $C_0\ge1$.
Given functions $G_i$ on $\R^d$, define
\begin{equation}\label{eq:dilavg}
 \mathcal A_k(z)\coloneqq
 \int_{I_0}\Gamma(u)\int_{\R^{nd}}B(\vec v)
 \prod_{i=1}^n G_i(z+2^kuv_i)\dd\vec v\dd u
 \qquad(k\in\Z).
\end{equation}

\begin{lemma}\label{prop:dil}
Let $G_i\in L^2(\R^d)$ for $1\le i\le n$. If $n>1$, assume in addition
that $\norm{G_i}_\infty\le1$ for every $i$. Under \eqref{eq:dilcubes},
\begin{equation}\label{eq:dil}
 \sum_{Q\in\mathcal Q}\left|\int_Q b_Q(z)\mathcal A_{k(Q)}(z)\dd z\right|
 \le C_\Gamma\vartheta\,2^{-\ell/8}\sqrt{\Lambda}\,
        \norm{B}_2\sum_{i=1}^n\norm{G_i}_2 .
\end{equation}
The same $B,\Gamma,G_1,\ldots,G_n$ occur in \eqref{eq:dilavg} for every $Q$. For some integer $M_0\ge1$ depending only on $m,d,C_0$, the constants in \eqref{eq:dil} may be chosen to satisfy
\begin{equation}\label{eq:dilcost}
 C_{\Gamma_\delta}\lesssim_\gamma\delta^{-M_0}
 \quad\text{for}\quad
 \Gamma_\delta(u)\coloneqq\delta^{-1}\gamma((u-1)/\delta),
 \qquad 0<\delta<1/8 .
\end{equation}
\end{lemma}

\begin{lemma}\label{cor:absdil}
In \eqref{eq:dilavg} take $n=1$, $B=D\ge0$, and
$G_1=W\ge0$ in $L^2(\R^d)\cap L^{3/2}(\R^d)$. Then
\begin{equation}\label{eq:absdil}
 \sum_{Q\in\mathcal Q}\int_Q |b_Q(z)|\mathcal A_{k(Q)}(z)\dd z
 \lesssim_\Gamma\vartheta\norm D_2
 \left(2^{-\ell/8}\sqrt\Lambda\,\norm W_2
           +\Lambda^{1/3}\norm W_{3/2}\right).
\end{equation}
Here the support and mass bounds in \eqref{eq:dilcubes} suffice.
\end{lemma}

\Needspace{3.5\baselineskip}
\begin{proof}[Proof of \Lemref{prop:dil}]
For $d\ge2$ and fixed $\Gamma$, \eqref{eq:dil} is~\Fullcite[Lemma~3.2, (3.6)]{CenB} with $b_Q/\vartheta$ and support radius $C_0$. The lemma allows arbitrary finite $\Lambda$ and for $n=1$ assumes only $G_1\in L^2$.

For a finite family of disjoint dyadic intervals $Q$ on the line, we choose one dyadic length $L>2\max_Q R_Q$. Each $Q\times[0,L)$ is tiled by dyadic squares $Q\times J$ of side $\ell(Q)$. On these disjoint squares the functions
\[
 b_{Q\times J}(z,s)\coloneqq b_Q(z)\one_J(s)
\]
have zero mean and mass at most $\vartheta |Q\times J|$. The total area is $L\Lambda$ and $k(Q\times J)=k(Q)$. In two dimensions take
\[
 \widetilde B(\vec v,\vec w)\coloneqq B(\vec v)\one_{[0,1]^n}(\vec w),
 \qquad \widetilde G_i(x,s)\coloneqq G_i(x)\one_{[-L,2L]}(s).
\]
The support radius of $\widetilde B$ is at most $C_0+\sqrt m$, its $L^2$ norm is $\norm B_2$, and $\norm{\widetilde G_i}_2=(3L)^{1/2}\norm{G_i}_2$. Each required $L^\infty$ bound is unchanged.
Since $s+R_Q u w_i\in[-L,2L]$ for $s\in J$, $u\in I_0$ and $0\le w_i\le1$, the new pairing on $Q\times J$ is $|J|$ times the old one on $Q$. Summing absolute values gives
\[
 L\sum_Q\left|\int_Q b_Q(z)\mathcal A_{k(Q)}(z)\dd z\right|
 \lesssim_\Gamma \vartheta\,2^{-\ell/8}(L\Lambda)^{1/2}\norm B_2
 (3L)^{1/2}\sum_{i=1}^n\norm{G_i}_2.
\]
Division by $L$ proves \eqref{eq:dil} for finite families. Exhaustion gives the general case.

We justify the dependence on the density in \eqref{eq:dilcost}. Let $X$ be the Fr\'echet space of smooth functions on $\R$ supported in $[3/4,5/4]$, with seminorms $P_j(\psi)=\max_{0\le i\le j}\norm{\psi^{(i)}}_\infty$.
For a finite family $\mathcal Q$, admissible data in \eqref{eq:dil} and complex coefficients $|\epsilon_Q|\le1$, we consider the functional
\[
 \psi\longmapsto
 \frac{\sum_Q\epsilon_Q\int_Q b_Q(z)\mathcal A_{k(Q)}^\psi(z)\dd z}
 {\vartheta\,2^{-\ell/8}\sqrt\Lambda\,\norm B_2\sum_{i=1}^n\norm{G_i}_2},
\]
where $\psi$ replaces $\Gamma$ and zero denominators are omitted. Each functional is continuous by Cauchy--Schwarz in $\vec v$, which gives
\[
 \big|\mathcal A_{k(Q)}^\psi(z)\big|
 \lesssim P_0(\psi)\norm B_2 R_Q^{-d/2}\norm{G_1}_2 .
\]
Each $\psi\in X$ is a linear combination of nonnegative smooth probability densities supported in $(1/2,2)$. Indeed, adding a sufficiently large multiple of a nonnegative smooth cutoff equal to one on $[3/4,5/4]$ to the real and imaginary parts separately gives nonnegative functions, which we normalize when nonzero. For each $\psi$, \eqref{eq:dil} bounds the entire family by a constant depending on this decomposition. The uniform boundedness principle on $X$ therefore gives a single $j$ and a bound $C P_j(\psi)$ uniform in the cubes, $\ell$, the data, and the coefficients. Here $n$ takes only finitely many values. Since $\Gamma_\delta\in X$,
\[
 P_j(\Gamma_\delta)
 =\max_{0\le i\le j}\delta^{-1-i}\norm{\gamma^{(i)}}_\infty
 \le\delta^{-1-j}\max_{0\le i\le j}\norm{\gamma^{(i)}}_\infty.
\]
Taking the supremum over the phases and exhausting $\mathcal Q$ gives \eqref{eq:dilcost} with $M_0=j+1$.
\end{proof}

\Needspace{3.5\baselineskip}
\begin{proof}[Proof of \Lemref{cor:absdil}]
For $z\in Q$, Cauchy--Schwarz gives
$|\mathcal A_{k(Q)}(z)|\lesssim R_Q^{-d/2}\norm D_2\norm W_2$.
Write
\[
 b_Q^\circ\coloneqq |b_Q|-\frac{\lambda_Q}{|Q|}\one_Q,\qquad
 \int_Q b_Q^\circ\dd z=0,\quad\text{and}\quad
 \norm{b_Q^\circ}_1\le 2\vartheta|Q| .
\]
Estimate \eqref{eq:dil} for $n=1$ and $b_Q^\circ$ gives the term involving $2^{-\ell/8}\sqrt\Lambda$ in \eqref{eq:absdil}. For the means,
$c_0\coloneqq\sum_Q(\lambda_Q/|Q|)\one_Q$ satisfies
$\norm{c_0}_3\le\vartheta\Lambda^{1/3}$. For each $v\ne0$ let
$M_e$ be the centered maximal function along lines parallel to
$e=v/|v|$. Changing variables $t=R_Q|v|u$ gives
\[
 \int_{I_0}\Gamma(u) W(z+R_Quv)\dd u
 \lesssim_\Gamma M_eW(z).
\]
By Fubini and the one-dimensional maximal theorem,
$\norm{M_eW}_{3/2}\lesssim\norm W_{3/2}$ uniformly in $e$.
Thus the contribution of the means is bounded by
\[
 C_\Gamma\int_{\R^d}D(v)\int_{\R^d}c_0(z)M_{v/|v|}W(z)\dd z\dd v
 \lesssim_\Gamma\vartheta\Lambda^{1/3}\norm D_2\norm W_{3/2}
\]
by H\"older and the bounded support of $D$. The sum of the mean and mean-zero terms gives \eqref{eq:absdil}.
\end{proof}

\Needspace{5\baselineskip}
\subsection[Proofs of Lemmas \getrefnumber{lem:shellbad} and \getrefnumber{prop:long}]{\texorpdfstring{Proofs of \Lempair{lem:shellbad}{prop:long}}{Proofs of Lemmas \getrefnumber{lem:shellbad} and \getrefnumber{prop:long}}}\label{subsec:shellhard}
\Lemref{lem:shellbad} separates a single interval of complete shells from those meeting either truncation radius. To prove \Lemref{prop:long} we discretize each cut and use \eqref{eq:dil} for sums with fixed coefficients. A decomposition into dyadic intervals then allows the endpoints to vary with $x$.

Choose a nonnegative $\beta_0\in C_c^\infty((1/2,2))$ with $\sum_{k\in\Z}\beta_0(2^{-k}t)=1$ for $t>0$. Then
\begin{equation}\label{eq:radial-partition}
 \beta(t)\coloneqq\int_{I_0}\Gamma(u)\beta_0(t/u)\dd u,\quad
 \supp\beta\subseteq(1/4,4),\quad\text{and}\quad
 \sum_{k\in\Z}\beta(2^{-k}t)=1\quad(t>0).
\end{equation}
For $\vec y\ne0$ write $K_F(\vec y)\coloneqq|\vec y|^{-md}F(\vec y/|\vec y|)$.
The linear involution $\mathcal L\vec t\coloneqq(t_1,t_1-t_2,\ldots,t_1-t_m)$ has determinant of modulus one.

For bounded $F,g_2,\ldots,g_m$ set
$\mathcal H\coloneqq\norm F_\infty\prod_{i=2}^m\norm{g_i}_\infty$ and
define, for $1/4\le\tau\le4$,
\[
 W_{Q,\tau}(x)\coloneqq\int_{\R^{md}}K_F(\vec y)\beta(|\vec y|/R_Q)
      \one_{\{|\vec y|\le\tau R_Q\}} b_Q(x-y_1)
          \prod_{i=2}^m g_i(x-y_i)\dd\vec y .
\]
Write $\beta_\tau(t)\coloneqq\beta(t)\one_{\{t\le\tau\}}$. For fixed $\ell$ set
\begin{equation}\label{eq:shellmax}
 U_\ell(x)\coloneqq
 \sup_{\substack{k\in\Z\\1/4\le\tau\le4}}
       \left|\sum_{k(Q)=k} W_{Q,\tau}(x)\right|
 +\sup_I\left|\sum_{k(Q)\in I}W_{Q,4}(x)\right|,
\end{equation}
where $I$ runs through finite intervals of consecutive integers. The first sum uses one $k$ and one $\tau$ for all its cubes. The second uses one interval for the complete shells.

\begin{lemma}\label{lem:shellbad}
Let $A_\ell(\epsilon,R)$ be the sum over $Q$ of the integrals defining $W_{Q,4}$ restricted to $\epsilon<|\vec y|\le R$. Then $\sup_{0<\epsilon<R}|A_\ell(\epsilon,R)|\le16U_\ell$ a.e.
\end{lemma}

\begin{lemma}\label{prop:long}
Fix $\mathcal Q$ and $\ell$. There is a measurable set $D_\ell$ depending only on these data such that, for all $b_Q$ satisfying \eqref{eq:dilcubes} and all bounded $F,g_2,\ldots,g_m$,
\begin{equation}\label{eq:long}
 |D_\ell|\lesssim2^{-\ell}\Lambda\quad\text{and}\quad
 \int_E U_\ell(x)\dd x\lesssim
 \vartheta\mathcal H\,2^{-c\ell}
       \big(\Lambda+\sqrt{\Lambda|E|}\big)
\end{equation}
for every measurable $E\subseteq D_\ell^c$ of finite measure.
Here $c>0$ depends only on $m,d$. The mean of $F$ is arbitrary and the bounds hold for all finite $\Lambda,\vartheta$.
\end{lemma}

\Needspace{3.5\baselineskip}
\begin{proof}[Proof of \Lemref{lem:shellbad}]
The integral of $\sup_{1/4\le\tau\le4}|W_{Q,\tau}|$ over $\R^d$ is at most $C\mathcal H \lambda_Q$ by absolute integration on the full shell. Hence the sum over cubes converges absolutely a.e. for all cuts simultaneously. Write
\[
 S_{\ell,k}(\tau)\coloneqq\sum_{k(Q)=k}W_{Q,\tau}
 \qquad\text{and}\qquad
 \tau_k(t)\coloneqq\min\{4,\max\{1/4,2^{-k}t\}\}.
\]
For one pair $0<\epsilon<R$ the contribution at this $\ell$ is exactly
\[
 A_\ell(\epsilon,R)=\sum_{k\in\Z}
 \big[S_{\ell,k}(\tau_k(R))-S_{\ell,k}(\tau_k(\epsilon))\big].
\]
Indeed $S_{\ell,k}(1/4)=0$, and the boundary spheres are null. On the possibly empty integer interval
\[
 I(\epsilon,R)\coloneqq\{k\in\Z:\epsilon\le2^{k-2},\ 2^{k+2}\le R\}
\]
the difference equals $S_{\ell,k}(4)$. Every other nonzero term has $k\in J(\epsilon)\cup J(R)$, where
$J(t)\coloneqq\{k\in\Z:2^{k-2}<t<2^{k+2}\}$ has at most four integers. If both cuts meet the same shell, the two partial sums have the same $k$ and use all its cubes. Consequently
\[
 \sup_{0<\epsilon<R<\infty}|A_\ell(\epsilon,R)|
 \le \sup_I\left|\sum_{k\in I}S_{\ell,k}(4)\right|
     +16\sup_{k,\tau}|S_{\ell,k}(\tau)|\le16 U_\ell .\qedhere
\]
\end{proof}

\Needspace{3.5\baselineskip}
\begin{proof}[Proof of \Lemref{prop:long}]
We construct $D_\ell$ before choosing the functions and the testing set $E$. For $C_2=20+\sqrt d$ let
$B_Q\coloneqq B(c_Q,C_2R_Q)$. If $x-y_1\in Q$ and $|\vec y|\le8R_Q$,
then $x,x-y_i\in B_Q$ for every $i$. Choose an integer $b_0$ with
$2^{b_0}>6C_2$. At side $2^j$, $j\in\Z$, we use the $3^d$ dyadic grids
\[
 2^j\big([0,1)^d+v+(-1)^j\alpha\big),
 \qquad v\in\Z^d\quad\text{and}\quad \alpha\in\{0,1/3,2/3\}^d.
\]
For fixed $\alpha$ the scales are nested since $3\alpha\in\Z^d$.
Each coordinate projection of $B_Q$ has length less than $2^{b_0}R_Q/3$.
We assign $B_Q$ to a containing cube $J_Q$ of side $2^{b_0}R_Q$,
using the first suitable grid in a fixed ordering.

Let $\mathcal J_\alpha$ consist of the distinct cubes assigned in grid
$\alpha$. Set $N_\ell\coloneqq2^{(d+1)\ell}$ and
\[
 D_\ell\coloneqq\left\{x:\sum_\alpha\sum_{J\in\mathcal J_\alpha}
                  \one_J(x)>N_\ell\right\}
 \quad\text{and}\quad |D_\ell|\le N_\ell^{-1}\sum_{Q\in\mathcal Q}|J_Q|=2^{b_0d-\ell}\Lambda .
\]
In each grid define the depth
$\operatorname{dep}(J)\coloneqq1+\#\{J'\in\mathcal J_\alpha:J\subsetneq J'\}$,
finite by summability of the volumes. Fix $E\subseteq D_\ell^c$ with
$X\coloneqq|E|<\infty$. We first work with a finite subfamily, retaining
$D_\ell$, the assignments, and the depths of the full family.
If $\mathcal H=0$ the integrals vanish. Otherwise we divide $F$ and
each $g_i$ by their respective $L^\infty$ norms, keeping $\Lambda$
and $\vartheta$ unchanged.

\emph{Smoothing the radial cutoff.} We take the exponent $M_0$ in \eqref{eq:dilcost} for $C_0=8m$ and set $\eta\coloneqq1/(64(M_0+1))$ and
$\delta\coloneqq2^{-4-\eta\ell}$. Choose a grid $\mathcal A$ of
$O(\delta^{-1})$ points in $[1/4,4]$ including both ends with gaps at most $\delta$.
We keep the function $\beta$ in \eqref{eq:radial-partition} fixed. Let $\widetilde W_{Q,a}$ be $W_{Q,a}$ with $\beta_a$ replaced by
\[
 \widetilde\beta_a(t)\coloneqq
 \int_{I_0}\Gamma_\delta(u)\beta_a(t/u)\dd u
 \qquad(a\in\mathcal A).
\]
If $|\tau-a|\le\delta$, the two cutoffs are supported in $[1/8,8]$ and
\[
 |\beta_\tau(t)-\widetilde\beta_a(t)|
 \lesssim\delta+\one_{\{|t-\tau|\le C\delta\}} .
\]
Indeed $|au-\tau|\le5\delta$ on the support of $\Gamma_\delta$,
and $|\beta(t)-\beta(t/u)|\lesssim\delta$ there.
For fixed $y_1$ write $v=|y_1|/R_Q$ and $D=d(m-1)$. The thin shell
in $(y_2,\ldots,y_m)$ has volume at most a constant times
\[
 R_Q^D\left[\big((\tau+C\delta)^2-v^2\big)_+^{D/2}
 -\big((\tau-C\delta)_+^2-v^2\big)_+^{D/2}\right]
 \lesssim R_Q^D\delta^{\min(1,D/2)} .
\]
The exponent is $1/2$ for $m=2,d=1$. Integrating in $y_1$ gives
\[
 \sup_{\substack{1/4\le\tau\le4\\|\tau-a|\le\delta}}|W_{Q,\tau}-\widetilde W_{Q,a}|
 \lesssim\delta^{1/2} \lambda_Q R_Q^{-d}\one_{B_Q}.
\]
At fixed $k$, approximating $\tau$ by the same $a$ for every $Q$ with $k(Q)=k$ controls the partial shell sum. For the interval of complete shells $a=4$ suffices. Since $\{k\}$ is itself an interval, \eqref{eq:shellmax} gives
\[
 U_\ell\lesssim\delta^{1/2}\sum_Q \lambda_Q R_Q^{-d}\one_{B_Q}
    +\sum_{a\in\mathcal A}\sup_I
       \left|\sum_{k(Q)\in I}\widetilde W_{Q,a}\right|.
\]
The integral of the thin-shell error $\delta^{1/2}\sum_Q \lambda_Q R_Q^{-d}\one_{B_Q}$ is $O(\vartheta\delta^{1/2}\Lambda)$, independently of the grid size.

\emph{A bound uniform in the signs.} For fixed $a\in\mathcal A$ and complex coefficients $|\epsilon_Q|\le1$ we claim that
\begin{equation}\label{eq:shellsign}
 \int_E\left|\sum_Q\epsilon_Q\widetilde W_{Q,a}(x)\right|\dd x
 \lesssim\vartheta\left(2^{-\ell/16}\Lambda
         +\delta^{-M_0}2^{-3\ell/32}\sqrt{\Lambda X}\right).
\end{equation}
If $|E\cap B_Q|\le2^{-\ell/16}|B_Q|$, then
$|\widetilde W_{Q,a}|\lesssim \lambda_Q R_Q^{-d}\one_{B_Q}$ gives
$\int_E|\widetilde W_{Q,a}|\dd x\lesssim 2^{-\ell/16}\lambda_Q$.
Let $\mathcal Q_+$ consist of the remaining cubes and let $V\coloneqq\bigcup_{Q\in\mathcal Q_+}3B_Q$.
Every point of $V$ has maximal average of $\one_E$ at least
$c_d2^{-\ell/16}$, whence $|V|\lesssim2^{\ell/16}X$.

For a complex $h$ with $|h|\le\one_E$, let $G_1=h$ and $G_i=g_i\one_V$ for $i>1$. For $Q\in\mathcal Q_+$ the choice of $B_Q$ ensures that all the arguments of the $g_i$ lie in $V$. Expanding $\widetilde\beta_a$, setting $z=x-y_1$ and $\vec y=R_Qu\mathcal L\vec t$ gives
\begin{align}
 \int_{\R^d}h(x)\widetilde W_{Q,a}(x)\dd x
 &=\int_Q b_Q(z)\int_{I_0}\Gamma_\delta(u)\int_{\R^{md}}
 B(\vec t)\prod_{i=1}^m G_i(z+R_Qu t_i)\dd\vec t\dd u\dd z,\label{eq:shellpair}\\
 B(\vec t)&\coloneqq K_F(\mathcal L\vec t)\beta_a(|\mathcal L\vec t|).\notag
\end{align}
Indeed $x=z+R_Qu t_1$ and $x-y_i=z+R_Qu t_i$ for $i>1$, while the Jacobian $(R_Qu)^{md}$ cancels the homogeneity factor. Since $B$ is supported in $|\vec t|\le 8m$ and $\norm B_2\lesssim1$, boundedness of the factors and $b_Q\in L^1$ justify Fubini. This same $B$ serves every remaining cube.

The cancellation used in \eqref{eq:dil} is that of $b_Q$, allowing
arbitrary mean for $F$.
By \eqref{eq:shellpair} and \Lemref{prop:dil} with density $\Gamma_\delta$,
\begin{align*}
 \left|\int_{\R^d}h(x)\sum_{Q\in\mathcal Q_+}\epsilon_Q\widetilde W_{Q,a}(x)\dd x\right|
 &\le\sum_{Q\in\mathcal Q_+}\left|\int_Q b_Q(z)\mathcal A_{k(Q)}^{\Gamma_\delta}(z)\dd z\right|\\
 &\lesssim\vartheta\delta^{-M_0}2^{-\ell/8}\sqrt\Lambda
             \big(X^{1/2}+|V|^{1/2}\big)
 \lesssim\vartheta\delta^{-M_0}2^{-3\ell/32}\sqrt{\Lambda X}.
\end{align*}
The supremum over $|h|\le\one_E$ gives the $L^1(E)$ norm of the sum over $\mathcal Q_+$. The discarded cubes cost at most $C2^{-\ell/16}\sum_Q\lambda_Q\le C2^{-\ell/16}\vartheta\Lambda$, proving \eqref{eq:shellsign}.

The coefficients $\epsilon_Q$ in \eqref{eq:shellsign} are independent
of $x$, while the interval $I$ can vary with $x$. In one grid the
distinct assigned cubes containing $x\notin D_\ell$ form a chain of at most
$N_\ell$ members with consecutive depths. Along the chain the scale
$k(Q)=\log_2\ell(J_Q)-b_0$ strictly decreases with depth, with all
terms assigned to the same cube taken together. Terms with
$x\notin J_Q$ vanish. With omitted terms set to zero, restricting $k(Q)$ to $I$ selects an
interval of depths, possibly empty.

\emph{Intervals of depths.} Fix $a$ and the grid. Let $S_b$ denote the
sum of $\widetilde W_{Q,a}$ at depth $1\le b\le N_\ell$, and let $S_H\coloneqq\sum_{b\in H}S_b$.
Let $\mathcal P_j$ be the dyadic partition of $\{1,\ldots,N_\ell\}$
into blocks of length $2^j$. Each interval of depths splits into
maximal dyadic blocks, at most two at each length since each proper
maximal block has a parent crossing an endpoint. Hence
\[
 \sup_{1\le r\le s\le N_\ell}\left|\sum_{b=r}^s S_b\right|
 \le 2\sum_{j=0}^{(d+1)\ell}
                 \left(\sum_{H\in\mathcal P_j}|S_H|^2\right)^{1/2}.
\]
For each $j$, Khintchine's inequality bounds the integral of the
square function on $E$ by a constant times
\[
 \mathbb E\int_E\left|\sum_{H\in\mathcal P_j}\epsilon_H S_H(x)\right|\dd x .
\]
The $\epsilon_H$ are independent random signs. For each realization, \eqref{eq:shellsign} applies with $\epsilon_Q$ equal to the sign of the block containing $\operatorname{dep}(J_Q)$ and zero for cubes in other grids or at depth exceeding $N_\ell$. Summing the resulting estimates over lengths, grids, and $a$ yields
\[
 \int_E U_\ell(x)\dd x\lesssim
 \vartheta\left[\delta^{1/2}\Lambda+
 (1+\ell)\delta^{-1}
 \left(2^{-\ell/16}\Lambda+
       \delta^{-M_0}2^{-3\ell/32}\sqrt{\Lambda X}\right)\right].
\]
The grid size contributes $\delta^{-1}$ only to the sums with fixed cuts. Our choice $\delta=2^{-4-\eta\ell}$ gives
\[
 \tfrac1{16}-\eta>\eta/2,\qquad
 \tfrac3{32}-(M_0+1)\eta=\tfrac5{64}>\eta/2.
\]
Both strict inequalities absorb $1+\ell$. Restoring $\mathcal H$ gives \eqref{eq:long} for finite families with $c=\eta/2$.

For the full family, $\sup_{1/4\le\tau\le4}|W_{Q,\tau}|\lesssim
\mathcal H \lambda_Q R_Q^{-d}\one_{B_Q}$ by absolute integration.
The majorants have summable integrals since $\sum_Q \lambda_Q\le\vartheta\Lambda$.
Thus the sums converge absolutely a.e., uniformly in $k,\tau,I$.
Continuity in $\tau$ by dominated convergence allows rational cuts
for measurability. Fatou's lemma gives \eqref{eq:long} with the same $D_\ell$, completing \Lemref{prop:long}.
\end{proof}

\section[Proof of Proposition \getrefnumber{prop:upper}]{\texorpdfstring{Proof of \Propref{prop:upper}}{Proof of Proposition \getrefnumber{prop:upper}}}\label{sec:upper}
\Lemref{lem:upfixed} reduces \Propref{prop:upper} to summation over differences of levels in $P$.
In \Lemref{prop:uprow}, \Propref{prop:weak} handles separated levels and \Lemref{prop:long} the distant shells.
For short shells \Lemref{lem:upshort} distributes $(K^{Nb}D_K)^u$ over $O(K)$ labels in \eqref{eq:updual}, yielding $E_K/K$ in \eqref{eq:upgain}.

Assume $s>1$ and $\max_i a_i<1$. By \eqref{eq:sets} and \eqref{eq:u},
\[
 P=\{i:a_i>b\},\quad B=\{i:a_i=b\},\quad I_*=P\cup B,
 \quad\text{and}\quad 1/u=z+Nb ,
\]
where $z=1/r$, $b=1-z$, $k=|P|\ge2$, $h=|B|$, $N=k+h$, and $\kappa=N-1$.

We use $\sigma=\sum_{i\notin I_*}a_i=s-1/u$ and logarithms to base two. Unless restricted further, $K$ runs over dyadic integers $K\ge n_0$, $n$ over integers $n\ge n_0$, and the level indices $v,w,L,t$ over $\Z$.
If $c=0$, then $\Omega=0$ almost everywhere by \eqref{eq:rank}.
Otherwise homogeneity allows us to assume $\mathfrak S(c)=1$ and $\norm{f_i}_{p_i}\le1$. For the dyadic blocks of \eqref{eq:blockS} let $E_K\coloneqq (K^{Nb}D_K)^u$.
Since $0<u<1$ and $1/u-1/r=Nb$,
\[
 \sum_K E_K=1,\qquad
 \sum_{K\le n<2K}c_n^u\le K^{1-u/r}D_K^u=E_K,\quad\text{and}\quad
 \sum_{n\ge n_0} c_n\le\left(\sum_{n\ge n_0}c_n^u\right)^{1/u}\le1.
\]
We start with simple functions of bounded support and a nonempty finite family
$\mathcal F$ of pairs $0<\epsilon<R<\infty$.

\emph{Kernel pieces.} To estimate absolute tails later we also allow an arbitrary mean before centering. Write
$\mathcal C\Phi\coloneqq\Phi-\int_{\Kern}\Phi\dd\nu$.
Order the sphere by decreasing $|\Omega|$, splitting ties by nonatomicity.
Restrict $\Omega$ to ranks $(2^{-n},2^{1-n}]$ for $n\ge n_0$ to obtain $\Omega_n$.
Denote the remaining part by $\Omega_{\rm in}$. Then
\[
 \nu\{\Omega_n\ne0\}\le2^{-n},\qquad
 \norm{\Omega_n}_\infty\le2^{nz}c_n,\quad\text{and}\quad
 \norm{\Omega_{\rm in}}_\infty\le2^{n_0z}c_{n_0}.
\]
For a finite set $\mathcal K$ of dyadic integers $K\ge n_0$ let
\[
 \Psi_K\coloneqq\sum_{K\le n<2K}\Omega_n,\qquad
 \widetilde\Psi_K\coloneqq\mathcal C\Psi_K,\quad\text{and}\quad
 \Omega^\circ\coloneqq\mathcal C\Omega_{\rm in}+\sum_{K\in\mathcal K}\widetilde\Psi_K .
\]

\emph{Levels of the functions.} For $i\in I_*$ and $w\in\Z$ define
\[
 f_{i,w}\coloneqq f_i\one_{\{2^w\le |f_i|^{p_i}<2^{w+1}\}},\qquad
 \dd\mu_{i,w}(x)\coloneqq |f_{i,w}(x)|^{p_i}\dd x,\quad\text{and}\quad
 m_{i,w}\coloneqq\mu_{i,w}(\R^d).
\]
Each $(v_i)_{i\in P}\in\Z^P$ determines $v=\min_{i\in P}v_i$, $\Delta_i=v_i-v$ and $H=\max_{i\in P}\Delta_i$. Thus
\[
 \Delta\in\mathcal D_H\coloneqq
 \{\Delta\in\{0,\ldots,H\}^{P}:\min_{i\in P}\Delta_i=0,\ \max_{i\in P}\Delta_i=H\}.
\]
Choose the least $i_0$ attaining $H$ and the least $i_1\ne i_0$ attaining zero, also for $H=0$.
With $c_P\coloneqq\min_{i\in P}(a_i-b)>0$,
\[
 \Delta_*\coloneqq\sum_{i\in P\setminus\{i_0\}}\Delta_i\le(k-2)H
 \quad\text{and}\quad
 \lambda_\Delta\coloneqq\sum_{i\in P}(a_i-b)(H-\Delta_i)
 \ge(a_{i_1}-b)H\ge c_PH .
\]
For fixed $\Delta$ we label $P$ by $v$ and each $i\in B$ by $w_i$. Set
\[
 \mu_v\coloneqq\sum_{i\in P}\mu_{i,v+\Delta_i},\quad
 m_v\coloneqq\mu_v(\R^d),\quad\text{and}\quad
 \mu\coloneqq\sum_{v\in\Z}\mu_v\otimes\delta_v+
             \sum_{i\in B}\sum_{w\in\Z}\mu_{i,w}\otimes\delta_w .
\]
Thus $\sum_v m_v\le k$ and $\mu(\R^d\times\Z)\le N$. On subsets of $\R^d\times\Z$ we write $\mu_v$ and $\mu_{i,w}$ for the corresponding measures at labels $v$ and $w$, keeping the summands distinct even if $v=w$.

Let $f_i^{v,\Delta}\coloneqq f_{i,v+\Delta_i}$ on $P$ and $f_i^{v,\Delta}\coloneqq f_i$ elsewhere. Define
\[
 F_\Delta(x)\coloneqq\sum_{v\in\Z}\max_{(\epsilon,R)\in\mathcal F}
       |T_{\Omega^\circ,\epsilon,R}(\vec f^{\,v,\Delta})(x)|.
\]
\begin{lemma}\label{lem:upfixed}
There is a constant $c>0$ depending only on $m,d,\vec p$ such that
\begin{equation}\label{eq:upfixed}
 \norm{F_\Delta}_p\lesssim 2^{-cH}
\end{equation}
uniformly in $\Delta$, the retained blocks, and $\mathcal F$.
\end{lemma}

For mean-zero $\Omega$, summation of \eqref{eq:upfixed} and passage to the limit will give, for all $f_i\in L^{p_i}(\R^d)$,
\begin{equation}\label{eq:upfinal}
 \norm{T_\Omega^{**}(\vec f)}_p\lesssim
                \mathfrak S(c)\prod_{i=1}^m\norm{f_i}_{p_i}.
\end{equation}

\emph{The distribution estimate.} For fixed $\Delta$ we shall integrate \eqref{eq:uprow} to obtain \eqref{eq:upfixed}.
Its dependence on the factors outside $I_*$ is needed when $\sigma>0$.

For $L\in\Z$ write $x=2^{-L/d}x'$. On $I_*$ use
$2^{-La_i}f_{i,w}(2^{-L/d}x')$.
Its $p_i$th power in modulus is the density of the image of $\mu_{i,w}$.
The mass is unchanged and the rescaled function has height at most $2^{a_i(w-L+1)}$.
We suppress primes and use the same notation for each measure and its image. In particular, a cube $S$ of original volume $|S|$ has rescaled volume $2^L|S|$.

Let $D\coloneqq\{i:0<a_i<b\}$. Choose $\tau_0>0$ with
$0<a_i-2\tau_0<a_i+2\tau_0<b$ for $i\in D$.
For $B_L>0$ let $g_i=\sum_t g_{i,t}$, $i\in D$, be finite sums satisfying
\begin{align}
 \norm{g_{i,t}}_\infty&\lesssim 2^{a_i t+\tau_0|t|}
 \quad\text{and}\quad
 \norm{g_{i,t}}_{1/d_{i,t}}\lesssim B_L^{d_{i,t}}2^{-\tau_0|t|},
 \label{eq:upaux}\\
 d_{i,t}&\coloneqq
 \begin{cases}a_i+2\tau_0,&t\ge0,\\ a_i-2\tau_0,&t<0.\end{cases}\notag
\end{align}
The implicit constants depend only on the exponents. At $a_i=0$ take functions bounded by one.
Define $F_{\Delta,L}$ by these substitutions in $F_\Delta$, with the rescaled factors in $I_*$
and the supremum over all $0<\epsilon<R<\infty$ in place of the finite maximum.

\begin{lemma}\label{prop:uprow}
Fix $\Delta$, the kernel, and the functions in $I_*$. There exist $b_L^0>0$ with
$\sum_L b_L^0\lesssim1$ such that for every $B_L\ge b_L^0$ and all remaining factors satisfying \eqref{eq:upaux} on $D$ and bounded by one at $a_i=0$,
\begin{equation}\label{eq:uprow}
 \big|\{x\in\R^d:F_{\Delta,L}(x)>C2^{-cH}\}\big|\lesssim B_L .
\end{equation}
The constants are uniform in $\Delta,L$ and the retained blocks.
\end{lemma}

\Propref{prop:weak} handles separated levels and \Lemref{prop:long} the long shells.
For the short shells we first determine the range of levels to which the weight will be applied.

Expand on $B$ at levels $\mathbf w=(w_i)_{i\in B}$. Write $u_i\coloneqq v_i-L$ on $P$ and $u_i\coloneqq w_i-L$ on $B$.
The rescaled piece has height $O(2^{a_i u_i})$ and is nonzero on a set of measure at most $2^{-u_i}m_{i,L+u_i}$. A zero piece contributes nothing. For each nonzero piece the $L^{1/d_i}$ norm for $0\le d_i\le1$ is at most
\begin{equation}\label{eq:uppiece}
 C2^{(a_i-d_i)u_i}m_{i,L+u_i}^{d_i}.
\end{equation}

Call a choice of $L,v,K,\mathbf w$ central if
\begin{equation}\label{eq:upcentral}
 c_1K\le v-L\le C_1K,\qquad H\le C_2\log K,\quad\text{and}\quad
 |w_i-L|\le C_1K\quad(i\in B).
\end{equation}
On $D$ retain $|t|\le C_1K$. Choose $C_1,C_2$ sufficiently large and $0<c_1<1/(2\kappa)$ as in the proof of \Lemref{prop:uprow}. Set $C_3\coloneqq2C_1+1$.

For $K\le n<2K$ and $D_K>0$ define
\begin{equation}\label{eq:upsplit}
 \lambda_n\coloneqq E_K\frac{c_n^r}{D_K^r},
 \qquad A_n\coloneqq(E_K/K)^N,\quad\text{and}\quad
 F_n\coloneqq n+\log(\lambda_n/A_n)\quad(c_n>0).
\end{equation}
If $D_K=0$, set $\lambda_n=A_n=0$. We use $F_n$ only for $c_n>0$.
For $D_K>0$ the identity $E_K^{z+Nb}=K^{Nb}D_K$ gives
\[
 \lambda_n^z A_n^b=\frac{E_K^{z+Nb}c_n}{D_K K^{Nb}}=c_n,\qquad
 \sum_{K\le n<2K}\lambda_n=E_K,\quad\text{and}\quad \sum_{n\ge n_0}\lambda_n=1.
\]
The block identities $\lambda_n^z A_n^b=c_n$ and $\sum_{K\le n<2K}\lambda_n=E_K$ also hold when $D_K=0$.
To use the same weight at every level let $C_4\coloneqq\kappa(C_1+C_3)$, $\lambda\coloneqq 1/(8\kappa)$ and
\[
 \rho_j\coloneqq\sum_{l\in\Z}2^{-\lambda|j-l|}
 \left((1+|l|)^{-2}+\sum_{K:\,|l|\le C_4 K} E_K/K\right)
 \qquad(j\in\Z).
\]
The term $l=j$ supplies the two lower bounds below. Comparing adjacent translates of the geometric factor and summing first in $j$ give
\begin{align}
 &\rho_j\ge(1+|j|)^{-2},\qquad
 \rho_j\ge E_K/K\quad (|j|\le C_4K),\notag\\
 &|\log\rho_{j+1}-\log\rho_j|\le\lambda,\qquad
 \sum_{j\in\Z}\rho_j\lesssim 1+\sum_K E_K\lesssim1.
 \label{eq:updual}
\end{align}
The same weight works for all $\Delta,L,\mathcal K$ and for both $\Omega$ and $|\Omega|$ before centering.
With $\rho_{w,L}\coloneqq\rho_{\kappa(w-L)}$ set
\[
 \sigma_L\coloneqq \int_{\R^d\times\Z}\rho_{w,L}\dd\mu(x,w)
 =\sum_v\rho_{v,L}m_v+\sum_{i\in B}\sum_w\rho_{w,L}m_{i,w}.
\]
For fixed $w$ the indices $\kappa(w-L)$ are distinct. Thus $\sum_{L\in\Z}\sigma_L\le N\sum_{j\in\Z}\rho_j$.

For fixed $v,L$ write $\rho\coloneqq\rho_{v,L}$ and decompose the rescaled
$\mu_v$ at density $\rho^{-1}$. The maximal dyadic cubes
$Q$ of density greater than $\rho^{-1}$ satisfy
\begin{equation}\label{eq:upcz}
 |Q|/\rho<\mu_v(Q)\le 2^d|Q|/\rho\quad\text{and}\quad
 \sum_Q|Q|\le \rho m_v .
\end{equation}
Write $f$ for the rescaled $f_{i_0,v+H}$, $b_Q\coloneqq(f-\av_Q f)\one_Q$,
and $f^0\coloneqq f-\sum_Q b_Q$. With $D_0=2^{-(1-a_{i_0})(v+H-L)}$ we have
\begin{equation}\label{eq:upcz2}
 \norm{b_Q}_1\lesssim D_0\mu_v(Q),\qquad
 \norm{f^0}_1\lesssim D_0m_v,\quad\text{and}\quad
 \norm{f^0}_\infty\lesssim D_0/\rho .
\end{equation}

For each $L$, remove the dilates $(20+4\sqrt d)Q$ of the cubes for all $v$ and the set where
the Hardy--Littlewood maximal function of the measure
$\int_\Z\rho_{w,L}\dd\mu(\cdot,w)$ in rescaled coordinates exceeds one.
Denote the remaining set by $\mathcal G_L$.
For $i\in D$ and each half $t\ge0$ or $t<0$, remove also the points where the maximal $L^{1/d_{i,t}}$ average of the sum of $|g_{i,t}|$ on that half exceeds one. Call the resulting set $\mathcal G_L'$.
Since $a_i+2\tau_0<b$ on $D$, all factors outside $I_*$ have bounded averages of a common power greater than $1/b$ on balls centered in $\mathcal G_L'$, uniformly for $|t|\le C_1K$ partial sums.
We select cubes using $\mathcal G_L$, independently of these factors, and integrate on $\mathcal G_L'$. This order ensures that the sequence in \Lemref{prop:uprow} can be fixed before choosing the functions on $D$.

For $Q$ at level $v$, let $R_Q=2^\ell\ell(Q)$ and use the radial
partition in \eqref{eq:radial-partition}. For a nonnegative function $F$
on $\Kern$ define
\[
 \mathcal I_Q(F)\coloneqq
 \int_{\mathcal G_L'}\int_{\R^{md}}\frac{F(\vec y/|\vec y|)}{|\vec y|^{md}}
 \beta(|\vec y|/R_Q)
 |b_Q(x-y_{i_0})|\prod_{i\ne i_0}|h_i(x-y_i)|\dd\vec y\dd x .
\]
Here $h_i$ is the rescaled piece at level $v_i$ for $i\in P\setminus\{i_0\}$,
the rescaled piece at $w_i$ for $i\in B$, and the function used in
$F_{\Delta,L}$ elsewhere, restricted to $|t|\le C_1K$ for $i\in D$.
Write $\mathcal I_{Q,n}\coloneqq\mathcal I_Q(|\Omega_n|)$ and
$\mathcal I_{Q,K}^{\,0}\coloneqq\mathcal I_Q(|\int_{\Kern}\Psi_K\dd\nu|)$,
where the latter argument is a constant on $\Kern$.

\begin{lemma}\label{lem:upshort}
Fix $C_6>1$. There exist $b_L^\sharp\ge0$, independent of the functions
outside $I_*$ and of $B_L$, such that $\sum_L b_L^\sharp\lesssim1$ and
\begin{equation}\label{eq:upshort}
 \sum_{v,K,\mathbf w}\ \sum_{0\le\ell\le C_6K}\ \sum_Q
 \left(\mathcal I_{Q,K}^{\,0}+\sum_{K\le n<2K}\mathcal I_{Q,n}\right)
 \lesssim 2^{-c_PH/2}b_L^\sharp .
\end{equation}
The outer sum is over the central choices in \eqref{eq:upcentral} and the inner sum over all selected cubes at $v,L$.
The constants may depend on $C_6$.
\end{lemma}

For $0\le\ell\le C_6K$, the possible $x$ for a fixed
$Q$ lie in a ball of radius $CR_Q$ about its center. Retain $Q$
if this ball meets $\mathcal G_L$. A fixed enlargement contains $Q$
and all points sampled by the shell, including the dilations below.

In the original coordinates choose a half-open cube $S$ from the $3^d$ grids in the proof of \Lemref{prop:long}, once per $L,v,Q,\ell$. At the first scale exceeding three times the enlarged diameter, boundaries in each coordinate are a third of the scale apart. Hence one such cube contains the enlarged ball. Thus $2^L|S|\eqsim R_Q^d$ and $\mu_v(Q)\le\mu_v(S)$, evaluating $Q$ after rescaling and $S$ before it.

\emph{Rectangles in space and level.} For $0\le\ell\le K$ fix $v,\ell$ and one grid. Attach to $S$ the label interval
\[
 I_K\coloneqq
 \begin{cases}
 [v-C_3K,v+C_3K]\cap\Z,& h>0,\\
 \{v\},&h=0,
 \end{cases}
 \quad\text{and set}\quad R\coloneqq S\times I_K .
\]
By \eqref{eq:upcentral}, $I_K$ contains $v$ and every $w_i$.

For each occurrence of $R$ define
\[
 M\coloneqq\frac{\mu(R)}{2^L|S|},\qquad
 \alpha/2<\frac{\mu_v(S)}{\mu(R)}\le\alpha,\qquad M_P\coloneqq\alpha M,
 \quad\text{and}\quad T\coloneqq M_P\rho ,
\]
where $\alpha\in\{1,1/2,1/4,\ldots\}$. For a function $H_0$ on $R$ write
$\langle H_0\rangle_R\coloneqq\mu(R)^{-1}\int_R H_0\dd\mu$.

\begin{lemma}\label{lem:uprect}
For $0\le\ell\le K$ the dyadic integers $K$ admit a partition
into a bounded number of classes such that any two intersecting
rectangles in one class are nested. Each occurrence satisfies
\begin{equation}\label{eq:updens}
 M\langle\rho_{w,L}\rangle_R\lesssim1\quad\text{and}\quad T\lesssim1 .
\end{equation}
Fix a class and a value of $\alpha$. Take any finite family
of the corresponding rectangles, counting equal rectangles only once.
Each lies in a unique maximal rectangle $R_0=S_0\times I_{K_0}$. We have
\begin{equation}\label{eq:uptop}
 m_0\coloneqq\mu_v(S_0),\qquad
 \mu(R_0)\le 2m_0/\alpha,\quad\text{and}\quad \sum_{R_0}m_0\le m_v .
\end{equation}
On $R_0$ let $\mathcal M$ take the supremum of $\mu$-averages of
absolute values over all rectangles of the family containing a given
point, including $R_0$. We use this same operator for every $n,L$.
The weak $(1,1)$ and strong $(a,a)$ bounds for $\mathcal M$, $1<a<\infty$, are uniform in $\mu$ and in the finite family.
\end{lemma}

All occurrences still contribute to the integral. At fixed
$v,L,\ell,n,\mathbf w$, even if several $Q$ give the same $S$,
the cubes $Q$ are disjoint by \eqref{eq:upcz}.

On $R_0$ set $\chi_{iw}\coloneqq\mu_{i,w}(R_0)/\mu(R_0)$ for $i\in B$. These local proportions satisfy $\sum_w\chi_{iw}\le1$ and stay fixed as $n,L,Q$ vary. We omit labels with $\chi_{iw}=0$, whose integrals vanish by the choice of $S$. For a tuple $\mathbf w$
and a rectangle $R$, take the least integer $g_i\ge0$ with
\[
 \mu_{i,w_i}(R)/\mu(R)\le 2^{g_i}\chi_{i,w_i}.
\]
Set $G\coloneqq\sum_{i\in B}g_i$ and $X\coloneqq\prod_{i\in B}\chi_{i,w_i}$.
For a fixed $\mathbf g$, let $E_{iw}$ be the union of all rectangles of
the family inside $R_0$ on which $\mu_{i,w}(R)/\mu(R)>2^{g_i-1}\chi_{iw}$ if $g_i>0$,
and take $E_{iw}=R_0$ if $g_i=0$. Write
$E_{\mathbf w}\coloneqq\bigcap_{i\in B}E_{i,w_i}$ and
$e_{\mathbf w}\coloneqq\mu_v(E_{\mathbf w})/m_0$. Thus the source points
at label $v$ for this tuple occupy mass at most $m_0 e_{\mathbf w}$
under $\mu_v$.

\begin{lemma}\label{lem:upmass}
If $h>0$, then for $0<\eta<1$,
\begin{equation}\label{eq:upevents}
 e_{\mathbf w}\lesssim\min(1,\alpha^{-1}2^{-G/h})\quad\text{and}\quad
 \sum_{\mathbf w}Xe_{\mathbf w}\lesssim_\eta\alpha^{-\eta}2^{-G}.
\end{equation}
The tuples can be divided into groups indexed by nonnegative integers
$q_i$, $i\in B$, such that within each group the map
\begin{equation}\label{eq:upinj}
 \mathbf w\longmapsto (s_i)_{i\in B},\qquad
 s_i\coloneqq\lfloor w_i-\log \chi_{i,w_i}\rfloor ,
\end{equation}
is injective and $\sum_{\mathbf w}X\lesssim2^{-Q_*}$, where
$Q_*=\sum_{i\in B}q_i$.
\end{lemma}

If $h=0$, then $I_K=\{v\}$ and $\mu(R)=\mu_v(S)$. Hence
$\alpha=1$. We use the single empty tuple, $X=e_{\mathbf w}=1$,
$G=Q_*=0$, and $E_{\mathbf w}=R_0$. Write $h_+\coloneqq\max(1,h)$.

The next lemma separates the sum over $n,L,\mathbf w$ from the
sum over $Q$. Set
\[
 H_L\coloneqq(k-1)(v-L)+\Delta_*+\sum_{i\in B}(w_i-L)\quad\text{and}\quad
 \mathcal B\coloneqq M_P^{k-1}M^h X2^G.
\]

\begin{lemma}\label{lem:upshift}
Fix a central choice of $v,L,K,\mathbf w$ and $K\le n<2K$.
For some $c'>0$ we have
\begin{align}
 \sum_Q\mathcal I_{Q,n}
    &\lesssim 2^{-\lambda_\Delta}c_n K^C m_v 2^{-c' K}
          &&(K<\ell\le C_6K),\label{eq:upinter}\\
 \sum_Q\mathcal I_{Q,K}^{\,0}
    &\lesssim 2^{-\lambda_\Delta}K^C m_v2^{-Kb}
          &&(0\le\ell\le C_6K).\label{eq:upmeans}
\end{align}
For $0\le\ell\le K$ retain rows with $c_n>0$, since $\mathcal I_{Q,n}=0$
on the other rows. Fix $v,\ell$, a grid, a class of $K$, $\alpha$,
a finite family as in \Lemref{lem:uprect}, a maximal rectangle $R_0$,
and groups $\mathbf g,\mathbf q$. For every sufficiently small
$\xi>0$ there are nonnegative numbers $d'=d'_{n,L,\mathbf w}$
and $Z_Q=Z_{Q,n,L,\mathbf w}$, independent of $B_L$ and of the
functions outside $I_*$, such that
\begin{equation}\label{eq:updsum}
 \sum_{n,L,\mathbf w}d'_{n,L,\mathbf w}\lesssim1,\qquad
 Z_Q\lesssim1,\quad\text{and}\quad
 \sum_Q\mu_v(Q)Z_Q\lesssim m_0\,2^{-c_4\ell}.
\end{equation}
The first sum counts each distinct triple $(n,L,\mathbf w)$ in these groups once,
irrespective of the number of associated cubes. We require \eqref{eq:upcentral},
$K\le n<2K$, and $\ell\le K$. The last sum runs over distinct cubes $Q$
at a fixed triple, with $R\subseteq R_0$. Here $c_4>0$ depends only on $m,d,\vec p$.
There are $\tau,\delta,\varepsilon>0$ with
$\tau<1$, $\delta<1/2$, and $\varepsilon<z$,
such that, for $\overline M\coloneqq M^{1-\tau}\rho^{-\tau}$ and
$E(t)\coloneqq2^{-\varepsilon|t|}$,
\begin{align}
\mathcal I_{Q,n}
 &\lesssim 2^{-\lambda_\Delta}\mu_v(Q)
 \alpha^{(k-1)b-\xi}2^{\xi G} Z_Q^\delta
 (d')^z(A_n X2^G\overline M^\kappa)^b\notag\\
 &\qquad{}\times E(H_L-n-\log\lambda_n-\log X
                         -\kappa\log\overline M+\log d').\label{eq:upshift}
\end{align}
A term with $d'=0$ is interpreted as zero.
\end{lemma}

To prove \eqref{eq:upshift} we compare the volume of the kernel set with the support bound $C2^{-H_L}\mathcal B$ on $I_*\setminus\{i_0\}$.

Choose a smooth probability density $\Gamma_1$ supported in $(1,2)$.
For $a$ in this interval use coordinates
\[
 w=x-y_{i_0},\qquad x=w+R_Qa V_{i_0},\quad\text{and}\quad
 x-y_i=w+R_Qa V_i\quad(i\ne i_0).
\]
Write $\mathcal U_n$ for the set of $\vec V$ on which the vector
$(y_i/(R_Qa))_i$ has length in $[1/8,4]$ and direction in $\{\Omega_n\ne0\}$.
By the triangle inequality $|V_i|\le8$ throughout this set. Define
\[
 \dd\pi_Q(w)\coloneqq\frac{|b_Q(w)|}{D_0\mu_v(Q)}\dd w\quad\text{and}\quad
 \pi_Q(Q)\lesssim1 .
\]
On $\mathcal E_Q\coloneqq Q\times(1,2)\times\prod_{i=1}^m\{|V_i|\le8\}$ use the measure
\[
 \dd\Pi\coloneqq \one_{\mathcal G_L'}(w+R_QaV_{i_0})
          \dd\pi_Q(w)\,\Gamma_1(a)\dd a\dd\vec V .
\]

For $i\ne i_0$ let $F_i(w,a)\coloneqq\{V_i:|V_i|\le8,\ h_i(w+R_QaV_i)\ne0\}$, up to null sets. For each $i\in B$ in succession, replace each $V_i$-section of $\mathcal U_n$ and the set $F_i(w,a)$ by concentric balls about zero of the respective volumes. Let $V$
be the product of the following factors at $i\ne i_0$. On
$I_*\setminus\{i_0\}$ take $2^{bu_i}$ times the indicator of the
set $F_i(w,a)$, centered for $i\in B$ and unchanged otherwise.
Off $I_*$ take $|h_i(w+R_Qa V_i)|$.

The shells $2^{-c_i-1}<|B(0,|V_i|)|\le2^{-c_i}$, $c_i\in\Z$, $i\in B$, partition the centered kernel set up to null coordinate planes. For $B=\varnothing$ use one empty index $\mathbf c$. Integrating the indicator of piece $\mathbf c$ in all coordinates except $V_{i_1}=y$ gives $m_{n,\mathbf c}(y)$.

Within $|y|\le8$ order the points with $m_{n,\mathbf c}(y)>0$ by decreasing marginal, breaking ties by increasing first coordinate. The rank of $y$ is the measure of the points preceding it. For $0<s<|\{m_{n,\mathbf c}>0\}|$ take the values above $m^*_{n,\mathbf c}(s)$ and enough of the equality set to reach measure $s$. Such a cut exists since coordinate hyperplanes are null. Thus ranks below $s$ have measure $s$ and the marginal in rank order is $m_{n,\mathbf c}^*$ a.e. We use its right-continuous version, extended by zero at and beyond the support measure.

For $\iota=(n,\jmath,\mathbf c)$, $\jmath\in\Z$, let $U_\iota$ be the indicator of this kernel piece restricted to ranks $(2^{-\jmath-1},2^{-\jmath}]$, and $m_\iota$ its marginal in $y$. For fixed $\Delta$ and centering order, $U_\iota$ depends only on $\Omega_n,\jmath,\mathbf c$. In particular it is independent of $v,L,\ell,Q,\mathbf w$, the test functions, and the truncation radii. Set
\begin{equation}\label{eq:upmarg}
 \upsilon_\iota\coloneqq 2^{-\jmath}
              m_{n,\mathbf c}^*(2^{-\jmath-1})\quad\text{and}\quad
 e_\iota\coloneqq 2^n\upsilon_\iota .
\end{equation}

\begin{lemma}\label{lem:upfour}
In sums over $\jmath,\mathbf c$ we retain only $\upsilon_\iota>0$. For $0\le\ell\le K$ we have
\begin{equation}\label{eq:upipos}
 \mathcal I_{Q,n}\lesssim 2^{-\lambda_\Delta}\mu_v(Q)2^{nz}c_n
             \sum_{\jmath,\mathbf c}\int_{\mathcal E_Q} U_\iota V\dd\Pi .
\end{equation}
\begin{equation}\label{eq:upmargsum}
 \norm{m_\iota}_\infty\le2^\jmath\upsilon_\iota,\qquad
 \norm{m_\iota}_1\le\upsilon_\iota,\quad\text{and}\quad
 \sum_{\jmath,\mathbf c} e_\iota\lesssim1\quad\text{for each } n .
\end{equation}
Set $U^0\coloneqq v-L-\log M_P$ and
$y_i^0\coloneqq w_i-L-\log \chi_{i,w_i}-g_i-\log M$ for $i\in B$.
There are constants $\varepsilon_0>0$ and
$0<\delta_0<\min(1,2z,2b)$ such that
$\int_{\mathcal E_Q} U_\iota V\dd\Pi/(\upsilon_\iota^z\mathcal B^b)$ is bounded by
a constant times each of the four quantities
\[
 2^{-\varepsilon_0|H_L+\log\upsilon_\iota-\log\mathcal B|},\quad
 2^{-\min(z,b)|\jmath-U^0|},\quad
 2^{-b\sum_{i\in B}|c_i-y_i^0|},\quad\text{and}\quad
 (Z_{Q,\iota}/\sqrt T)^{\delta_0}.
\]
The nonnegative $Z_{Q,\iota}$ satisfy
\begin{equation}\label{eq:upZ}
 Z_{Q,\iota}\lesssim\sqrt T\quad\text{and}\quad
 \sum_Q\mu_v(Q)Z_{Q,\iota}
 \lesssim m_0(2^{-\ell/8}+2^{-(v-L+\log\rho)/6})
 \lesssim m_0\,2^{-c_4\ell},
\end{equation}
where the sum runs over distinct $Q$ for fixed $R_0,L,v,\ell,\iota$.
Here the $Z_{Q,\iota}$ are independent of the functions outside $I_*$.
The reduction \eqref{eq:upipos} with one integral, the fourth
bound and the first sum estimate in \eqref{eq:upZ} also
hold for $K<\ell\le C_6K$ with the indicator of the entire centered
set in place of $U_\iota$, $\upsilon_\iota=C2^{-n}$, $M_P=M=C K^2$,
$X=1$, $G=0$, $m_0=m_v$, and $Q$ ranging over all the retained cubes.
For all $0\le\ell\le C_6K$ we have $\int_{\mathcal E_Q} V^{1/b}\dd\Pi\lesssim K^{2\kappa}$.
\end{lemma}

\Needspace{4\baselineskip}
\begin{proof}[Proof of \Propref{prop:upper}]
Consider $F_\Delta$ in \Lemref{lem:upfixed} in the original coordinates. We have $\#\mathcal D_0=1$. For $H\ge1$, inclusion-exclusion and the two extremal indices give
\[
 \#\mathcal D_H=(H+1)^k-2H^k+(H-1)^k\le k(k-1)(H+1)^{k-2}.
\]
Expanding on $P$ at fixed radii gives $\max_{\mathcal F}|T_{\Omega^\circ,\epsilon,R}(\vec f)|\le\sum_\Delta F_\Delta$.
By $p$-subadditivity and \Lemref{lem:upfixed},
\[
 \left\|\max_{\mathcal F}|T_{\Omega^\circ,\epsilon,R}(\vec f)|\right\|_p^p
 \le\sum_{H\ge0}\sum_{\Delta\in\mathcal D_H}\norm{F_\Delta}_p^p
 \lesssim\sum_{H\ge0}(H+1)^{k-2}2^{-cpH}\lesssim1 .
\]
As $\mathcal K$ exhausts the dyadic blocks,
$\norm{\mathcal C\Omega-\Omega^\circ}_1\le2\sum_{K\notin\mathcal K}\norm{\Psi_K}_1\to0$.
The error on each annulus is at most
$C\log(R/\epsilon)\norm{\mathcal C\Omega-\Omega^\circ}_1\prod_i\norm{f_i}_\infty$,
uniformly small on each fixed finite $\mathcal F$. Fatou's lemma on the $p$th powers preserves the bound for that maximum. Increasing $\mathcal F$ to all rational pairs $0<\epsilon<R$ gives the rational supremum by monotone convergence. Absolute integration on finite annuli gives continuity in both radii and hence the full supremum.

Now take $\int_{\Kern}\Omega\dd\nu=0$ and let
$\mu_\Omega\coloneqq\norm\Omega_1$ and $\Omega_0\coloneqq|\Omega|-\mu_\Omega$.
Using $|\Omega_n|$ and $|\Omega_{\rm in}|$ on the same rank sets before centering gives the bound for $\Omega_0$ with the same $c_n$ and the weight in \eqref{eq:updual}.
Restoring norms, for simple functions of bounded support we obtain
\[
 \norm{T_\Omega^{**}(\vec f)}_p+\norm{T_{\Omega_0}^{**}(\vec f)}_p
 \lesssim \mathfrak S(c)\prod_i\norm{f_i}_{p_i}
 \qquad\text{and}\qquad \mu_\Omega\lesssim \mathfrak S(c)
\]
by the rank bounds and $\sum_n c_n\le \mathfrak S(c)$.

\emph{Absolute convergence at infinity.} For general $f_i$ choose nonnegative simple $h_{i,l}\uparrow |f_i|$ of bounded support.
Set $V\coloneqq\liminf_{l\to\infty}T_{\Omega_0}^{**}(\vec h_l)$.
By Fatou's lemma $\norm V_p\lesssim \mathfrak S(c)\prod_i\norm{f_i}_{p_i}$.
We keep the centered integral on the entire annulus. For the constant part, H\"older on the coordinate balls of radius $2^{j+1}\epsilon$ on each shell $2^j\epsilon<|\vec y|\le2^{j+1}\epsilon$ gives
\[
 T_{|\Omega|,\epsilon,R}(\vec h_l)
 \le T_{\Omega_0}^{**}(\vec h_l)+
 C\mu_\Omega\sum_{j\ge0}(2^j\epsilon)^{-ds}\prod_i\norm{f_i}_{p_i}.
\]
Write $K_\Omega(\vec y)=|\vec y|^{-md}\Omega(\vec y/|\vec y|)$. The majorant is independent of $R$. At every $x$ with $V(x)<\infty$, monotone convergence first in $R$ and then in $l$ on the left and the lower limit on the right give for all $\epsilon>0$
\[
 \int_{|\vec y|>\epsilon}|K_\Omega(\vec y)|\prod_i|f_i(x-y_i)|\dd\vec y
 \le V(x)+C\mu_\Omega\epsilon^{-ds}\prod_i\norm{f_i}_{p_i}.
\]
Choose simple $f_{i,l}$ of bounded support tending pointwise to $f_i$ with $|f_{i,l}|\le|f_i|$ by approximating modulus and phase separately. On each tail $|\vec y|>1/j$, $j\in\N$, $|K_\Omega(\vec y)|\prod_i|f_i(x-y_i)|$ is an integrable majorant. Dominated convergence gives convergence uniformly over $\epsilon\ge1/j$, $R>\epsilon$, and the limiting integrals are continuous in both radii. Fatou's lemma on the $p$th powers of finite maxima and the same rational exhaustion give \eqref{eq:upfinal} for the original functions.

\emph{Convergence at the origin.} For $0<\delta\le1$ write
$\mathcal O_\delta(\vec f)\coloneqq\sup_{0<\epsilon<R<\delta}|T_{\Omega,\epsilon,R}(\vec f)|$
and $\mathcal O_0\coloneqq\lim_{\delta\downarrow0}\mathcal O_\delta$.
If all $p_i$ are finite, choose $f_{i,l}\in C_c^\infty(\R^d)$ tending to $f_i$ in $L^{p_i}$.
Subtracting $\prod_i f_{i,l}(x)$ by cancellation leaves an $O_l(|\vec y|)$ difference at the origin. Thus $\mathcal O_0(\vec f_l)=0$.
The difference between the two annular integrals telescopes into terms with the tuples
$\vec g_{i,l}\coloneqq(f_1,\ldots,f_{i-1},f_i-f_{i,l},f_{i+1,l},\ldots,f_{m,l})$.
By $p$-subadditivity and \eqref{eq:upfinal},
\begin{align*}
 \norm{\mathcal O_0(\vec f)}_p^p
 &\le\sum_i\norm{T_\Omega^{**}(\vec g_{i,l})}_p^p\\
 &\lesssim \mathfrak S(c)^p\sum_i\norm{f_i-f_{i,l}}_{p_i}^p
        \prod_{j\ne i}(\norm{f_j}_{p_j}+\norm{f_{j,l}}_{p_j})^p
 \longrightarrow0 .
\end{align*}

\emph{Infinite exponents.} If $Z=\{i:a_i=0\}$ is nonempty, set $\widehat a_i=b/2$ on $Z$ and $\widehat a_i=a_i$ elsewhere. For every $I\subseteq[m]$,
\[
 z-\sum_{i\in I}(\widehat a_i-b)
 =\sum_{i\in P\setminus I}(a_i-b)+\sum_{i\in I\setminus I_*}(b-\widehat a_i)\ge0.
\]
Equality holds precisely for $P\subseteq I\subseteq I_*$. Hence \eqref{eq:critical} gives the same $r$, while $\widehat s=s+|Z|b/2>1$.
In particular $z,b,N,h,u$ and $\mathfrak S(c)$ are unchanged. For integers $M\ge2$ define $f_i^{(M)}\coloneqq f_i\one_{B(0,M+1)}$ on $Z$ and $f_i^{(M)}\coloneqq f_i$ elsewhere. Then
\begin{align*}
 \norm{f_i^{(M)}}_{2/b}&\le |B(0,M+1)|^{b/2}\norm{f_i}_\infty
       &&(i\in Z),\\
 \mathcal O_\delta(\vec f)(x)&=\mathcal O_\delta(\vec f^{\,(M)})(x)
       &&(x\in B(0,M),\ 0<\delta\le1).
\end{align*}
The finite exponent argument at $1/\widehat p=\widehat s$ gives $\mathcal O_0(\vec f)=0$ a.e.\ on $B(0,M)$. We retain \eqref{eq:upfinal} and the absolute tail estimate at the original exponents.

For fixed $\Omega,\vec f$ discard the null sets from the tail estimate, the approximations, and the balls with integer $M\ge2$. On the remaining set the Cauchy criterion at zero and absolute convergence at infinity give the principal value $T_\Omega(\vec f)$.
Indeed, for $0<\epsilon<1/M$ and $R>M$,
\[
 |T_{\Omega,\epsilon,R}(\vec f)-T_\Omega(\vec f)|
 \le \mathcal O_{1/M}(\vec f)+
 \int_{|\vec y|>M}|K_\Omega(\vec y)|\prod_i|f_i(x-y_i)|\dd\vec y\longrightarrow0
\]
as $M\to\infty$, uniformly in the indicated radii.
Absolute tail convergence followed by the limit at zero gives $|T_\Omega(\vec f)|\le T_\Omega^*(\vec f)\le T_\Omega^{**}(\vec f)$. The supremum of the error over these radii equals the supremum over rational pairs by continuity. Its $p$th power is bounded by $2^p(T_\Omega^{**}(\vec f))^p\in L^1$ by \eqref{eq:upfinal}. Dominated convergence proves \eqref{eq:jointlimitmain} in the stronger form
\[
 \lim_{M\to\infty}
 \left\|\sup_{\substack{0<\epsilon<1/M\\R>M}}
 |T_{\Omega,\epsilon,R}(\vec f)-T_\Omega(\vec f)|\right\|_p=0 .\qedhere
\]
\end{proof}

\Needspace{3.8\baselineskip}
\subsection[Proof of Lemma \getrefnumber{lem:upfixed}]{\texorpdfstring{Proof of \Lemref{lem:upfixed}}{Proof of Lemma \getrefnumber{lem:upfixed}}}\label{sub:uprows}
\begin{proof}
We deduce \eqref{eq:upfixed} from the distribution estimate \eqref{eq:uprow}.
The factors with $0<a_i<b$ must be normalized at the volume specified by \Lemref{prop:uprow}.
To arrange these volumes in decreasing order, we regularize the sequence $b_L^0$ by setting
\[
 B_L\coloneqq\sum_{j\in\Z}2^{-|L-j|/4} b_j^0\qquad\text{and}\qquad
 j(L)\coloneqq L-\log B_L .
\]
Then $B_L\ge b_L^0$, $\sum_L B_L\lesssim1$, and
\[
 2^{-1/4}\le B_{L+1}/B_L\le2^{1/4}
 \quad\Longrightarrow\quad 3/4\le j(L+1)-j(L)\le5/4 .
\]
Each integer occurs at most twice as $\lfloor j(L)\rfloor$, since $j(L+2)-j(L)\ge3/2$.

To normalize the functions outside $I_*$, we use right-continuous decreasing rearrangements for Lebesgue measure. For $i\in D$, $w\in\Z$, and $j\in\R$, define
\[
 X_{i,w}\coloneqq2^{-w}f_i^*(2^{-w-1})^{p_i}\quad\text{and}\quad
 e_{i,j}\coloneqq\sum_{t\in\Z}2^{-\tau_0|t|}
                       X_{i,\lfloor j\rfloor+t}^{a_i}.
\]
We may assume $f_i\ne0$, whence $e_{i,j}>0$. By monotonicity and Minkowski's inequality in $\ell^{p_i}$,
\begin{align*}
 X_{i,w}&\le4\int_{2^{-w-2}}^{2^{-w-1}}f_i^*(s)^{p_i}\dd s\qquad\text{and}\qquad\sum_w X_{i,w}\le4,\\
 \left(\sum_L e_{i,j(L)}^{p_i}\right)^{1/p_i}
 &\le\sum_t2^{-\tau_0|t|}\left(2\sum_w X_{i,w}\right)^{a_i}\lesssim1 .
\end{align*}
Fix $j=j(L)$. For $w=\lfloor j\rfloor+t$, we restrict $f_i$ to volume ranks $(2^{-w-1},2^{-w}]$, splitting ties. Rescaling the argument by $2^{-L/d}$ and dividing by $2^{ja_i}e_{i,j}$ gives $g_{i,t}$, which satisfies
\begin{align*}
 \norm{g_{i,t}}_\infty
 &\le 2^{(w-j)a_i} X_{i,w}^{a_i}/e_{i,j}
 \le 2^{a_it+\tau_0|t|},\\
 |\{g_{i,t}\ne0\}|&\le 2^{L-w-1}\le B_L2^{-t},\\
 \norm{g_{i,t}}_{1/d_{i,t}}
 &\le B_L^{d_{i,t}}2^{(a_i-d_{i,t})t+\tau_0|t|}
 =B_L^{d_{i,t}}2^{-\tau_0|t|}.
\end{align*}
This proves \eqref{eq:upaux}. For $a_i=0$, $f_i(2^{-L/d}\,\cdot)$ retains its $L^\infty$ norm.

The change of variables in \eqref{eq:ann} sends $(\epsilon,R)$ to
$2^{L/d}(\epsilon,R)$ and cancels the Jacobian by homogeneity.
Restoring heights costs $2^{L/u}$ on $I_*$ and $2^{j\sigma}\prod_{i\in D}e_{i,j}$ on $D$.
Thus for the sum $F_{\Delta}^{(L,J)}$ in the original coordinates restricted to $|t|\le J$ on $D$,
\[
 |\{F_{\Delta}^{(L,J)}>\gamma_L\}|\le s_L,\qquad
 \gamma_L\coloneqq C2^{-cH}2^{L/u+j\sigma}\prod_{i\in D}e_{i,j},
 \quad\text{and}\quad s_L\coloneqq C'2^{-L}B_L=C'2^{-j}
\]
by \eqref{eq:uprow}, with $C,C'$ independent of $L,J$.
For fixed $L$, the disjoint rank restrictions on $D$ exhaust the nonzero sets of the original functions. On the finite family $\mathcal F$, dominated convergence applies since the factors are bounded, the truncated kernels are integrable and only finitely many $v$ contribute. Hence
$\one_{\{F_\Delta>\gamma_L\}}\le\liminf_J\one_{\{F_\Delta^{(L,J)}>\gamma_L\}}$.
Fatou's lemma gives $F_\Delta^*(s_L)\le \gamma_L$.

The bounds $2^{3/4}\le s_{L-1}/s_L\le2^{5/4}$ imply that $[s_L,s_{L-1})$, $L\in\Z$, partition $(0,\infty)$. Since $1/p=1/u+\sigma$, we have $2^{-j+pL/u+pj\sigma}=B_L^{p/u}$ and therefore
\begin{align*}
 \norm{F_\Delta}_p^p
 &=p\int_0^\infty y^{p-1}|\{F_\Delta>y\}|\dd y
 =\sum_L\int_{s_L}^{s_{L-1}} F_\Delta^*(t)^p\dd t
 \le\sum_L(s_{L-1}-s_L)\gamma_L^p\\
 &\lesssim 2^{-cpH}\sum_L B_L^{p/u}\prod_{i\in D} e_{i,j(L)}^p\\
 &\lesssim 2^{-cpH}\left(\sum_L B_L\right)^{p/u}
                   \prod_{i\in D}\left(\sum_L e_{i,j(L)}^{p_i}\right)^{p/p_i}
 \lesssim 2^{-cpH}.
\end{align*}
Here H\"older's exponents are $u/p$ and $p_i/p$ for $i\in D$.
When $D=\varnothing$ we have $u=p$ and the sum reduces to $\sum_L B_L$.
Thus the distribution integral gives the decay in $H$ in \eqref{eq:upfixed}, proving \Lemref{lem:upfixed}.
\end{proof}

\Needspace{3.8\baselineskip}
\subsection[Proof of Lemma \getrefnumber{prop:uprow}]{\texorpdfstring{Proof of \Lemref{prop:uprow}}{Proof of Lemma \getrefnumber{prop:uprow}}}\label{sub:upvol}
\begin{proof}
For \eqref{eq:uprow} we start with $b_L^0=2^{-|L|}+\sigma_L+b_L^\sharp$, where $\sigma_L$ is the weighted mass after \eqref{eq:updual}.
The last two terms account for the long and short shells through \Lemref{prop:long} and \Lemref{lem:upshort}.
We add the costs of the exceptional sets from \Propref{prop:weak} over all dyadic blocks, even for finite $\mathcal K$.

For the centered blocks we have
\begin{equation}\label{eq:upblock}
 \norm{\Psi_K}_q+\norm{\widetilde\Psi_K}_q\lesssim 2^{-K(1/q-z)}
 \quad(1\le q\le r)\quad\text{and}\quad
 \norm{\Psi_K}_\infty\le 2^{2Kz}.
\end{equation}
Indeed $\norm{\Omega_n}_q\le2^{-n(1/q-z)}c_n$ and $\sum_n c_n\le1$. Centering costs at most a factor of two. The supremum bound follows from disjointness.

For the weak bound \eqref{eq:weak}, one reciprocal $d_i$ in $I_*$ equals $1$ and the others lie in $[0,1-1/q]$. On $D$, \eqref{eq:upaux} controls either a single $t$ or the sum over each sign, with zero assigned to the positive side. Write $C_D=\sum_{i\in D}d_i$ and $C_*=\sum_{i\in I_*}d_i+C_D\in[1,m]$, taking $d_i=d_{i,t}$ on each retained half at $i\in D$.
To make the summation precise, suppose the weak $L^{1/C_*}$
bound for a term is
\begin{equation}\label{eq:upcost}
 C2^{-cH} \varpi B_L^{C_D}\prod_{i\in I_*}m_{i,L+u_i}^{d_i},
 \qquad 0<\varpi\le1 .
\end{equation}
We allow $m_v$ in place of any one of the masses in $P$. Fix
$0<\beta_*<1/(4m)$. The following summation applies to all terms
for which $\sum\varpi^{\beta_*}\lesssim1$ over the relative indices
and blocks, uniformly in $\Delta$.

Empty levels are omitted before taking any zeroth power of a mass. The relative indices include the $u_i$ and, when the pieces on $D$ are separated, all the $t_i$. If the pieces on each half of the $t_i$ axis are summed first, there are at most $2^{|D|}$ choices of signs.
For every admissible choice of these indices we add
$\varpi^{\beta_*}(m_v+\sum_{i\in I_*}m_{i,L+u_i})$ to $b_L^0$, even if some $g_{i,t}$ later vanishes. This fixes the cost before the factors on $D$ are chosen.
For fixed relative indices and $K$, the label $v=L+u_{i_1}$ and each $L+u_i$ increase by one with $L$. Hence
\[
 \sum_L\left(m_v+\sum_{i\in I_*}m_{i,L+u_i}\right)\le k+N .
\]
If $B_L\ge b_L^0$,
each of the masses in \eqref{eq:upcost} is at most
$B_L \varpi^{-\beta_*}$. Hence the product including $B_L^{C_D}$ is at most
$B_L^{C_*}\varpi^{-\beta_*(C_*-C_D)}$. By the weak estimate the
measure where the term exceeds $2^{-cH}\varpi^{1/2}$ is at most
\[
 C B_L \varpi^{1/(2C_*)-\beta_*}\le C B_L \varpi^{\beta_*}.
\]
The thresholds sum to $O(2^{-cH})$, and the union of the exceptional sets has measure $O(B_L)$. It remains to choose the weights $\varpi$ in terms of the relative indices and $K$.

\emph{Separated levels.} There are two ways to gain decay. For levels far from the chosen
volume we take $q$ large enough that $1-1/q>\max_i a_i$. Assign $1$ to a position
in $I_*$ with largest $u_i$, and $1-1/q$ or $0$ to each other position in
$I_*$ according as $u_i>0$ or $u_i\le0$. Then
$\sum_{i\in I_*}(a_i-d_i)u_i\le-c'\sum_{i\in I_*}|u_i|$.
Indeed, for $\max u_i>0$ this follows term by term.
For $\max u_i=-t\le0$ the sum equals
$-\sum_{i\in I_*}a_i|u_i|+t\le -(1-u)\sum_{i\in I_*}a_i|u_i|$,
since $\sum_{i\in I_*}a_i=1/u>1$.
For the bounded initial part we can therefore reserve a factor
$2^{-cH}$ and use $\varpi=2^{-c''\sum_{i\in I_*}|u_i|}$, summing
\eqref{eq:upaux} separately over the two signs.
For $\widetilde\Psi_K$ the additional factor is $O(2^{2Kz})$. To compensate for it, we separate the individual pieces in \eqref{eq:upaux}.
If any $|u_i|>C_1K$ or any $|t_i|>C_1K$ for $i\in D$, we may take
\[
 \varpi=2^{-c''(K+\sum_{i\in I_*}|u_i|+\sum_{i\in D}|t_i|)}
\]
by choosing $C_1$ large and $c,c''>0$ small, since
$H\le2\sum_{i\in P}|u_i|$. Within these bounds sum the pieces at
each $i\in D$ separately over the two signs whenever using a weak
estimate.

For the remaining levels the gap $H$ within $P$ yields decay. In \eqref{eq:weak} we take $q=r$ and $d_{i_0}=1$, with $d_i=b$ at every other $i\in I_*$.
Since $\sum_{i\in P}(a_i-b)=z$, we have the identity
\begin{equation}\label{eq:upgap}
 -(1-a_{i_0})(v+H-L)+
 \sum_{i\in P\setminus\{i_0\}}(a_i-b)(v_i-L)=-\lambda_\Delta .
\end{equation}
For $i\in B$, \eqref{eq:uppiece} with $d_i=b$ retains only the
mass, regardless of $w_i$. If such a level is high, moving the
reciprocal $1$ from $i_0$ to $i$ changes the exponent by
$-z(w_i-v-H)$. Thus if $H>C_2\log K$ or
$\max_{i\in B}(w_i-v-H)>C_2\log K$, we may take $\varpi=K^{-A_*}$,
where $A_*\beta_*>N+2$, by fixing $C_2$ sufficiently large.
Here and below a condition on the existence of $i\in B$ is void
when $h=0$. There are $O(K^N)$ choices of the remaining relative
indices. If $v-L<c_1K$ after these exclusions, all $u_i$ are
at most $c_1K+2C_2\log K$. Take $1<q<r$ sufficiently close to $r$
that $d_{i,t}\le 1-1/q$ for $i\in D$. Keep $d_{i_0}=1$
and set $d_i=1-1/q$ on $I_*\setminus\{i_0\}$. By
\eqref{eq:upblock} and \eqref{eq:upgap} the factor in front of
the masses is bounded by
\[
 C2^{-\lambda_\Delta}
 2^{-(1/q-z)(K-\kappa(c_1K+2C_2\log K))}.
\]
Fix $0<c_1<1/(2\kappa)$. We can take $\varpi=2^{-c''K}$ with a smaller
$c''>0$, allowing a constant for bounded $K$.

\emph{The central levels.} All remaining terms satisfy \eqref{eq:upcentral}.
For them decompose $f$ as $f^0+\sum_Q b_Q$. We first verify \eqref{eq:upcz2}.
The lower cutoff on the level of $f$ gives $|f|\le D_0|f|^{p_{i_0}}$ on its support, and differentiation
controls the density off the selected cubes. On each selected cube,
$\int_Q|b_Q|\le2\int_Q|f|\le2D_0\mu_v(Q)$ and
$|\av_Q f|\le D_0\mu_v(Q)/|Q|\lesssim D_0/\rho$ by \eqref{eq:upcz}.
Averaging does not increase the $L^1$ norm, which gives the remaining bound.

For $f^0$ we use \eqref{eq:weak} at $q=r$ with $d_{i_1}=1$ at the lowest level in $P$ and $d_i=b$ on $I_*\setminus\{i_1\}$. By \eqref{eq:upcz2} and \eqref{eq:uppiece}, denoting the rescaled piece at $i_1$ by $h_{i_1}$,
\begin{align*}
 \norm{f^0}_{1/b}&\le\norm{f^0}_1^b\norm{f^0}_\infty^z
       \lesssim D_0m_v^b\rho^{-z},\\
 \norm{h_{i_1}}_1&\lesssim 2^{(a_{i_1}-b)(v-L)}2^{-z(v-L)}m_{i_1,v}.
\end{align*}
Relative to \eqref{eq:upgap}, the gain is $2^{-z(v-L)}\rho^{-z}\lesssim K^{2z}2^{-zc_1K}$ by \eqref{eq:upcentral} and \eqref{eq:updual}. Thus \eqref{eq:upcost} holds with $\varpi=2^{-c''K}$.

By \eqref{eq:upcz}, \eqref{eq:upaux} and the weak $(1,1)$ maximal theorem,
$|\mathcal G_L^c|\lesssim\sigma_L$ and $|(\mathcal G_L')^c|\lesssim B_L$.
On $1/j<|\vec y|<j$, $j=2,3,\ldots$, the expansion in $Q$ is absolutely integrable in $(x,\vec y)$ by \eqref{eq:upcz2}, boundedness of the companions and polar coordinates.
Thus on one set of full measure we may regroup it for all positive radii.

For $x\in\mathcal G_L$ a shell meeting $Q$ in the $i_0$ position
has $\ell\ge0$ by the choice of the removed dilates.
Consider first $\ell>C_6K$.
For fixed $L,v,K,\mathbf w$, permute position $i_0$ to the first place,
including the corresponding block of $\widetilde\Psi_K$. The comparison
in the proof of \Lemref{lem:shellbad} bounds the double maximal contribution
at $\ell$ by $16U_\ell$ in \eqref{eq:shellmax}. By \eqref{eq:upcz} and \eqref{eq:upcz2},
\[
 \Lambda\le\rho m_v\qquad\text{and}\qquad \vartheta=C D_0/\rho
\]
are valid in \Lemref{prop:long} even when they exceed one.
For fixed $L,v,\ell$ the same $D_\ell$ works for every $K,\mathbf w$.
By \eqref{eq:upaux}, \eqref{eq:upblock}, \eqref{eq:upcentral}, and
$\rho^{-1}\lesssim K^2$, we have $\vartheta\mathcal H\lesssim2^{CK}$.
Let $c_{\rm long}$ be the exponent in \eqref{eq:long}. For $m_v>0$
intersect $\{U_\ell>2^{-\lambda_\Delta-c_{\rm long}\ell/2}\}\setminus D_\ell$
with a finite ball to obtain $E$. Divide \eqref{eq:long} by $\rho m_v$ to get
\[
 y\lesssim \epsilon_\ell(1+\sqrt y),\qquad
 y\coloneqq |E|/(\rho m_v),\quad\text{and}\quad
 \epsilon_\ell\coloneqq2^{C K+\lambda_\Delta-c_{\rm long}\ell/2}.
\]
Thus $y\lesssim\epsilon_\ell+\epsilon_\ell^2$. Let the ball increase to
$\R^d$ and add $|D_\ell|\lesssim2^{-\ell}\rho m_v$.
Since $\lambda_\Delta\lesssim H\lesssim\log K$ in \eqref{eq:upcentral},
choosing $C_6$ large gives a total measure $O(2^{-c'K}\rho m_v)$
after summing over $\ell>C_6K$ and the $O(K^h)$ possible $\mathbf w$.
For each $v,L$ only a bounded number of $K$ occur by \eqref{eq:upcentral}.
Summation over $v$ costs at most $C\sum_v\rho_{v,L}m_v\le C\sigma_L$.
The thresholds sum to $O(2^{-\lambda_\Delta})$ even after summing over
the $O(K)$ choices of $v$ for each $K$. The case $m_v=0$ contributes zero.

For $0\le\ell\le C_6K$ the full absolute shell integrals dominate every truncation. By \Lemref{lem:upshort} and Chebyshev's inequality, their sum exceeds $2^{-cH}$ on a subset of $\mathcal G_L'$ of measure $O(b_L^\sharp)$ for $0<c\le c_P/2$. We choose $c$ small enough for all preceding bounds. The costs defining $b_L^0$ are independent of the factors outside $I_*$ and sum to $O(1)$ over $L$. For any such factors the removed sets and the exceptional sets for the weak, long and short shell bounds have total measure $O(B_L)$. This proves \eqref{eq:uprow} uniformly in both radii and the finite family $\mathcal K$.
\end{proof}

\Needspace{3.8\baselineskip}
\subsection[Proof of Lemma \getrefnumber{lem:upshort}]{\texorpdfstring{Proof of \Lemref{lem:upshort}}{Proof of Lemma \getrefnumber{lem:upshort}}}\label{sub:uptree}
\begin{proof}
At fixed $v,K$, \eqref{eq:upcentral} allows $O(K^{h+2})$ choices of $L,\ell,\mathbf w$. The exponential gains in \eqref{eq:upinter} for $K<\ell\le C_6K$ and \eqref{eq:upmeans} for $0\le\ell\le C_6K$ absorb this factor. Since $\sum_v m_v\le k$ and $\sum_n c_n\le1$, these errors total $O(2^{-\lambda_\Delta})$. We start $b_L^\sharp$ with $2^{\lambda_\Delta}$ times their majorants at $L$.

For the remaining terms in \eqref{eq:upshift}, $0\le\ell\le K$. Fix $v,\ell$, a grid, a class of $K$, $\alpha$, a maximal rectangle $R_0$, and $\mathbf g,\mathbf q$. We use \eqref{eq:updsum} above the following threshold and \eqref{eq:updual} at or below it. For $\theta,\tau_1>0$ let
\begin{equation}\label{eq:upbreak}
 \gamma\coloneqq2^{-\theta G+\theta Q_*/8-\tau_1\ell},
 \quad\text{and}\quad d'_*\coloneqq\gamma A_n X2^G\overline M^\kappa.
\end{equation}
For fixed $n,L,\mathbf w$, $d'$ is constant but $d'_*$ can vary with $Q$ through $\overline M$. We split the cubes and omit the factor
\begin{equation}\label{eq:upcommon}
 2^{-\lambda_\Delta}\alpha^{(k-1)b-\xi}2^{\xi G}.
\end{equation}

\medskip\noindent\emph{The case $d'>d'_*$.}
The remaining bound is at most
$C\mu_v(Q)Z_Q^\delta\gamma^{-b}d'$ since $z+b=1$.
At fixed $n,L,\mathbf w$ the cubes are disjoint and their original
images at label $v$ lie in $E_{\mathbf w}$. By \eqref{eq:updsum},
\[
 \sum_Q\mu_v(Q)Z_Q^\delta
 \le \left(\sum_Q\mu_v(Q) Z_Q\right)^\delta
      (m_0e_{\mathbf w})^{1-\delta}
 \lesssim m_0\,2^{-c_4\delta\ell}e_{\mathbf w}^{1-\delta}.
\]
For $0<\chi<1-\delta$, we have
$e_{\mathbf w}^{1-\delta}\lesssim\alpha^{-\chi}2^{-\chi G/h_+}$
by \eqref{eq:upevents} when $h>0$ and by the empty tuple convention when $h=0$.
The summation estimate \eqref{eq:updsum} in $d'$ therefore bounds the large-$d'$ contribution by
\begin{equation}\label{eq:uplarge}
 C m_0\gamma^{-b}2^{-c_4\delta\ell}\alpha^{-\chi}2^{-\chi G/h_+}.
\end{equation}
When $h=0$ the last two factors equal one.

\medskip\noindent\emph{The case $0<d'\le d'_*$.}
The bound $Z_Q\lesssim1$ and monotonicity of $a^z E(t+\log a)$ on $a>0$ for $\varepsilon<z$ allow us to increase $d'$ to $d'_*$. The small-$d'$ contribution is then bounded by
\begin{equation}\label{eq:upsmall}
 C\mu_v(Q)\gamma^z X2^G A_n\overline M^\kappa E(\Xi),\qquad
 \Xi\coloneqq H_L-F_n+G+\log\gamma .
\end{equation}
With $Y_Q\coloneqq A_nX2^G\overline M^\kappa$, we have $(d'_*)^zY_Q^b=\gamma^zY_Q$. By \eqref{eq:upsplit} and \eqref{eq:upbreak} the argument of $E$ is
\[
 H_L-n-\log\lambda_n-\log X-\kappa\log\overline M+\log d'_*
 =H_L-n-\log(\lambda_n/A_n)+G+\log\gamma=\Xi .
\]

Fix $\mathbf w$ in its group and take $K\le n<2K$ with $c_n>0$.
For every $j\in I_K$, the central conditions \eqref{eq:upcentral} imply
\[
 |\kappa(j-L)|\le\kappa(C_3+C_1)K=C_4K,
 \qquad\text{hence}\qquad \rho_{j,L}\ge E_K/K
\]
by \eqref{eq:updual}. The average on $R=S\times I_K$ thus satisfies
$E_K/K\le\langle\rho_{w,L}\rangle_R\lesssim M^{-1}$ by \eqref{eq:updens}.
Since $v\in I_K$ and $\overline M=M^{1-\tau}\rho^{-\tau}$ with $\rho=\rho_{v,L}$, \eqref{eq:upsplit} gives
\begin{align}
 M&\lesssim K/E_K,\qquad \rho^{-1}\le K/E_K,\qquad
 \overline M\lesssim K/E_K,\notag\\
 A_n\overline M^\kappa
 &= (E_K/K)^N M^{(1-\tau)\kappa}\rho^{-\tau\kappa}
 \lesssim (E_K/K)^{N-\kappa}=E_K/K .\label{eq:upgain}
\end{align}
For fixed $n,L,\mathbf w$, $E(\Xi)$ is independent of $Q$ and the disjoint cubes have total $\mu_v$-mass at most $m_0e_{\mathbf w}$. Since $\Xi=(k-1)v+\Delta_*+\sum_{i\in B}w_i-F_n+G+\log\gamma-\kappa L$, summing first in $Q$ gives
\begin{align*}
 \sup_{t\in\R}\sum_{L\in\Z}2^{-\varepsilon|t-\kappa L|}
 &\le 2\sum_{j\ge0}2^{-\varepsilon\kappa j}<\infty,\\
 \sum_K\sum_{\substack{K\le n<2K\\c_n>0}}\sum_{L,Q}
  \mu_v(Q) A_n\overline M^\kappa E(\Xi)
 &\lesssim m_0 e_{\mathbf w}\sum_K\frac{E_K}{K}
  \sum_{\substack{K\le n<2K\\c_n>0}}\sum_{L\in\Z}2^{-\varepsilon|H_L-F_n+G+\log\gamma|}\\
 &\lesssim m_0 e_{\mathbf w}\sum_K\frac{E_K}{K}\,K\le m_0 e_{\mathbf w}.
\end{align*}
The extension to $L\in\Z$ comes after \eqref{eq:upgain} on the central choices. At most $K$ indices $n$ offset the factor $1/K$. Summing \eqref{eq:upsmall} over the group gives
\begin{equation}\label{eq:upsmallend}
 C m_0\gamma^z2^G\sum_{\mathbf w} X e_{\mathbf w}
 \lesssim_\eta m_0\gamma^z\alpha^{-\eta}2^{\theta'G-\theta' Q_*},
 \qquad 0<\eta,\theta'<1 .
\end{equation}
Here \Lemref{lem:upmass} bounds the sum in two ways, by $C_\eta\alpha^{-\eta}2^{-G}$ and by $C2^{-Q_*}$. Raising these bounds to the powers $1-\theta'$ and $\theta'$, respectively, gives \eqref{eq:upsmallend}. For $h=0$ the sum equals one.

\emph{Summation of the two contributions.} We restore \eqref{eq:upcommon} after fixing the following parameters.
Choose $0<\chi<\min(1/4,(k-1)b/4)$, then $0<\theta<1$ with
$b\theta<\chi/(4h)$ if $h>0$. Set $\theta'=\theta z/3$.
Choose $0<\eta<\min(\theta',(k-1)b/8)$ and
$0<\xi<\min((k-1)b/4,\theta z/10)$ with $\xi<\chi/(4h)$ if $h>0$.
Choose the parameters of \Lemref{lem:upshift} and then
$0<\tau_1 b<c_4\delta/2$.

After restoring \eqref{eq:upcommon}, the coefficients of
$G,Q_*,\ell$ in the exponent of $2$ in \eqref{eq:uplarge} are
\[
 \xi+b\theta-\chi/h_+,\qquad -b\theta/8,\quad\text{and}\quad
 -c_4\delta+b\tau_1 .
\]
Those in \eqref{eq:upsmallend} are
\[
 \xi-z\theta+\theta',\qquad z\theta/8-\theta',\quad\text{and}\quad -\tau_1 z .
\]
All are strictly negative, omitting $G,Q_*$ when $h=0$.
The remaining powers of $\alpha$ are $(k-1)b-\xi-\chi$ and
$(k-1)b-\xi-\eta$ for $h>0$, both positive. The common factor $2^{-\lambda_\Delta}$ is at most $2^{-c_PH}$.
Geometric summation over $\mathbf g,\mathbf q$ and the top-mass estimate \eqref{eq:uptop} for $R_0$ leave only the dyadic $\alpha$, the finitely many grids and classes, and the indices $\ell,v$. Their sum is $O(2^{-c_PH/2})$ because the remaining exponents are summable and $\sum_v m_v\le k$.

We exhaust the terms by increasing finite collections indexed by $l$, chosen using only $\mathcal G_L$, the kernel, and the data in $I_*$.
Let $B_{L,l}^\sharp$ be $2^{c_PH/2}$ times the sum of the majorants in \eqref{eq:upshift} over the occurrences at $L$ retained in the $l$th collection. The maximal rectangles and $\chi_{iw}$ can change with $l$, while $(\lambda_n),(A_n),(\rho_j)$ stay fixed. Since $\sup_l\sum_L B_{L,l}^\sharp\lesssim1$, a diagonal subsequence and Fatou's lemma give
\[
 B_{L,l_j}^\sharp\longrightarrow B_L^\sharp\quad(L\in\Z)
 \qquad\text{and}\qquad\sum_L B_L^\sharp\lesssim1 .
\]
Now fix the remaining functions. The positive shell integrals over $\mathcal G_L'$ are independent of the grouping. Monotone convergence along the same subsequence bounds their sum for $0\le\ell\le K$ by $C2^{-c_PH/2}B_L^\sharp$. Adding $B_L^\sharp$ to the earlier contribution $b_L^\sharp$ gives the sequence in \eqref{eq:upshort}, independent of the remaining functions, as required in \Lemref{lem:upshort}.
\end{proof}

\Needspace{3.8\baselineskip}
\subsection[Proofs of Lemmas \getrefnumber{lem:uprect}--\getrefnumber{lem:upfour}]{\texorpdfstring{Proofs of \Lemrange{lem:uprect}{lem:upfour}}{Proofs of Lemmas \getrefnumber{lem:uprect}--\getrefnumber{lem:upfour}}}\label{sub:upsum}
\Lemref{lem:uprect} gives the nesting needed in \Lemref{lem:upmass} to sum over labels in $B$.
\Lemref{lem:upshift} then reduces the shell bounds to the four comparisons in \Lemref{lem:upfour}.
The last comparison follows from \Lemref{cor:absdil} at the lowest level in $P$.

\Needspace{3.5\baselineskip}
\begin{proof}[Proof of \Lemref{lem:uprect}]
To recover the scale $L$ from $S$ up to an error $O(1+\ell)$, set
\[
 \mathfrak d_j(S)\coloneqq\sup_{S'\supseteq S}
 \frac{1}{2^j|S'|}\int_{S'\times\Z}\rho_{w,j}\dd\mu(x,w)
\]
over grid ancestors including $S$. After rescaling, each such ancestor
contains the point of $\mathcal G_L$ used to select $Q$. A ball centered
there of comparable volume gives $\mathfrak d_L(S)\lesssim1$. Conversely the contribution
of $Q$ at label $v$ gives
$\mathfrak d_L(S)\ge\rho\mu_v(Q)/(2^L|S|)\gtrsim2^{-d\ell}$
by \eqref{eq:upcz}. Increasing $j$ by one multiplies the average
for each ancestor by a factor in
$[2^{-1-\lambda\kappa},2^{-1+\lambda\kappa}]$ by \eqref{eq:updual}.
These bounds pass to the supremum over the same ancestors.
Since $\lambda\kappa=1/8$, $\mathfrak d_j(S)$ decreases from infinity
to zero and the first integer $j(S)$ with $\mathfrak d_j(S)\le1$ satisfies
\[
 L-C(1+\ell)\le j(S)\le L+C .
\]
For $S_1\subseteq S$, every ancestor of $S$ is also an ancestor of $S_1$. Thus $\mathfrak d_j(S_1)\ge \mathfrak d_j(S)$ at each $j$, whence $j(S_1)\ge j(S)$.
By \eqref{eq:upcentral} and $\ell\le K$ we have
$v-C'K\le j(S)\le v-c_1K+C$, independently of the choice of $L$.

Give each $K\le 2C/c_1$ its own class. Group the rest by $\log K$
modulo a fixed integer $M_*$ with $c_1 2^{M_*}/2>C'$. For $K'>K$
in one class, $j(S')\le v-c_1K'/2<v-C'K\le j(S)$. If the cubes
meet, dyadic nesting forces $S\subsetneq S'$, in agreement with
$I_K\subseteq I_{K'}$. Equal $K$ give identical intervals. The
number of classes depends only on $c_1,C,C'$.

Since $v\in I_K$ and $\mu_v$ is a summand at label $v$,
\[
 T/2<\rho\mu_v(S)/(2^L|S|)\le M\langle\rho_{w,L}\rangle_R\le \mathfrak d_L(S)\lesssim1 .
\]
This proves \eqref{eq:updens}. The same density condition at $R_0$ gives $m_0>\alpha\mu(R_0)/2$. Distinct maximal rectangles are disjoint and all their label intervals contain $v$. Thus the cubes $S_0$ are disjoint, proving \eqref{eq:uptop}.

For $t>0$ the maximal rectangles on which the average of $|f|$ exceeds $t$ are disjoint by nesting. On each such rectangle the average of $|f|\one_{\{|f|>t/2\}}$ exceeds $t/2$. Summing gives
\[
 \mu\{\mathcal M f>t\}\le \frac{2}{t}\int_{\{|f|>t/2\}}|f|\dd\mu .
\]
The right side is at most $2\|f\|_{L^1(\mu)}/t$. Integrating against $at^{a-1}\dd t$ and applying Tonelli gives
$\norm{\mathcal M f}_{L^a(\mu)}^a\le 2^a a(a-1)^{-1}\norm{f}_{L^a(\mu)}^a$ for $a>1$, completing \Lemref{lem:uprect}.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of \Lemref{lem:upmass}]
For $g_i>0$, each maximal rectangle $R$ in $E_{iw}$ satisfies
$\chi_{iw}\mu(R)<2^{1-g_i}\mu_{i,w}(R)$. These rectangles are disjoint for fixed $i,w$. Summing and using $\chi_{iw}=\mu_{i,w}(R_0)/\mu(R_0)$ gives $\mu(E_{iw})\le2^{1-g_i}\mu(R_0)$, also valid for $g_i=0$. Since $\max_i g_i\ge G/h$, \eqref{eq:uptop} gives the first bound in \eqref{eq:upevents}.

For $H_0\ge0$ multiply the same rectangle inequality by $\langle H_0\rangle_R\le\mathcal M H_0$ on $R$ and sum over $R,w$. For $g_i>0$ this gives
\[
 \int_{R_0} H_0 \sum_w \chi_{iw}\one_{E_{iw}}\dd\mu
 \le 2^{1-g_i}\sum_w\int_{R_0}\mathcal M H_0\dd\mu_{i,w}
 \le 2^{1-g_i}\int_{R_0}\mathcal M H_0\dd\mu .
\]
On $R_0$ let $P_0\coloneqq\mu/\mu(R_0)$ and $P_v\coloneqq\mu_v/m_0$. Duality and the $L^{h/(h-\eta)}(P_0)$ bound for $\mathcal M$ in \Lemref{lem:uprect} give
$\|\sum_w\chi_{iw}\one_{E_{iw}}\|_{L^{h/\eta}(P_0)}\lesssim_\eta 2^{-g_i}$, also for $g_i=0$ since $\sum_w\chi_{iw}\le1$. The density $dP_v/dP_0$ has integral one and is at most $\mu(R_0)/m_0\le2/\alpha$. Thus H\"older gives
\[
 \sum_{\mathbf w}Xe_{\mathbf w}
 \le \left\|\frac{dP_v}{dP_0}\right\|_{L^{1/(1-\eta)}(P_0)}
 \prod_{i\in B}\left\|\sum_w\chi_{iw}\one_{E_{iw}}\right\|_{L^{h/\eta}(P_0)}
 \lesssim_\eta (2/\alpha)^\eta 2^{-G}.
\]
Expanding the product of the sums of indicators includes every tuple of labels of positive mass.

For each value of $s_i$ take the largest $w$ giving that value
and let $q_i$ be its difference from $w_i$. Such a largest integer
exists since $w\le s_i$. Fixing $q_i$ then gives injectivity.
Since $2^{w-s_i-1}<\chi_{iw}\le2^{w-s_i}$, each mass is at most
$2^{1-q_i}$ times the mass at the largest integer. Summing first
over distinct $s_i$ and then multiplying gives the last assertion of \Lemref{lem:upmass}.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of \Lemref{lem:upshift}]
For $K<\ell\le C_6K$ the last assertion of \Lemref{lem:upfour}
gives \eqref{eq:upipos} with a single integral. With $T=M_P\rho\gtrsim1$
and $\mathcal B=(CK^2)^\kappa$ we have
$\sum_Q\mu_v(Q)Z_{Q,n}\lesssim m_v2^{-c''K}$ since
$v-L+\log\rho\ge c_1K-2\log(1+\kappa C_1K)$.
By H\"older and $\sum_Q\mu_v(Q)\le m_v$ this gives
\[
 \sum_Q\mathcal I_{Q,n}
   \lesssim 2^{-\lambda_\Delta}c_n K^{C}m_v 2^{-c''\delta_0 K}.
\]
For the subtracted mean on every shell $\ell\le C_6K$ use its
height $O(2^{-Kb})$ from \eqref{eq:upblock}. H\"older at
reciprocals $z,b$ on the whole product of balls, with the moment
bound for $V$ in \Lemref{lem:upfour}, gives
$C2^{-\lambda_\Delta} K^C m_v2^{-Kb}$ after summing over $Q$.

For $0\le\ell\le K$ the decay in $\ell$ in \eqref{eq:upZ} holds after summing
over $Q$, whereas the centers $U^0,y_i^0$ in \Lemref{lem:upfour}
still depend on $Q$. We first replace the densities $M_P,M$ in the
centers by $\rho^{-1}$ and omit the shifts $g_i$, rounding down as
in \eqref{eq:upinj}. Thus, for fixed
$v,\ell,L,\mathbf w$ and $R_0$, set
\[
 U\coloneqq v-L+\log\rho,\quad y_i\coloneqq s_i-L+\log\rho,\quad\text{and}\quad
 d_\iota\coloneqq |\jmath-U|+\sum_{i\in B}|c_i-y_i| .
\]
Given $0<\xi<\kappa b$, set $\tau=\xi/(16\kappa b)$ and $a_0=\min(z,b)/4$. With $\varepsilon_0,\delta_0$ from \Lemref{lem:upfour}, choose positive $\delta,\varepsilon,\zeta,\zeta'$ in this order, leaving room for $\zeta'$ in the last inequality,
\begin{align*}
 0<\delta&<\min(1/2,\delta_0/4,\tau\kappa b/2),\\
 0<\varepsilon&<\min\{z,\varepsilon_0/4,b/4,\xi/(8(1+|k-1-\tau\kappa|))\},\\
 \zeta_*&\coloneqq(z+\varepsilon)\zeta+\zeta'<\min\{a_0,\tau\kappa b/(4(1+h))\}.
\end{align*}
For \eqref{eq:updsum} define
\[
 d'_{n,L,\mathbf w}\coloneqq\lambda_n
       \sum_{\jmath,\mathbf c}e_\iota 2^{-\zeta d_\iota}\quad\text{and}\quad
 Z_Q\coloneqq\sum_{\jmath,\mathbf c}2^{-\zeta'd_\iota}Z_{Q,\iota}.
\]

At fixed $L,\iota$ the vectors $(y_i)_{i\in B}$ are distinct points of a translated lattice within each group $\mathbf q$ by \eqref{eq:upinj}. Hence
\[
 \sum_{\mathbf w}2^{-\zeta d_\iota}
 \le 2^{-\zeta|\jmath-U|}
 \prod_{i\in B}\sum_{j\in\Z}2^{-\zeta|c_i-j+L-\log\rho|}
 \lesssim 2^{-\zeta|\jmath-U|}.
\]
The empty product is one. By \eqref{eq:updual} the increment of $U$ as $L$ increases by one lies in $[-9/8,-7/8]$. Hence $\sum_{L\in\Z}2^{-\zeta|\jmath-U|}\lesssim_\zeta1$. Since the $e_\iota$ are independent of $L,\mathbf w,Q$, counting each triple once gives
\[
 \sum_{n,L,\mathbf w}d'_{n,L,\mathbf w}
 \lesssim\sum_n\lambda_n\sum_{\jmath,\mathbf c}e_\iota\lesssim1
\]
by \eqref{eq:upmargsum} and $\sum_n\lambda_n=1$. For fixed $n,L,\mathbf w$ the centers $U,y_i$ are independent of $Q$. Thus $\sum_{\jmath,\mathbf c}2^{-\zeta'd_\iota}\lesssim1$ by geometric summation. Summing \eqref{eq:upZ} with these common weights and using \eqref{eq:updens} proves the other two bounds in \eqref{eq:updsum}.

Write $d_\iota^0=|\jmath-U^0|+\sum_{i\in B}|c_i-y_i^0|$. The four bounds in \Lemref{lem:upfour} enter with weights $\varepsilon/\varepsilon_0,1/4,1/4,\delta/\delta_0$, respectively. Their sum is less than one. Assigning the remaining weight to the H\"older bound $C\upsilon_\iota^z\mathcal B^b$ bounds each term in \eqref{eq:upipos}, after division by $2^{-\lambda_\Delta}\mu_v(Q)$, by
\[
 Cc_n e_\iota^z\mathcal B^b
 2^{-a_0 d_\iota^0}(Z_{Q,\iota}/\sqrt T)^\delta
 E(H_L-n-\log\mathcal B+\log e_\iota).
\]
For any real $t$, $a^zE(t+\log a)$ increases on $a>0$ when
$\varepsilon<z$. A positive summand has $d'>0$ and
$e_\iota\le(d'/\lambda_n)2^{\zeta d_\iota}$ by definition of $d'$.
Substitution costs at most $2^{(z+\varepsilon)\zeta d_\iota}$ and
leaves $c_n(d'/\lambda_n)^z=A_n^b(d')^z$.

From the definitions of $s_i$, $T$, and $\overline M$ we obtain
\begin{align*}
 U-U^0&=\log T,\quad\text{and}\quad y_i-y_i^0=g_i+\log(T/\alpha)+O(1),\\
 \log\frac{\mathcal B}{X\overline M^\kappa}
  &=(k-1-\tau\kappa)\log\alpha+G+\tau\kappa\log T .
\end{align*}
Since $\zeta_*<a_0$, replacing $2^{-a_0d_\iota^0+(z+\varepsilon)\zeta d_\iota}$ by $2^{-\zeta'd_\iota}$ costs at most $2^{\zeta_*|d_\iota-d_\iota^0|}$, with
\[
 |d_\iota-d_\iota^0|\le(1+h)|\log T|+h|\log\alpha|+G+h .
\]
Translating $E$ by $t$ costs at most $2^{\varepsilon|t|}$. Since
$(M/\overline M)^{\kappa b}T^{-\delta/2}=\alpha^{-\tau\kappa b}T^{\tau\kappa b-\delta/2}$,
the losses on $\alpha$ and $2^G$ are bounded by
$\tau\kappa b+h\zeta_*+\varepsilon|k-1-\tau\kappa|<\xi$ and $\zeta_*+\varepsilon<\xi$.
For $T\le1$ the remaining exponent satisfies
\[
 \tau\kappa b-\delta/2-(1+h)\zeta_*-\varepsilon\tau\kappa>\tau\kappa b/4>0 .
\]
For $1<T\lesssim1$ all powers of $T$ are bounded by \eqref{eq:updens}. Concavity and the bounded sum of the coefficients give $\sum_{\jmath,\mathbf c}2^{-\zeta'd_\iota}Z_{Q,\iota}^\delta\lesssim Z_Q^\delta$, proving \eqref{eq:upshift} and hence \Lemref{lem:upshift}.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of \Lemref{lem:upfour}]
In the average against $\Gamma_1(a)\dd a$, the support of the radial cutoff $\beta$ in \eqref{eq:radial-partition} gives $1/8\le|\vec y|/(R_Q a)\le4$.
The Jacobian $(R_Qa)^{md}$ cancels the scale in the kernel.
The normalized vector has entries $V_{i_0}$ and $V_{i_0}-V_i$ for $i\ne i_0$, with absolute Jacobian one.
Thus $|\mathcal U_n|\lesssim2^{-n}$ by polar coordinates.
After the change of variables the kernel with its radial factor is
bounded by $C2^{nz}c_n\one_{\mathcal U_n}$. The restriction to
$\mathcal G_L'$ depends only on $w,a,V_{i_0}$.

Extracting $D_0\mu_v(Q)$ from $|b_Q(w)|\dd w$ and $2^{(a_i-b)u_i}$ from each factor with $i\in P\setminus\{i_0\}$ gives the combined factor $2^{-\lambda_\Delta}\mu_v(Q)$ by \eqref{eq:upgap}. The remaining factors at $i\in I_*\setminus\{i_0\}$
are bounded by $C2^{bu_i}\one_{F_i(w,a)}$. For each $w,a$ the sets $F_i(w,a)$ have volumes at most
\begin{equation}\label{eq:upvol}
 C2^{-u_i} M_P\quad(i\in P\setminus\{i_0\})\quad\text{and}\quad
 C2^{-u_i} M \chi_{i,w_i}2^{g_i}\quad(i\in B).
\end{equation}
For $0\le\ell\le K$ all sampled points lie in the image of $S$ after rescaling, of volume
comparable to $R_Q^d$, and $|f_{i,L+u_i}|^{p_i}$ there is at least
$2^{u_i}$ wherever the piece is nonzero. The respective mass bounds on $S$ are
$\mu_v(S)\le 2^L|S|M_P$ and
$\mu_{i,w_i}(S)\le 2^L|S|M\chi_{i,w_i}2^{g_i}$.
If the good set restriction is nonzero, the ball of radius $C R_Q$
about $w+R_QaV_{i_0}$ contains all the samples. Thus for $i\notin I_*$
the moments in $V_i$ of some fixed order larger than $1/b$ are
bounded, uniformly in $w,a,V_{i_0}$ on this set.

For $K<\ell\le C_6K$ the enlarged ball lies in a comparable ball centered in $\mathcal G_L$. The weighted mass there is $O(R_Q^d)$. For $j=v$ or $j=w_i$ we have $\rho_{j,L}\ge(1+\kappa C_1K)^{-2}$ by \eqref{eq:upcentral} and \eqref{eq:updual}. Each local mass is therefore $O(K^2R_Q^d)$. In \eqref{eq:upvol} we may take $M_P=M=CK^2$, replacing $M\chi_{i,w_i}2^{g_i}$ by $CK^2$ for $i\in B$ and setting $X=1$, $G=0$. This also works for the mean when $\ell\le K$. The volume $O(2^{-u_i}K^2)$ offsets the height $2^{u_i}$ in the $1/b$ moment. Integrating the $\kappa$ factors and using the moment
bounds off $I_*$ gives $\int_{\mathcal E_Q} V^{1/b}\dd\Pi\lesssim K^{2\kappa}$.

For each $i\in B$, fix $w,a$ and all other coordinates. The kernel section $E$ and $F=F_i(w,a)$ intersect in volume at most $\min(|E|,|F|)$, attained by concentric balls. Every other factor, including the indicator of $\mathcal G_L'$, is independent of $V_i$ since $i_0\notin B$. At the next step we center the new kernel sections and keep the previously centered factors fixed. Fubini thus preserves the kernel volume $O(2^{-n})$ at every step, and the resulting kernel set is independent of the functions. Splitting into shells and ranks gives \eqref{eq:upipos}. For $K<\ell\le C_6K$ we keep the integral over the entire centered set.

To check the bounds for \eqref{eq:upmarg}, write $s_\jmath\coloneqq2^{-\jmath-1}$. The slice $U_\iota$ has positive volume precisely when $s_\jmath<|\{m_{n,\mathbf c}>0\}|$, equivalently $\upsilon_\iota>0$. On $(s_\jmath,2s_\jmath]$ the marginal is bounded by $m_{n,\mathbf c}^*(s_\jmath)$, hence
\[
 \norm{m_\iota}_\infty\le2^\jmath\upsilon_\iota,\qquad
 \norm{m_\iota}_1=\int_{s_\jmath}^{2s_\jmath}m_{n,\mathbf c}^*(t)\dd t\le\upsilon_\iota/2,
 \quad\text{and}\quad
 \upsilon_\iota\le4\int_{s_\jmath/2}^{s_\jmath}m_{n,\mathbf c}^*(t)\dd t .
\]
The last intervals are disjoint in $\jmath$. Summing over them and then the disjoint shells gives $\sum_{\jmath,\mathbf c}e_\iota\le4\cdot2^n|\mathcal U_n|$, proving \eqref{eq:upmargsum}.

To compare the two volumes, vary the reciprocal exponent $b$
slightly in both directions. For $|\epsilon|\le\varepsilon_0$,
\eqref{eq:upvol} and the moments off $I_*$ give
\[
 \int_{\mathcal E_Q} V^{1/(b+\epsilon)}\dd\Pi
       \lesssim 2^{-\epsilon H_L/(b+\epsilon)}\mathcal B .
\]
Choose $\varepsilon_0$ small enough that $0<b+\epsilon<1$ and the
moments used here are available. Since $\int_{\mathcal E_Q} U_\iota\dd\Pi\lesssim
\upsilon_\iota$, H\"older with reciprocals $z-\epsilon,b+\epsilon$
gives the relative factor
$2^{-\epsilon(H_L+\log\upsilon_\iota-\log\mathcal B)}$.
Choosing the sign of $\epsilon$ according to the ratio of the two volumes gives the first bound in \Lemref{lem:upfour}.

On $\mathcal G_L'$ the moments off $I_*$ are uniform in $w,a,V_{i_0}$, so integrating over $|V_{i_0}|\le8$ costs only a dimensional constant.

For fixed $w,a,y=V_{i_1}$, H\"older in the remaining coordinates with reciprocals $z,b$ gives a factor $m_\iota(y)^z(\mathcal B/M_P)^b$ up to constants. The support $E$ at $i_1$ has measure at most $C2^{-(v-L)}M_P$ by \eqref{eq:upvol}. By \eqref{eq:upmargsum} and $|\{m_\iota>0\}|\le2^{-\jmath}$,
\[
 \int_E m_\iota(y)^z\dd y\le
 \min\{|E|(2^\jmath\upsilon_\iota)^z,\,2^{-\jmath b}\upsilon_\iota^z\}.
\]
Multiplication by $2^{b(v-L)}(\mathcal B/M_P)^b$ and division by $\upsilon_\iota^z\mathcal B^b$ give the second bound, with relative factor at most $C\min\{2^{z(\jmath-U^0)},2^{-b(\jmath-U^0)}\}$.

For the third bound assume $\int_{\mathcal E_Q}U_\iota V\dd\Pi>0$. In each $i\in B$ a centered support of volume at most $C2^{-y_i^0}$ must meet the shell. Hence $2^{-c_i-1}<C2^{-y_i^0}$ and $c_i\ge y_i^0-C'$. Restricting $V$ to these shells leaves $U_\iota V$ unchanged.
In the $1/b$ moment this replaces each volume bound by
$\min(C2^{-y_i^0},2^{-c_i})$. For fixed $w,a$ the restrictions are in
separate coordinates, giving the relative factor
$\prod_{i\in B}\min(1,2^{y_i^0-c_i})^b
\lesssim 2^{-b\sum_{i\in B}|c_i-y_i^0|}$.

For the fourth bound we use the common dilation at $i_1$. In the next display $f_{i_1,v}$ is the original level piece before rescaling. Write $S_0'$ for the rescaled $S_0$ and define
\[
 D_\iota\coloneqq(m_\iota/\upsilon_\iota)^{1/2},\qquad
 W'\coloneqq\sqrt\rho\,2^{(v-L)/2}
           \one_{\{x:f_{i_1,v}(2^{-L/d}x)\ne0\}\cap S_0'},\quad\text{and}\quad
 Z_{Q,\iota}\coloneqq\int_Q\mathcal A_{k(Q)}(w)\dd\pi_Q(w),
\]
where \eqref{eq:dilavg} uses one variable, $\Gamma=\Gamma_1$,
$B=D_\iota$ and $G_1=W'$.
For $K<\ell\le C_6K$ use the full marginal with $\upsilon_\iota=C2^{-n}$, $S_0'=\R^d$ and $m_0=m_v$. The argument for the fourth bound uses only
$\norm{m_\iota}_1\le\upsilon_\iota$.
All relevant samples lie in $S_0'$. For fixed $w,a$, \eqref{eq:upvol}
at $i_1$ gives
$\int_{|y|\le8}|W'(w+R_Qay)|^2\dd y
\lesssim\rho\,2^{v-L}2^{-(v-L)}M_P=T$.
Cauchy--Schwarz with $\norm{D_\iota}_2\le1$ and $\pi_Q(Q)\lesssim1$
gives $Z_{Q,\iota}\lesssim\sqrt T$.
With $y=V_{i_1}$ fixed, Cauchy--Schwarz in the other coordinates gives
\[
 J\coloneqq\int_{\mathcal E_Q} U_\iota^{1/(2z)}V^{1/(2b)}\dd\Pi
 \lesssim(\mathcal B/M_P)^{1/2}\upsilon_\iota^{1/2}\rho^{-1/2} Z_{Q,\iota}.
\]
Indeed the two square roots in those coordinates are bounded by
$m_\iota(y)^{1/2}$ and $C(\mathcal B/M_P)^{1/2}$, leaving
$W'(w+R_Qay)/\sqrt\rho$. Since $0<\delta_0<2\min(z,b)$, H\"older's inequality gives
\begin{align*}
 \int_{\mathcal E_Q}U_\iota V\dd\Pi
 &\le\left(\int_{\mathcal E_Q}U_\iota^{1/z}\dd\Pi\right)^{z-\delta_0/2}
 \left(\int_{\mathcal E_Q}V^{1/b}\dd\Pi\right)^{b-\delta_0/2} J^{\delta_0}\\
 &\lesssim \upsilon_\iota^z\mathcal B^b
 \big(Z_{Q,\iota}/\sqrt{M_P\rho}\big)^{\delta_0}.
\end{align*}
This is the fourth comparison in \Lemref{lem:upfour} since $T=M_P\rho$.

For fixed $R_0,L,v,\ell,\iota$, $D_\iota,W'$ are common to all $Q$ and independent of the factors off $I_*$. The rescaled cubes are disjoint inside $S_0'$. Thus $\sum_Q|Q|\le\rho m_0$,
$\norm{W'}_2^2\lesssim\rho m_0$, and
$|\{W'\ne0\}|\lesssim2^{-(v-L)}m_0$. By \eqref{eq:upcz}
and \eqref{eq:upcz2}, the functions $\rho b_Q/D_0$ satisfy
\eqref{eq:dilcubes} with bounded $\vartheta$. Since
$\mu_v(Q)\dd\pi_Q(w)=|b_Q(w)|\dd w/D_0$, \eqref{eq:absdil} gives
\[
 \sum_Q\mu_v(Q)Z_{Q,\iota}
 \lesssim\rho^{-1}\left(2^{-\ell/8}\sqrt{\rho m_0}\,\norm{W'}_2
                      +(\rho m_0)^{1/3}\norm{W'}_{3/2}\right).
\]
By H\"older, the second term including $\rho^{-1}$ is bounded by
$C\rho^{-1}(\rho m_0)^{1/3}(2^{-(v-L)}m_0)^{1/6}(\rho m_0)^{1/2}
=Cm_0\,2^{-(v-L+\log\rho)/6}$. Since $v-L+\log\rho\ge c_1K-2\log(1+\kappa C_1 K)$ and $\ell\le K$, both terms decay exponentially in $\ell$. This proves \eqref{eq:upZ} and completes \Lemref{lem:upfour}.
\end{proof}

\section[Proof of Proposition \getrefnumber{prop:lower}]{\texorpdfstring{Proof of \Propref{prop:lower}}{Proof of Proposition \getrefnumber{prop:lower}}}\label{sec:lower}
For \Propref{prop:lower} we concentrate the kernel near a partial diagonal, following Dosidis and Slav\'ikov\'a~\Fullcite[proof of Proposition~3]{DS}. The identity $r/u=1+N(r-1)$ from \eqref{eq:u} permits a choice of heights for which the kernel integral converges at equality. A single sequence of disjoint balls then gives both the tests in \eqref{eq:lower-tests} and the divergence for a fixed tuple in \eqref{eq:lower-fixed}.

\Needspace{3.5\baselineskip}
\begin{proof}
Let $I=I_*$ be the largest critical set in \eqref{eq:sets}. Write $a_i\coloneqq 1/p_i$ and set
\[
 \frac1u\coloneqq\sum_{i\in I}a_i=N-\frac{N-1}{r},\qquad
 \sigma\coloneqq\sum_{i\notin I}a_i=\frac1p-\frac1u,\qquad
 D\coloneqq d(N-1).
\]
All sums in $n$ below start at $16$. Let
\[
 R_n\coloneqq4^n,\qquad \gamma_n\coloneqq(n\log n)^{-1/u},\qquad
 H_n\coloneqq R_n^{D/r}\gamma_n .
\]
The identity $r/u=1+N(r-1)>1$ gives
\begin{equation}\label{eq:lower-series}
 \sum_{n\ge16} n^{N(r-1)}\gamma_n^r=\sum_{n\ge16}\frac1{n(\log n)^{r/u}}<\infty,
 \qquad
 \sum_{n\ge16} \gamma_n^u=\sum_{n\ge16}\frac1{n\log n}=\infty .
\end{equation}

\emph{The kernel.}
Fix a unit vector $v\in\R^d$ and set $\delta\coloneqq1/(10\sqrt m)$. For $J\subseteq[m]$ with $|J|=N$ let
\[
 E_n(J)\coloneqq\left\{\theta\in\Kern:
 \min_i\theta_i\cdot v>\delta,\quad
 \max_{i,j\in J}|\theta_i-\theta_j|<2/R_n\right\},
 \qquad
 E_n\coloneqq\bigcup_{|J|=N}\big(E_n(J)\cup(-E_n(J))\big).
\]
For $1<|\vec y|<2$ and $\vec y/|\vec y|\in E_n(J)$, fixing $j\in J$ confines each $y_i$, $i\in J\setminus\{j\}$, to $B(y_j,4/R_n)$. Polar coordinates and integration in these $N-1$ variables give
\[
 \nu(E_n)\lesssim_{m,d} R_n^{-D}.
\]
For $V\coloneqq\sup_n H_n\one_{E_n}$, monotone convergence, $\log(e+H_n)\lesssim_{m,d}n$ and \eqref{eq:lower-series} yield
\begin{align*}
 \int_{\Kern}V^r\log^{N(r-1)}(e+V)\dd\nu
 &\le\sum_n \nu(E_n) H_n^r\log^{N(r-1)}(e+H_n)\\
 &\lesssim\sum_n n^{N(r-1)}\gamma_n^r<\infty .
\end{align*}
We set $V=0$ on the null set where the supremum is infinite. To impose cancellation, let
\[
 F\coloneqq\left\{\theta\in\Kern:
 \min_i|\theta_i\cdot v|>\delta,\quad
 \min_i\theta_i\cdot v<0<\max_i\theta_i\cdot v\right\},
 \qquad
 \Omega\coloneqq V-\frac{\one_F}{\nu(F)}\int_{\Kern} V\dd\nu .
\]
The open set $F$ contains the point with first block $-v/\sqrt m$ and all remaining blocks $v/\sqrt m$. The two terms defining $\Omega$ are even and permutation invariant. Moreover, $\Omega$ vanishes unless $|\theta_i\cdot v|>\delta$ for all $i$, and $\Omega=V\ge0$ whenever every $\theta_i\cdot v>0$.

\emph{The functions.}
Take $0\le\varphi\le1$ in $C_c^\infty(B(0,1))$ equal to one on $B(0,1/2)$. Define
\[
 b_n\coloneqq\frac1{n\log n\,(\log\log n)^{1+p/u}},\qquad
 f_i(w)\coloneqq
 \begin{cases}
 \varphi(w),&i\in I,\\
 \displaystyle\sum_{n\ge16} b_n^{a_i}R_n^{-da_i}
 \varphi\big(4(w+R_nv)/R_n\big),& i\notin I .
 \end{cases}
\]
The balls $B(-R_nv,R_n/4)$ are disjoint and escape every compact set. Thus the $f_i$ are smooth and bounded. For $i\notin I$ with $p_i<\infty$,
\[
 \norm{f_i}_{p_i}^{p_i}=4^{-d}\norm\varphi_{p_i}^{p_i}\sum_n b_n<\infty .
\]
For $i\notin I$ with $p_i=\infty$ the coefficient is one and disjointness gives $\norm{f_i}_\infty=1$. Let $f_{i,M}$ be defined by the same formula with $n\le M$. Then $f_{i,M}\in C_c^\infty(\R^d)$ and $0<\norm{f_{i,M}}_{p_i}\le\norm{f_i}_{p_i}$ for $M\ge16$.

For any $j\in I$, the conditions $|x-y_j|<1$ and $|y_j|>\delta|\vec y|$ force $|\vec y|<\delta^{-1}(1+|x|)$. Near the origin, cancellation allows us to subtract $\prod_i f_i(x)$ from $\prod_i f_i(x-y_i)$, with difference $O_x(|\vec y|)$. Hence the principal value exists at every $x$, and the annular truncations converge to it with independent radii. Each finite truncation is supported in $B(0,1+R)$ and is bounded by
\[
 |\Kern|\norm\Omega_1\log(R/\epsilon)\prod_i\norm{f_i}_\infty .
\]
The same statements hold for the finite sums.

\emph{The lower bound.}
Fix $x\in X_n\coloneqq B(R_nv,R_n/20)$ and write $w_i=x-y_i$. All contributing terms have $w_i\cdot v\le1$ and hence $y_i\cdot v>0$. Consequently $\Omega(\vec y/|\vec y|)\ge0$. Restricting the integral to
\[
 w_i\in B(0,1/2)\quad(i\in I),\qquad
 w_i\in B(-R_nv,R_n/8)\quad(i\notin I)
\]
gives $\min_i y_i\cdot v>R_n/2$, $|\vec y|<4\sqrt m R_n$ and $|y_i-y_j|<1$ for $i,j\in I$. Thus $\theta=\vec y/|\vec y|$ satisfies $\min_i\theta_i\cdot v>1/(8\sqrt m)>\delta$ and $\max_{i,j\in I}|\theta_i-\theta_j|<2/R_n$. Hence $\theta\in E_n(I)$ and $\Omega(\theta)\ge H_n$ almost everywhere on this product. For $M\ge n$,
\begin{align}
 T_\Omega(\vec f)(x)
 &\ge T_\Omega(f_{1,M},\ldots,f_{m,M})(x)
 \gtrsim H_n R_n^{-md}\prod_{i\notin I}\big(b_n^{a_i}R_n^{d(1-a_i)}\big)\notag\\
 &=\gamma_n b_n^\sigma R_n^{-d(N+\sigma)+D/r}
 =\gamma_n b_n^\sigma R_n^{-d/p}.\label{eq:lower-ball}
\end{align}
This also holds when $I=[m]$, with the empty product equal to one. On the disjoint balls $X_n$ with $n\le M$, \eqref{eq:lower-ball} gives a common lower bound for both tuples. Since $p/u+p\sigma=1$,
\begin{align*}
 \min\big\{\norm{T_\Omega(\vec f)}_p^p,\norm{T_\Omega(f_{1,M},\ldots,f_{m,M})}_p^p\big\}
 &\ge \sum_{n=16}^M\int_{X_n}|T_\Omega(f_{1,M},\ldots,f_{m,M})(x)|^p\dd x\\
 &\gtrsim\sum_{n=16}^M \gamma_n^p b_n^{p\sigma}
 =\sum_{n=16}^M\frac1{n\log n\,(\log\log n)^{1-(p/u)^2}}
 \longrightarrow\infty .
\end{align*}
Here $0<p/u\le1$. If $\sigma=0$ the summand is $1/(n\log n)$, even when $I\ne[m]$ and every exponent outside $I$ is infinite. Dividing the finite sums by their uniformly bounded $L^{p_i}$ norms gives \eqref{eq:lower-tests}.

For the fixed tuple $\vec f$, every annulus with $0<\epsilon<1$ and $R>4\sqrt m R_M$ contains the entire region used in \eqref{eq:lower-ball} for each $16\le n\le M$ and $x\in X_n$. For $x\in X_n$ every other contribution to that truncation is nonnegative. As the kernel and all functions are independent of $M$, we obtain \eqref{eq:lower-fixed} for independently varying radii from
\[
 \inf_{\substack{0<\epsilon<1\\R>4\sqrt m R_M}}
 \norm{T_{\Omega,\epsilon,R}(\vec f)}_p^p
 \gtrsim \sum_{n=16}^M \gamma_n^p b_n^{p\sigma}
 \longrightarrow\infty .\qedhere
\]
\end{proof}

\section[Proofs of Proposition \getrefnumber{prop:center} and Remark \getrefnumber{rem:whole}]{\texorpdfstring{Proofs of \Propref{prop:center} and \Remref{rem:whole}}{Proofs of Proposition \getrefnumber{prop:center} and Remark \getrefnumber{rem:whole}}}\label{sec:center}
We prove \Propref{prop:center} by summing the oscillations of the distant annuli and using Park's maximal estimate~\Fullcite[Theorem~1]{P} locally. The same summation gives the centered limit for all bounded functions. For the two original maxima, \Remref{rem:whole} also requires an analysis of the scalar averages.

\Needspace{6\baselineskip}
\subsection[Proof of Proposition \getrefnumber{prop:center}]{\texorpdfstring{Proof of \Propref{prop:center}}{Proof of Proposition \getrefnumber{prop:center}}}
\begin{proof}
A common translation and dilation reduce the argument to $Q=[-1/2,1/2]^d$, preserving $b/a$ and the $L^\infty$ norms. To prove \eqref{eq:bmoss} we average dilations of the same kernel against different tests at each scale. After \eqref{eq:localpark} at most four partial annuli remain.

Write $n\coloneqq md$, $Y=(y_1,\ldots,y_m)$, $\Delta x\coloneqq(x,\ldots,x)$, $D\xi\coloneqq\sum_{i=1}^m\xi_i$ and $\omega_j=\omega(2^{-j})$. Let $\chi$ be smooth and nonincreasing on $[0,\infty)$, equal to one on $[0,1]$ and zero on $[2,\infty)$. For $r>0$,
\begin{align*}
 \phi(r)&\coloneqq\chi(r)-\chi(2r),\qquad
 1=\chi(2r)+\sum_{j\ge0}\phi(2^{-j}r),\\
 P(Y)&\coloneqq\phi(|Y|)K_\Omega(Y),\qquad
 U(Y)\coloneqq-|Y|\chi'(|Y|)K_\Omega(Y),\\
 F_j(x)&\coloneqq\int_{\R^n}P(Y)\prod_{i=1}^m f_i(x-2^jy_i)\dd Y,\qquad
 b_j\coloneqq\norm{F_j-(F_j)_Q}_{2,Q}.
\end{align*}

\emph{Oscillation on the distant annuli.}
We prove that
\begin{equation}\label{eq:bmoss}
 \sum_{j\ge N} b_j^2\lesssim\omega_N^2\qquad (N=0,1,\ldots).
\end{equation}
For each $j$ separately let $h_j\coloneqq\one_Q(F_j-(F_j)_Q)/b_j$ if $b_j>0$ and $h_j=0$ otherwise. Since $|Q|=1$,
\[
 \int_Q h_j(x)\dd x=0,\qquad \norm{h_j}_2\le1,\qquad
 b_j=\int_Q F_j(x)\overline{h_j(x)}\dd x .
\]
For $V=Y-2^{-j}\Delta x=(v_1,\ldots,v_m)$ the support of $P$ gives $|V|\le2+\sqrt n$. With Fourier phase $-2\pi i V\cdot\xi$ we obtain
\begin{align*}
 \mathcal P_j(V)&\coloneqq\int_Q P(V+2^{-j}\Delta x)\overline{h_j(x)}\dd x,\\
 \widehat{\mathcal P}_j(\xi)&=\widehat P(\xi)\int_Q e^{2\pi i2^{-j}x\cdot D\xi}\overline{h_j(x)}\dd x
 =\widehat P(\xi)\overline{\widehat h_j(2^{-j}D\xi)}.
\end{align*}
Thus Cauchy--Schwarz on the fixed ball and Plancherel give
\begin{align}
 b_j^2&=\left|\int_{|V|\le2+\sqrt n} \mathcal P_j(V)\prod_{i=1}^m f_i(-2^jv_i)\dd V\right|^2
 \notag\\
 &\lesssim\norm{\mathcal P_j}_2^2=\int_{\R^n}|\widehat P(\xi)|^2|\widehat h_j(2^{-j}D\xi)|^2\dd\xi .\label{eq:bmodual}
\end{align}
For a unit vector $e\in\R^d$ let $H_{j,e}(u)\coloneqq\int_{e^\perp}h_j(ue+v)\dd v$, interpreted as $h_j(ue)$ for $d=1$. Fubini gives $\widehat H_{j,e}(s)=\widehat h_j(se)$ for every $s$. By one-dimensional Plancherel, the uniform bound on the section measures of $Q$ and cancellation,
\begin{align*}
 \int_\R|\widehat h_j(se)|^2\dd s
 &=\int_\R|H_{j,e}(u)|^2\dd u\lesssim_d\norm{h_j}_2^2\le1,\\
 |\widehat h_j(\lambda)|&\le\int_Q |e^{-2\pi i x\cdot\lambda}-1|\,|h_j(x)|\dd x\lesssim|\lambda|
 \qquad(\lambda\in\R^d).
\end{align*}
If $D\eta\ne0$, taking $e=D\eta/|D\eta|$ and $u_j=2^{-j}|D\eta|$ gives
\begin{align}
 \sum_{j\ge N}\int_1^2|\widehat h_j(2^{-j}tD\eta)|^2\frac{\dd t}t
 &=\sum_{j\ge N}\int_{u_j}^{2u_j}|\widehat h_j(se)|^2\frac{\dd s}s\notag\\
 &\lesssim\sum_{j\ge N}\min\{u_j^2,u_j^{-1}\}
 \lesssim\min\{1,2^{-2N}|\eta|^2\}.\label{eq:bmotrace}
\end{align}
Cancellation and the section bound give $O(u_j^2)$ and $O(1/u_j)$ for each $h_j$. The squares for $u_j\le1$ sum to at most $4\min(1,u_N^2)/3$, the reciprocals for $u_j>1$ to less than $2$. Here $|D\eta|\le\sqrt m|\eta|$. For $D\eta=0$ all integrands vanish by cancellation.

Since $K_\Omega$ is homogeneous of degree $-n$, integration of $-|Y|\chi'(t|Y|)$ gives
\[
 P(Y)=\int_1^2 t^n U(tY)\frac{\dd t}t,\qquad
 \widehat P(\xi)=\int_1^2\widehat U(\xi/t)\frac{\dd t}t .
\]
In \eqref{eq:bmodual}, Cauchy--Schwarz in $\dd t/t$ and $\xi=t\eta$ with $t^n\le2^n$ leave a common $|\widehat U(\eta)|^2$. Thus Tonelli and \eqref{eq:bmotrace} give, for $\delta=2^{-N}$,
\begin{align}
 \sum_{j\ge N}b_j^2
 &\lesssim\int_{\R^n}|\widehat U(\eta)|^2
 \sum_{j\ge N}\int_1^2|\widehat h_j(2^{-j}tD\eta)|^2\frac{\dd t}t\dd\eta\notag\\
 &\lesssim\int_{\R^n}|\widehat U(\eta)|^2\min\{1,\delta^2|\eta|^2\}\dd\eta
 \notag\\&\eqsim\fint_{|z|\le\delta}\norm{U(\cdot+z)-U}_2^2\dd z .\label{eq:bmodiff}
\end{align}
The final comparison is Plancherel averaged over translations, since
\[
 \fint_{|z|\le\delta}|e^{2\pi i z\cdot\eta}-1|^2\dd z\eqsim\min\{1,\delta^2|\eta|^2\}.
\]
After scaling to the unit ball, the second moment gives the comparison near zero. Strict positivity away from zero and the Riemann--Lebesgue lemma give it elsewhere. On the union of the supports of the two translates, $|z|\le1/4$ changes the directions by at most $8|z|$. The smooth radial factor and \eqref{eq:modsize} give
\[
 \norm{U(\cdot+z)-U}_2\lesssim\omega(8|z|)+\omega_0|z|\lesssim\omega(\delta)
 \quad (|z|\le\min\{\delta,1/4\}).
\]
For $1/4<|z|\le\delta$, the size bound suffices since $\omega_0\le4\omega(\delta)$. This proves \eqref{eq:bmoss}.

\emph{The local contribution.}
For $g_i\in L_c^\infty$, Park~\Fullcite[Theorem~1]{P} with $s=1/2$, $q=2$, $p_i=2m$ and $p=2$ yields
\begin{equation}\label{eq:localpark}
 \norm{T_\Omega^{**}(\vec g)}_2\le2\norm{T_\Omega^*(\vec g)}_2
 \lesssim \norm\Omega_2\prod_{i=1}^m\norm{g_i}_{2m}
 \lesssim\omega_0\prod_{i=1}^m\norm{g_i}_{2m}.
\end{equation}
Indeed, for these exponents \eqref{eq:open} reduces to $|I|/(2m)<(|I|+1)/2$. Let $g_{i,k}$ be uniformly bounded smooth approximations to $g_i$ on common compact supports, converging in $L^{2m}$ and almost everywhere. Dominated convergence for fixed radii, Fatou's lemma for the supremum over rational radii and continuity in the radii extend Park's estimate to $\vec g$. Here compact support allows a finite outer radius at each $x$, and \eqref{eq:order} gives the double maximal bound.

For the small-radius limit write $\mathcal O_0(\vec g)=\lim_{\delta\downarrow0}\sup_{0<a<b<\delta}|T_{\Omega,a,b}(\vec g)|$. Cancellation gives $\mathcal O_0(\vec g_k)=0$ for $\vec g_k=(g_{1,k},\ldots,g_{m,k})$. Telescoping the products in the difference and invoking \eqref{eq:localpark} yields
\[
 \norm{\mathcal O_0(\vec g)}_2
 \lesssim\omega_0\sum_{i=1}^m \norm{g_i-g_{i,k}}_{2m}
 \prod_{1\le\ell<i}\norm{g_{\ell,k}}_{2m}\prod_{i<\ell\le m}\norm{g_\ell}_{2m}
 \longrightarrow0 .
\]
Thus the principal value exists a.e., and domination by $T_\Omega^{**}(\vec g)\in L^2$ gives $L^2$ convergence.

On $Q$ the factor $\chi(2|Y|)$ restricts the functions to $g_i=f_i\one_{[-2,2]^d}$. The corresponding local truncation equals
\[
 \int_0^\infty (-2\chi'(2s))\one_{\{s>a\}}\, T_{\Omega,a,\min\{b,s\}}(\vec g)\dd s ,
\]
where the integrand is zero for $s\le a$. Since the weight has integral one, \eqref{eq:localpark} bounds the $L^2(Q)$ norm of the local supremum by $C\omega_0$.

\emph{The two ends of a truncation.}
The complete annuli have indices $j\ge0$ with $\log_2 a+1\le j\le\log_2 b-1$. The other contributing indices lie within distance strictly less than one of $\log_2 a$ or $\log_2 b$. These at most four partial annuli cost $O(\omega_0)$ in total by \eqref{eq:modsize}. The set $I$ of complete indices has cardinality at most $L$ for $(a,b)\in\mathcal W_L$, $L<\infty$. For $L=1$ this set is empty. Writing $D_j\coloneqq F_j-(F_j)_Q$, we obtain for finite $L$
\begin{align*}
 \sup_I\left|\sum_{j\in I}D_j(x)\right|
 &\le\sum_{0\le j<L}|D_j(x)|+\sqrt L\left(\sum_{j\ge L}|D_j(x)|^2\right)^{1/2},\\
 \sum_{0\le j<L}b_j+\sqrt L\left(\sum_{j\ge L}b_j^2\right)^{1/2}
 &\lesssim\omega_0+\sum_{r\ge0:\,2^r<L}2^{r/2}\omega_{2^r}+\sqrt L\,\omega_L
 \lesssim S_L(\omega).
\end{align*}
Indeed \eqref{eq:bmoss} and Cauchy--Schwarz control each block $2^r\le j<2^{r+1}$. For $r\ge1$ the preceding block in \eqref{eq:modsum} dominates $2^{r/2}\omega_{2^r}$ up to a constant. Also $S_L\ge\sqrt{L+1}\,\omega_L$. For $L=\infty$ the block estimate gives $\sum_{j\ge0} b_j\lesssim S_\infty$. Thus, writing $I(a,b)$ for the complete indices and $c_{a,b}\coloneqq\sum_{j\in I(a,b)}(F_j)_Q$, we have
\[
 \left\|\sup_{(a,b)\in\mathcal W_L}|T_{a,b}-(T_{a,b})_Q|\right\|_{2,Q}
 \le2\left\|\sup_{(a,b)\in\mathcal W_L}|T_{a,b}-c_{a,b}|\right\|_{2,Q}
 \lesssim S_L(\omega).
\]
For each possible $I$ the radii can be restricted to a countable dense subset by continuity. The factor two follows by averaging $|T_{a,b}-c_{a,b}|$ over $Q$. This proves \Propref{prop:center}.
\end{proof}

\Needspace{4\baselineskip}
\subsection[Proof of Remark \getrefnumber{rem:whole}]{\texorpdfstring{Proof of \Remref{rem:whole}}{Proof of Remark \getrefnumber{rem:whole}}}\label{sub:whole}
\begin{proof}
Suppose $S_\infty(\omega)<\infty$. By homogeneity we may assume $\norm{f_i}_\infty\le1$. On the normalized cube of \eqref{eq:bmoss} the block summation gives $\sum_{j\ge0}|D_j|\in L^2(Q)$, where $D_j=F_j-(F_j)_Q$. To prove convergence in \eqref{eq:bmowhole} we must still control the annuli cut by the outer radius.

For every interval $I\subseteq[1/2,2]$ and $P_I=P\one_{\{|Y|\in I\}}$,
\[
 \norm{P_I(\cdot+z)-P_I}_1\lesssim\omega(|z|)+\omega_0|z|\qquad (|z|\le1/4).
\]
Indeed, the translation argument following \eqref{eq:bmodiff} applies to $P$, and the symmetric difference of the radial cutoffs lies in two layers of total volume $O(|z|)$. If $F_{j,I}$ denotes $F_j$ with $P_I$ in place of $P$, changing variables as in \eqref{eq:bmodual} gives
\[
 \sup_I\sup_{x,x'\in Q}|F_{j,I}(x)-F_{j,I}(x')|
 \le\sup_I\sup_{|z|\le2^{-j}\sqrt n}\norm{P_I(\cdot+z)-P_I}_1\longrightarrow0 .
\]
At most four partial annuli occur, and their indices tend to infinity once $a<1/2$ and $b\to\infty$. The series of centered complete annuli converges absolutely a.e.\ and in $L^2(Q)$. The local part converges by \eqref{eq:localpark} and the cutoff average above. Thus $T_{a,b}-(T_{a,b})_Q$ converges with independent radii. For cubes $Q$ containing $Q_*$ and increasing to $\R^d$,
\[
 T_{a,b}-(T_{a,b})_{Q_*}
 =T_{a,b}-(T_{a,b})_Q-\big(T_{a,b}-(T_{a,b})_Q\big)_{Q_*}.
\]
The average on $Q_*$ converges by $L^2(Q)$ convergence. Taking a countable exhaustion proves \eqref{eq:bmowhole} almost everywhere and in $L^2_{\rm loc}$. For any other cube $Q_1$,
\[
 T_\Omega^{Q_1}(\vec f)=T_\Omega^{Q_*}(\vec f)-\big(T_\Omega^{Q_*}(\vec f)\big)_{Q_1}.
\]
The limit preserves multilinearity. For compactly supported tuples the convergence following \eqref{eq:localpark} identifies the limit with $T_\Omega(\vec f)-(T_\Omega(\vec f))_{Q_*}$.

\emph{The uncentered maxima.}
On each cube the centered supremum in \Propref{prop:center} is finite almost everywhere. Thus $T_\Omega^{**}$ is finite almost everywhere on $Q$ if $\sup_{0<a<b<\infty}|(T_{a,b})_Q|<\infty$, and infinite almost everywhere there otherwise. Exhaustion by nested cubes and \eqref{eq:maxmeans} give the dichotomy and the bound.

For fixed $a_0>0$, the local term and the pieces cut at $a_0$ are independent of $b$ for large $b$. The centered complete annuli are absolutely summable almost everywhere and the outer pieces tend uniformly to zero after centering. Thus $T_{a_0,b}-(T_{a_0,b})_Q$ converges almost everywhere. Suppose $T_{a_0,b}$ converges finitely on a set of positive measure. On each sufficiently large cube in the exhaustion, subtraction at a point of this set with centered convergence shows that $(T_{a_0,b})_Q$ converges. Therefore $T_{a_0,b}$ converges almost everywhere. On this common set, whenever $b>\max\{a,a_0\}$,
\[
 T_{a,b}-T_{a_0,b}=
 \begin{cases}
 T_{a,a_0},&0<a<a_0,\\
 0,&a=a_0,\\
 -T_{a_0,a},&a>a_0 .
 \end{cases}
\]
Thus all outer limits exist there. For $0<a<a'$ the intervening annulus gives
\[
 |T_{a,\infty}(x)-T_{a',\infty}(x)|\le |\Kern|\,\norm\Omega_\infty\log(a'/a).
\]
Hence $T_{a,\infty}(x)$ is continuous in $a$, vanishes at infinity by convergence of the tail, and has a finite limit at zero a.e.\ by \eqref{eq:localpark} and its proof. Hence $T_\Omega^{**}\le2T_\Omega^*<\infty$ almost everywhere. On each $Q$ the dichotomy gives $c_Q=\sup_{0<a<b<\infty}|(T_{a,b})_Q|<\infty$. Adding $c_Q$ to the centered supremum in \Propref{prop:center} majorizes $T_\Omega^{**}$ in $L^2(Q)$. Dominated convergence yields $T_{a,b}\to T_{a,\infty}$ in $L^2(Q)$ for every $a>0$. The logarithmic bound also gives continuity of the means in $a$. Passing to the outer limit first for rational $a$ gives
\[
 \left\|\sup_{a>0}|T_{a,\infty}-(T_{a,\infty})_Q|\right\|_{2,Q}
 \le \left\|\sup_{0<a<b<\infty}|T_{a,b}-(T_{a,b})_Q|\right\|_{2,Q}
 \lesssim S_\infty(\omega).
\]
Since $\sup_{a>0}|(T_{a,\infty})_Q|\le c_Q$, the comparison in \eqref{eq:maxmeans} gives the $\BMO$ bound for $T_\Omega^*$ independently of $c_Q$.

\emph{Divergence at infinity.}
Let $\Omega(\theta)=\omega_0(\theta_1)_1/2$ with $\omega_0>0$. This smooth odd kernel lies in $\mathcal C_\omega$ by \eqref{eq:modsize}. For $f_1(x)=-\sgn(x_1)$ and $f_i=1$ for $i>1$, dominated convergence gives, for every $x$,
\[
 \lim_{r\to\infty}\int_{\Kern}\Omega(\theta)f_1(x-r\theta_1)\dd\nu(\theta)
 =\frac{\omega_0}{2}\int_{\Kern}|(\theta_1)_1|\dd\nu(\theta)>0.
\]
Thus every outer integral diverges and $T_\Omega^{**}(\vec f)(x)=\infty$. In fact, logarithmic averaging for any fixed $a>0$ yields
\[
 \lim_{b\to\infty}\frac{T_{a,b}(x)}{\log(b/a)}
 =\frac{|\Kern|\omega_0}{2}\int_{\Kern}|(\theta_1)_1|\dd\nu(\theta)>0.\qedhere
\]
\end{proof}

\Needspace{10\baselineskip}
\section[Proof of Proposition \getrefnumber{prop:gap}]{\texorpdfstring{Proof of \Propref{prop:gap}}{Proof of Proposition \getrefnumber{prop:gap}}}\label{sec:gap}
For \Propref{prop:gap} we use the logarithmic phases, Fej\'er polynomials and two observation sets of~\Fullcite[Section~2.3, (2.13)--(2.31)]{CenA}. Here the slopes of the concave majorant in \eqref{eq:envelope} determine the weights for the prescribed modulus. A fourth moment estimate gives \eqref{correl} without a choice of random signs.

\Needspace{3.5\baselineskip}
\begin{proof}
Write $n=md$ and $\omega_j=\omega(2^{-j})$. The case $\omega_0=0$ is immediate. For a power of two $H\ge16$ to be fixed below and $r\ge1$, let
\begin{align}
 J_r&\coloneqq\{2^r,\ldots,2^{r+1}-1\},\qquad
 q_r\coloneqq H16^{\min J_r},\qquad N_r\coloneqq H16^{\max J_r},\notag\\
 \ell_r&\coloneqq\log_2 N_r=8\cdot2^r+\log_2H-4,\qquad \epsilon_r\coloneqq N_r^{-1} .\label{grid}
\end{align}
For $\ell_1\le L<\infty$ let $D=\max\{r\ge1:\ell_r\le L\}$, and for $L=\infty$ let $D=\infty$. If $L<\ell_1$, then $S_L\lesssim_H\omega_0$ and the zero kernel and zero tests on two halves of any cube suffice in \Propref{prop:gap} after increasing $C$.

\emph{Coefficients of the kernel.}
All group indices in this section start at one. We seek coefficients $a_r\ge0$ for $1\le r\le D$ satisfying
\begin{align}
 \sum_{r\le D}a_r\min(1,N_rt)&\le2\omega(t)\quad(0\le t\le2),\label{wt1}\\
 \omega_0+\sum_{r\le D}2^{r/2}a_r&\eqsim S_L(\omega).\label{wt2}
\end{align}
For the least concave majorant $g$ in \eqref{eq:envelope}, let $G_0$ join $(\epsilon_r,g(\epsilon_r))$ by line segments, be constant to the right of $\epsilon_1$, and have $G_0(0)=0$. For finite $D$ the last segment joins $(0,0)$ to $(\epsilon_D,g(\epsilon_D))$. Let $s_r$ be the slope immediately to the left of $\epsilon_r$ and $s_0=0$. In particular $s_D=g(\epsilon_D)/\epsilon_D$ for finite $D$. Concavity and integration from zero give
\begin{equation}\label{eq:hats}
 a_r\coloneqq\epsilon_r(s_r-s_{r-1})\ge0,\qquad
 \sum_{r\le D}a_r\min(1,t/\epsilon_r)=G_0(t)\le g(t).
\end{equation}
Indeed, for $D=\infty$ and $\epsilon_{r+1}<u<\epsilon_r$,
\[
 G_0'(u)=s_r=\sum_{p\le r}\frac{a_p}{\epsilon_p}
 =\sum_{p\ge1}\frac{a_p}{\epsilon_p}\one_{\{u<\epsilon_p\}} .
\]
The derivative vanishes for $u>\epsilon_1$. Since $0\le G_0(\epsilon_r)\le2\omega(\epsilon_r)\to0$, integration from $\epsilon_r$ to $t$ and monotone convergence as $r\to\infty$ give \eqref{eq:hats}. For finite $D$ the last segment gives the same identity. Thus \eqref{eq:envelope} gives \eqref{wt1}. At the nodes,
\[
 g(\epsilon_r)=\sum_{r\le p\le D}a_p+\sum_{p<r}a_p\epsilon_r/\epsilon_p .
\]
Since $\epsilon_{p+h}/\epsilon_p\le2^{-8h}$ for $h\ge1$, changing the order of the nonnegative sums gives
\[
 \sum_{r\le D}2^{r/2}g(\epsilon_r)
 =\sum_{p\le D}a_p\left(\sum_{r\le p}2^{r/2}+
 \sum_{p<r\le D}2^{r/2}\frac{\epsilon_r}{\epsilon_p}\right)
 \eqsim\sum_{p\le D}2^{p/2}a_p .
\]
Since $\ell_{r+1}-\ell_r=8\cdot 2^r$ and $\ell_r\eqsim_H 2^r$, monotonicity gives
\[
 \sum_{\ell_r\le j<\min(\ell_{r+1},L+1)}\frac{\omega_j}{\sqrt{j+1}}
 \lesssim 2^{r/2}\omega(\epsilon_r)
 \lesssim_H\sum_{\ell_{r-1}\le j<\ell_r}\frac{\omega_j}{\sqrt{j+1}}\quad(2\le r\le D).
\]
The first inequality also holds at $r=1$. All indices before $\ell_1$ and the first node cost $O_H(\omega_0)$. This proves \eqref{wt2} for both finite and infinite $D$.

\emph{The trigonometric polynomials.}
Fix $\mathcal I=(1.95,2.05)$, $\ell=\log(2.05/1.95)$, $z=\ell^{-1}\log(t/1.95)$ for $t\in\mathcal I$, and $R_k=2\pi H16^k/\ell$. Let $\zeta=2\one_{[1/4,3/4]}*\rho_0$ on $\R$, with $0\le\rho_0\in C_c^\infty(-1/8,1/8)$ of integral one. Thus $\int_0^1\zeta(z)V(z)\dd z=\int_0^1V(z)\dd z$ for every locally integrable $1/2$-periodic $V$, since each translated averaging interval has length $1/2$.
Writing $t(z)=1.95e^{\ell z}$, let $Y_r(z)\coloneqq\sum_{k\in J_r}\cos(R_k\log t(z))$. Its frequencies are $\pm H16^k$ with coefficients of modulus $1/2$. In a vanishing sum of four signed frequencies, the largest magnitude must occur equally often with either sign. Otherwise the smaller terms have sum of absolute values at most $3/16$ of that magnitude. The remaining frequencies also cancel in pairs. The three possible pairings and H\"older's inequality therefore give, for $b=2^r$,
\[
 \int_0^1Y_r^2\dd z=b/2,\qquad
 \int_0^1Y_r^4\dd z\le3(2b)^2/16,\qquad
 \int_0^1|Y_r|\dd z\ge\frac{(\int_0^1Y_r^2\dd z)^{3/2}}{(\int_0^1Y_r^4\dd z)^{1/2}}\ge\sqrt{b/6}.
\]
For $V_r=\sgn Y_r$ and the Fej\'er kernels on $\R/\Z$ with $\widehat{\mathcal F}_N(j)=(1-|j|/N)_+$ set
\[
 W_r\coloneqq(2\mathcal F_{2N_r}-\mathcal F_{N_r})*V_r-\int_0^1 V_r(z)\dd z .
\]
For $|j|\le N_r$ the convolution multiplier is $2(1-|j|/(2N_r))-(1-|j|/N_r)=1$, including both endpoints. Thus $W_r$ and $V_r$ have identical coefficients at every frequency of $Y_r$. Convolution preserves the period $1/q_r$ of $V_r$. Thus $W_rY_r$ is $1/2$-periodic since $q_r$ is even. The averaging property of $\zeta$ and the zero mean of $Y_r$ give
\begin{equation}\label{correl}
 \int_0^1\zeta W_rY_r\dd z=\int_0^1 W_rY_r\dd z
 =\int_0^1 V_rY_r\dd z=\int_0^1|Y_r|\dd z\ge 2^{r/2}/\sqrt6 .
\end{equation}
The Fej\'er kernels have $L^1$ norm one. Since $W_r$ has degree below $2N_r$ and mean zero on a period, Bernstein's inequality and integration over the last incomplete period yield
\begin{equation}\label{pol}
 \norm{W_r}_\infty\le4,\qquad
 \norm{W_r'}_\infty\lesssim N_r,\qquad
 \sup_{0\le z\le1}\left|\int_0^z W_r(v)\dd v\right|\lesssim q_r^{-1}.
\end{equation}

\emph{A single odd kernel.}
Write $u=(y_1)_1$, $v=(y_2)_1$ and let $Z$ collect the other $n-2$ coordinates. Choose a nonnegative $\eta\in C_c^\infty(B_{\R^{n-2}}(0,1))$ of integral one, omitting this factor when $n=2$. Define
\begin{align}
 w(t)&=\frac{\zeta(z)}{t}\sum_{r\le D}a_rW_r(z)\quad(t\in\mathcal I),\qquad w=0\quad(t\notin\mathcal I),\notag\\
 K_0(u,v,Z)&=u^{-n}w(v/u)\eta(Z/u)\quad(u>0),\qquad K_0(-Y)=-K_0(Y).\label{cone}
\end{align}
Set $K_0=0$ on $u=0$. By \eqref{wt1} at $t=1$, $\sum_{r\le D} a_r\le2\omega_0$. Both pieces on the sphere have compact supports away from $u=0$. By \eqref{pol} each term of the spherical restriction has size $\lesssim a_r$ and Lipschitz seminorm $\lesssim a_rN_r$, including the smooth factors. Thus for a fixed $c_*>0$ sufficiently small,
\begin{equation}\label{classproof}
 \Omega\coloneqq c_*K_0|_{\Kern}\in\mathcal C_\omega,\qquad
 \sup_{|\theta-\varphi|\le h}|\Omega(\theta)-\Omega(\varphi)|\lesssim c_*\sum_{r\le D}a_r\min(1,N_rh)\lesssim c_*\omega(h).
\end{equation}
The series converges uniformly even for $D=\infty$, and oddness gives \eqref{eq:kernel}. In particular $\Omega$ is fixed before any tests are chosen. We evaluate the integrals for $K_0$ and restore the factor $c_*$ at the end.

\emph{The tests and the contributing annuli.}
For a finite integer $1\le B_0\le D$ write $\mathcal J=\bigcup_{r\le B_0}J_r$ and $P_{B_0}=\sum_{r\le B_0}2^{r/2}a_r$. Let $0\le\psi,\gamma\le1$ be smooth cutoffs, $\psi\ne0$ supported in $(1,1.05)$, $\gamma$ supported in $(1.8,2.4)$ and equal to one on $[1.9,2.2]$. For $s>0$ the first-coordinate factors are
\begin{align}
 f(-s)&=\sum_{k\in\mathcal J}\psi(s/R_k)\cos(R_k\log(s/R_k)),\notag\\
 g_0(-s)&=\sum_{k\in\mathcal J}\gamma(s/R_k)\cos(R_k\log(s/R_k)).\label{tests}
\end{align}
They vanish on the nonnegative half-line. The supports in each sum are disjoint. We form $f_1,f_2$ from $f,g_0$ respectively by multiplying by transverse cutoffs when $d>1$. These cutoffs and the remaining $m-2$ functions are smooth and compactly supported, all bounded by one and equal to one on balls of radius $C_{m,d}(R_{\max\mathcal J}+X)$.

On $Q=[-2X,2X]^d$, with $X>2$ fixed and $H$ sufficiently large depending on $X$, the first factor forces $u=x_1+R_k s$ with $1<s<1.05$. We require $2X/R_2\le1/100$. With $h=x_1/R_k$, $u/R_k=s+h\in[0.99,1.06]$ and
\[
 (v-x_1)/R_k=ts+(t-1)h\in[1.9395,2.163]\subseteq[1.9,2.2].
\]
Thus $u>0$, and the restriction $v/u=t\in\mathcal I$ forces the same $k$ with $\gamma=1$, and $|Z|\le u$ makes the extra cutoffs one. In particular
\begin{equation}\label{radii}
 2R_k\le |Y|=u(1+t^2+|Z/u|^2)^{1/2}\le 3R_k .
\end{equation}
These bands are disjoint. With $(v,Z)=(ut,uZ')$ the Jacobian is $u^{n-1}$, and $\dd u/u=\dd s/(s+h)$. Thus the full contribution of the $k$th band is
\[
 C_k(x_1)\coloneqq\int_{\mathcal I}w(t)\int_1^{1.05}
 \frac{\psi(s)}{s+h}\cos\phi_1\cos\phi_2\dd s\dd t ,
 \quad \phi_1=R_k\log s,\quad \phi_2=R_k\log(ts+(t-1)h).
\]
We claim that
\begin{align}
 C_k(x_1)&=\frac12\Re\int_{\mathcal I}w(t)e^{-iR_k\log t}F(x_1,t)\dd t+O_X(\omega_0/R_k),\label{phase}\\
 F(x_1,t)&=\int_1^{1.05}\frac{\psi(s)}s e^{-ix_1(1-1/t)/s}\dd s,\quad F_0=F(0,t)>0 .\notag
\end{align}
Indeed, Taylor expansion for the difference and differentiation of the sum give
\[
 \phi_1-\phi_2=-R_k\log t-x_1(1-1/t)/s+O_X(R_k^{-1}),\qquad
 \partial_s(\phi_1+\phi_2)\gtrsim R_k .
\]
The second derivative of the phase sum is $O(R_k)$ uniformly in $s,t$ and $x\in Q$. Integration by parts in $s$ bounds the sum phase contribution by $O_X(\omega_0/R_k)$. For the difference phase, replacing $(s+x_1/R_k)^{-1}$ by $1/s$ costs the same since $\int_{\mathcal I}|w(t)|\dd t\lesssim\omega_0$. This proves \eqref{phase}. Since $1-1/t$ stays away from zero, a further integration by parts gives
\begin{equation}\label{dec}
 \sup_{t\in\mathcal I}|F(x_1,t)-F_0|\lesssim |x_1|,\qquad
 \sup_{t\in\mathcal I}|F(x_1,t)|\lesssim(1+|x_1|)^{-1}.
\end{equation}

\emph{Interactions between the frequency groups.}
For $k\in\mathcal J$ the identity $\dd t/t=\ell\dd z$ and uniform convergence in \eqref{cone} give
\begin{align*}
 C_k(x_1)&=\sum_{r\le D}M_{kr}(x_1)+O_X(\omega_0/R_k),\\
 M_{kr}(x_1)&\coloneqq\frac{\ell a_r}{2}\Re\int_0^1\zeta(z)W_r(z)e^{-iR_k\log t(z)}F(x_1,t(z))\dd z .
\end{align*}
Integration by parts in $z$ differentiates $\zeta W_r F$ if $k>\max J_r$ and uses the primitive of $W_r$ if $k<\min J_r$. Here $\norm{F(x_1,t(\cdot))}_{C^1}\lesssim_X1$ and $\zeta$ removes both boundary terms. Consequently
\begin{align}
 |M_{kr}|&\lesssim_X a_r
 \begin{cases}
 (1+N_r)/(H16^k),&k>\max J_r,\\
 (1+H16^k)/q_r,&k<\min J_r,
 \end{cases}\notag\\
 \sum_{k\in\mathcal J}\sum_{\substack{r\le D\\k\notin J_r}}|M_{kr}|
 +\sum_{k\in\mathcal J}\omega_0/R_k&\lesssim_X\omega_0 .\label{off}
\end{align}
For fixed $r$, the two ratios on the right are bounded by $2\cdot16^{-\operatorname{dist}(k,J_r)}$. Their sum over $k\notin J_r$ is at most $4\sum_{h\ge1}16^{-h}=4/15$. Thus even with all unused groups $r>B_0$ the cost is at most $C_X\sum_{r\le D}a_r\lesssim_X\omega_0$. The errors in \eqref{phase} are summable since $R_{k+1}/R_k=16$.

In the matching groups $1\le r\le B_0$, \eqref{correl} gives
\[
 \sum_{k\in J_r} M_{kr}(0)=\frac{\ell a_r F_0}{2}\int_0^1\zeta W_rY_r\dd z
 \gtrsim 2^{r/2}a_r .
\]
Since $e^{-iR_k\log t(z)}$ is a unimodular constant times $e^{-2\pi i H16^k z}$, for every bounded $V$ on $\mathcal I$ Cauchy--Schwarz over $|J_r|$ coefficients and Bessel's inequality give
\begin{equation}\label{bes}
 a_r\sum_{k\in J_r}
 \left|\int_0^1\zeta(z)W_r(z)e^{-iR_k\log t(z)}V(t(z))\dd z\right|
 \lesssim a_r2^{r/2}\norm V_\infty .
\end{equation}
For $V(t)=F(x_1,t)-F_0$, \eqref{bes} bounds the change of the matching sum from its value at zero. For $V(t)=F(x_1,t)$, \eqref{bes} bounds the sum of absolute values. Combining \eqref{dec} and \eqref{off} with these two choices gives
\begin{align}
 \inf_{|x_1|\le\delta}\sum_{k\in\mathcal J} C_k(x_1)&\ge(c-C\delta)P_{B_0}-C_X\omega_0,\notag\\
 \sup_{X\le x_1\le2X}\sum_{k\in\mathcal J}|C_k(x_1)|&\le C X^{-1}P_{B_0}+C_X\omega_0 .\label{twosets}
\end{align}
Independently of $\omega,L,B_0$, we choose $\delta>0$ small, then $X$ large enough that $c-C\delta-C/X>0$, and finally $H$ large enough that $2X/R_2\le1/100$. The constants $c,C$ in \eqref{twosets} are independent of $X,H$ by \eqref{correl}, \eqref{dec} and \eqref{bes}. The sets $E=Q\cap\{|x_1|\le\delta\}$ and $G=Q\cap\{X\le x_1\le2X\}$ have relative measures $\delta/(2X)$ and $1/4$. An arbitrary hard window splits at most two bands in \eqref{radii}. On each split band we take absolute values before dropping the truncation. Since $|h|\le1/100$ and the transverse factor has mass one, the cost is at most
\[
 \int_{\mathcal I}|w(t)|\dd t\int_1^{1.05}\frac{\dd s}{s+h}\lesssim\omega_0.
\]
Every other band contributes either $C_k(x_1)$ or zero. Thus the second line of \eqref{twosets} bounds the double maximum on $G$ up to $O(\omega_0)$.

\emph{One window on both sets.}
For the same tests on $E$ and $G$ let $b_0=4R_{\max\mathcal J}$. By \eqref{radii} every contribution on $Q$ has radius strictly between $R_2$ and $b_0$, and
\[
 \log_2(b_0/R_2)=2+4(\max\mathcal J-2)=\ell_{B_0}-\log_2 H-6\le\ell_{B_0}.
\]
Restoring $c_*$, we obtain from \eqref{twosets}, for every $b\ge b_0$,
\begin{align*}
 T_{R_2,b}(x)&=T_\Omega(\vec f)(x)=c_*\sum_{k\in\mathcal J}C_k(x_1)\qquad(x\in Q),\\
 \inf_E T_\Omega(\vec f)-\sup_G T_\Omega^{**}(\vec f)
 &\ge c_*(c-C\delta-C/X)P_{B_0}-C'_X\omega_0 .
\end{align*}
For finite $L$ we take $B_0=D$ and $b=2^LR_2$. For $L=\infty$ we keep $\Omega,Q,E,G$ fixed and take the lower limit as $B_0\to\infty$. In both cases \eqref{wt2} gives \Propref{prop:gap}, with divergence on this same sequence of tests if $S_\infty=\infty$.
\end{proof}

\clearpage
\noindent{\bf Funding }Not applicable.

\medskip
\noindent{\bf Data Availability} This manuscript has no associated data.

\medskip
\noindent{\bf\Large Declarations}\par
\nopagebreak[4]
\medskip
\noindent\textbf{Conflicts of Interest}\space The author declares no conflicts of interest.

\medskip
\Needspace{16\baselineskip}
\noindent\textbf{AI Use}\par
\noindent\textit{Research questions.} The author chose to study strong-type estimates at finite target exponents and the dependence of the $\BMO$ bounds on a prescribed modulus of continuity, starting from the range of Dosidis and Slav\'ikov\'a~\Fullcite{DS} and the author's previous results~\Fullcite{CenA} and~\Fullcite{CenB}.

\smallskip
\noindent\textit{Assistance with the proofs.} The author used OpenAI's ChatGPT and Codex to develop and draft mathematical arguments. The tools assisted with the passage from the plane to the line in \Secref{sec:shell}, the level decomposition and the weights in \Secref{sec:upper}, and the fixed-kernel examples in \Secref{sec:banach} and \Secref{sec:lower}. At the $\BMO$ endpoint they assisted with the dilation average, the centered truncations, the construction using a concave majorant and trigonometric polynomials, and the comparison of truncations on two subsets of a cube. They also assisted with checks of individual proof steps, the comparison tables, the scope of earlier questions, bibliographic checks, English editing and \LaTeX{} preparation.

\smallskip
\noindent\textit{Author responsibility.} The author takes full responsibility for the manuscript, including the verification of all mathematical statements and proofs.

\Needspace{6\baselineskip}

\end{document}